\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Binomial Series with Harmonic Numbers: Proofs of Sun's Conjectures and Parametric Generalizations},pdfauthor={Eduard Palant}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\fussdd}{\,\mathrm{d}}
\newcommand{\fussB}{\binom{4k}{k}}
\newcommand{\BW}{\mathcal D}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\argd}{\operatorname{arg}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\bwdd}{\,\mathrm d}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\lerchdd}{\,\mathrm{d}}
\newcommand{\lerchB}{\mathrm{B}}
\newcommand{\base}{\left(\tfrac12,\tfrac12\right)}

\newcommand{\C}{\mathbb C}
\newcommand{\Ltwo}{\frac{\log 2}{\pi}}

\newcommand{\F}{\mathcal F}
\newcommand{\alternatingG}{\mathcal G}
\newcommand{\Om}{\Omega}
\newcommand{\dougallG}{\Gamma}
\newcommand{\dougalldd}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\betadd}{\,\mathrm{d}}

\title{Binomial Series with Harmonic Numbers:\\
Proofs of Sun's Conjectures and Parametric Generalizations}
\author{Eduard Palant}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We account for all thirty-five numbered infinite-series identities in Section 4 of
Z.-W. Sun's \emph{New series involving binomial coefficients (II)}, arXiv:2307.03086v10,
by combining earlier evaluations with proofs and explicit reductions. The direct-binomial
identity (4.8) uses a real cubic dilogarithmic ladder. Beta moments, polylogarithms, and
the Bloch--Wigner dilogarithm treat the reciprocal-binomial formulas (4.19)--(4.25)
and both series in Remark 4.18. Parameter differentiation and published
hypergeometric transformations account for (4.26)--(4.35).
An appendix develops two-slope beta-moment identities with exact remainders,
boundary convergence, and a Lerch-transcendent extension.
\end{abstract}

{\small\tableofcontents}
\clearpage

\section{Introduction and coverage of Sun's formulas}\label{sec:overview}
Throughout, a reference to Sun's equation or conjecture numbering means version 10
of \cite{Sun}, dated 6 February 2026. We consider the infinite-series evaluations
labelled (4.1)--(4.35) and the two unnumbered evaluations in Remark 4.18.
Sun's arithmetic assertions concerning congruences are outside this scope.

Jiang and Sun \cite[Theorems 1.1--1.3]{jiang} establish (4.1)--(4.7) and
(4.9)--(4.18). Le Lan \cite[Theorems 2(i) and 1(i), respectively]{LeLan}
establishes (4.19) and (4.20). We use Sun's statement of (4.25), including
the harmonic factor, which is absent from the display in
\cite[Section 8, Conjecture 1]{LeLan}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Sun's equations & Source or proof in this article\\
\midrule
(4.1)--(4.7), (4.9)--(4.18) & Jiang and Sun \cite[Theorems 1.1--1.3]{jiang}\\
(4.8) & Section~\ref{sec:fuss}\\
(4.19), (4.20) & Le Lan \cite{LeLan}, with alternative proofs in Section~\ref{sec:quartic}\\
Remark 4.18 & Section~\ref{lerch:sec:remark418}, by reduction to (4.20)\\
(4.21), (4.22) & Section~\ref{sec:bw}, using the exact relation \eqref{lerch:eq:relation}\\
(4.23)--(4.25) & Section~\ref{sec:three}\\
(4.26), (4.27) & Section~\ref{sec:gauss}\\
(4.28), (4.29) & Li and Chu \cite[\S2.8]{LiChu2026}, reduced in Section~\ref{sec:lichu}\\
(4.30) & Section~\ref{sec:alternating}\\
(4.31)--(4.33) & Section~\ref{sec:dougall}\\
(4.34) & Chu \cite[Example 7.3, Eq.~(7.10)]{Chu}, reindexed in Section~\ref{sec:beta}\\
(4.35) & Section~\ref{sec:beta}\\
\bottomrule
\end{tabular}
\end{center}

We use \(H_n^{(r)}=\sum_{j=1}^n j^{-r}\), with empty sum zero, and \(H_n=H_n^{(1)}\).
We write \(G=\beta(2)\) for Catalan's constant and
\(K=L(2,\chi_{-3})\) for the value with the real character modulo three.
Polynomial and summation weights are local to the sections where they are defined.
References to earlier results give their provenance. No general claim of priority is made
for the individual identities. The main contribution of this work is the development
of proofs, unified parameter identities, and extensions of the underlying methods.

\section{The direct-binomial identity (4.8)}\label{sec:fuss}

\subsection{Statement}
Write $H_n^{(2)}=\sum_{j=1}^n j^{-2}$, with $H_0^{(2)}=0$.
\begin{theorem}[Sun, \cite{Sun}, p.~16, Conjecture 4.3, Eq.~(4.8)]
\begin{equation}\label{fuss:main}
\sum_{k=0}^{\infty}\frac{\fussB}{(3k+1)(3k+2)16^k}
\left[(11k^2+8k+1)\left(H_{2k}^{(2)}+\frac34H_k^{(2)}\right)+\frac{4k+1}{2k+1}\right]=\frac{\pi^2}{6}.
\end{equation}
\end{theorem}

\subsection{Generating functions and convergence}
Put $x_0=1/16$, $R_0=27/256$, $\theta=x\,d/dx$ and
\[
 A(x)=\sum_{k\ge0}\frac{\fussB x^k}{(3k+1)(3k+2)},\qquad
 G(x)=\sum_{k\ge0}\frac{\fussB x^k}{3k+1}.
\]
The ratio of consecutive binomial coefficients is
\[
\frac{\binom{4k+4}{k+1}}{\fussB}=\frac{(4k+1)(4k+2)(4k+3)(4k+4)}{(k+1)(3k+1)(3k+2)(3k+3)}\longrightarrow\frac{256}{27}.
\]
Thus for every nonnegative integer $m$ and $0<r_0<R_0$, the series $\sum_{k\ge1} k^m\fussB r_0^k$ converges by the ratio test. The Weierstrass majorant test gives absolute and uniform convergence on $|x|\le r_0$ for the series used below and their fixed-order derivatives (each derivative is bounded by the same type of majorant, multiplied by a fixed power of $r_0^{-1}$). Also $H_n^{(2)}\le 1+\int_1^\infty t^{-2}\fussdd t=2$ for $n\ge1$. Since $x_0<R_0$, the series in \eqref{fuss:main} converges absolutely.

The Fuss--Catalan identities (\cite[Lemma 2.1, Eqs.~(2.2), (2.4)]{jiang}) are
\[
G=1+xG^4,\qquad
\sum_{k\ge0}\fussB x^k=\frac{G}{4-3G},\qquad
\theta=\frac{G(G-1)}{4-3G}\frac{d}{dG}.
\]
For completeness, the first identity follows from Lagrange--B\"urmann inversion. Let $W$ be the unique formal power series with zero constant term satisfying $W=x(1+W)^4$. Applying \cite[Theorem 2.1.1, Eq.~(2.1.1)]{gessel} with $\phi(t)=(1+t)^m$ and $R(t)=(1+t)^4$, for positive integers $m$ and $k\ge1$ we obtain
\begin{align*}
[x^k](1+W)^m
&=\frac{m}{k}[t^{k-1}](1+t)^{4k+m-1}\\
&=\frac{m}{k}\binom{4k+m-1}{k-1}
=\frac{m}{4k+m}\binom{4k+m}{k}.
\end{align*}
The constant term is $1$. For $m=1$ the coefficient equals $\fussB/(3k+1)$, so $G=1+W$; convergence gives the functional equation on the disk $|x|<R_0$. Implicit differentiation gives $\theta G=G(G-1)/(4-3G)$, wherever the denominator is nonzero. Alternatively, differentiating $x=(G-1)/G^4$ gives $dx/dG=(4-3G)/G^5$, which proves the operator identity. The binomial generating function is $G+3\theta G=G/(4-3G)$ by coefficient comparison.

On the real interval $[0,x_0]$, the branch is $1\le G<4/3$. Indeed the coefficients of $G$ are nonnegative, and $G(0)=1$. The map $g\mapsto (g-1)/g^4$ has derivative $(4-3g)/g^5>0$ for $1\le g<4/3$ and maps $[1,4/3]$ onto $[0,R_0]$. By continuity, $G$ cannot reach $4/3$ before $x=R_0$. In particular the denominator above is positive throughout our interval.

Taking $m=2$ in the coefficient formula (also valid at $k=0$) and expanding factorials yields
\[
\frac12[x^k]G^2=\frac{1}{4k+2}\binom{4k+2}{k}
=\frac{4k+1}{(3k+1)(3k+2)}\fussB.
\]
Consequently $(4\theta+1)A=G^2/2$. We obtain
\begin{equation}\label{fuss:A}
 A=\frac{G(8-3G)}{10},\qquad \theta A=\frac{G(G-1)}5,\qquad
 \theta^2 A=\frac{G(G-1)(2G-1)}{5(4-3G)}.
\end{equation}
To verify the first expression, differentiate it with respect to $G$: its derivative is $(4-3G)/5$. The operator identity gives the second expression, and $4G(G-1)/5+G(8-3G)/10=G^2/2$. The analytic solution is unique near zero, since the coefficient of $x^k$ is fixed by division by $4k+1$. The equality then holds on $[0,x_0]$ by the identity theorem for real-analytic functions; the proposed expression is analytic there. Differentiating $G(G-1)/5$ gives the third expression.

With $P(\theta)=11\theta^2+8\theta+1$, putting the terms over the common denominator $10(4-3G)$ gives
\begin{equation}\label{fuss:J}
 J=P(\theta)A=\frac{G(G^2+2G-2)}{2(4-3G)}.
\end{equation}
Indeed the numerator after factoring out $G$ is $22(G-1)(2G-1)+16(G-1)(4-3G)+(8-3G)(4-3G)=5(G^2+2G-2)$.

\subsection{Introducing the harmonic factor}
For integers $j\ge1$, integration by parts on a truncated interval, using $t^j\log t\to0$ as $t\downarrow0$, gives $\int_0^1t^{j-1}(-\log t)\fussdd t=j^{-2}$. Finite geometric summation therefore yields, for $n\ge0$,
\[
H_n^{(2)}=\int_0^1\frac{-\log t}{1-t}(1-t^n)\fussdd t.
\]
The weight $w(t)=-\log t/(1-t)$ is integrable: it is $O(|\log t|)$ at zero and tends to $1$ at one. Write $J(x)=\sum_{k\ge0}b_k x^k$ with $b_k=P(k)\fussB/((3k+1)(3k+2))$, and let $M=\sum_{k\ge0}|b_k|x_0^k<\infty$. For every $N$ and $0<t<1$,
\[
\left|w(t)\sum_{k=0}^N b_kx_0^k\left((1-t^{2k})+\tfrac34(1-t^k)\right)\right|
\le\tfrac74 M w(t).
\]
The dominated convergence theorem justifies integrating the series termwise. If $H$ denotes the harmonic part of \eqref{fuss:main}, we therefore have
\begin{equation}\label{fuss:H}
 H=\int_0^1w(t)\left[\frac74J(x_0)-J(x_0t^2)-\frac34J(x_0t)\right]\fussdd t.
\end{equation}
Expanding $(1-t)^{-1}$ into its nonnegative geometric series and using the monotone convergence theorem gives
\[
\int_0^1w(t)\fussdd t=\sum_{j=1}^{\infty}j^{-2}=\zeta(2)=\frac{\pi^2}{6}
\]
by \cite[Eq.~25.6.1]{DLMF}.

Set $G=1+r^2$ with $r\ge0$, so $x=r^2/(1+r^2)^4$. At $x=x_0$ write $r=a$. The branch condition gives $0<a<1/\sqrt3$, and taking the positive square root of the equation for $x_0$ gives
\[
(1+a^2)^2=4a,\qquad (a-1)(a^3+a^2+3a-1)=0.
\]
Since $a\ne1$, the cubic vanishes at $a$. Its derivative is $3r^2+2r+3>0$ for $r\ge0$, and its value at $1/3$ is $4/27>0$; thus $0<a<1/3$. Define
\[
 q=\frac{4r}{(1+r^2)^2},\qquad q'=\frac{4(1-3r^2)}{(1+r^2)^3},\qquad
 j=\frac{(1+r^2)(1+4r^2+r^4)}{2(1-3r^2)}.
\]
Then $x=x_0q^2$, $q(0)=0$, $q(a)=1$, $q'>0$ on $[0,a]$, and $j=J(x)$ by \eqref{fuss:J}. Put $P_+=r^3+r^2+3r-1$ and $P_-=r^3-r^2+3r+1$. Direct expansion gives
\[
2(1-3r^2)(j-1)=r^6+5r^4+11r^2-1=P_-P_+.
\]
Since $P_+(a)=0$ and $1-3a^2>0$, we have $j(a)=1$.

In the first nonconstant term of \eqref{fuss:H}, use $t=q(r)$; in the second use $t=q(r)^2$, so $dt=2qq'\fussdd r$ and $\log t=2\log q$. This gives
\begin{align*}
H&=\frac{7\pi^2}{24}+\int_0^a\frac{jq'\log q}{1-q}\fussdd r
 +3\int_0^a\frac{jqq'\log q}{1-q^2}\fussdd r.
\end{align*}
Combining fractions, we obtain
\begin{equation}\label{fuss:Fint}
 H=\frac{7\pi^2}{24}+\int_0^a\log q\,F\fussdd r,
 \qquad F=jq'\frac{1+4q}{1-q^2}.
\end{equation}
Both substitutions are valid on truncated intervals because $q$ is strictly increasing; the limits exist because $q=4r+O(r^3)$ near zero, $j,q'$ are bounded on $[0,a]$, and $\log q/(1-q)\to-1$ as $q\uparrow1$.

\subsection{Rational decomposition and cancellation}
The rational identity we need is
\begin{equation}\label{fuss:decomp}
F=2+\frac9{2(1+r)}+\frac{15}{2(r-1)}-\frac{3P_-'}{2P_-}-\frac{5P_+'}{2P_+}.
\end{equation}
For a direct verification, expansion gives
\[
1+q=\frac{(1+r)P_-}{(1+r^2)^2},\qquad
1-q=\frac{(1-r)(-P_+)}{(1+r^2)^2},\qquad
jq'=\frac{2(1+4r^2+r^4)}{(1+r^2)^2}.
\]
Let $D=2(1-r^2)P_-P_+$. Multiplying the left-hand side of \eqref{fuss:decomp} by $D$ gives
\[
DF=-4(r^4+4r^2+1)(r^4+2r^2+16r+1).
\]
The right-hand side multiplied by $D$ is
\begin{align*}
&4(1-r^2)P_-P_+ +9(1-r)P_-P_+ -15(1+r)P_-P_+\\
&\qquad -3(1-r^2)P_-'P_+-5(1-r^2)P_+'P_-.
\end{align*}
Inserting the two cubic polynomials and their derivatives gives the same polynomial, namely
\[
-4(r^8+6r^6+16r^5+10r^4+64r^3+6r^2+16r+1).
\]
Here $D\ne0$ for $0<r<a$: $P_->0$ since $3r-r^2>0$, and $P_+<0$ by strict monotonicity and $P_+(a)=0$. This proves \eqref{fuss:decomp}.

Define
\[
L=6\log(1+r)+10\log(1-r)-8\log(1+r^2),
\]
\[
\Lambda=L-\frac32\log(1+q)-\frac52\log(1-q).
\]
All logarithms are real: $0<r<a<1/3$ and $0<q<1$. Using the factorizations above, one obtains
\[
\Lambda=\frac92\log(1+r)+\frac{15}{2}\log(1-r)-\frac32\log P_--\frac52\log(-P_+).
\]
The terms in $\log(1+r^2)$ cancel because $-8+3+5=0$. Since $d\log(-P_+)/dr=P_+'/P_+$, differentiation and \eqref{fuss:decomp} give $F=2+\Lambda'$ without invoking any complex logarithm.

Integration by parts is performed first on compact subintervals of $(0,a)$. At zero, $q=4r+O(r^3)$, $\log q=\log r+O(1)$ and $\Lambda=O(r)$, so $\Lambda\log q\to0$. At the other endpoint, $1-q=q'(a)(a-r)+O((a-r)^2)$ with $q'(a)>0$. Thus $\log q=O(a-r)$ and $\Lambda=O(1+|\log(a-r)|)$, again giving $\Lambda\log q\to0$. The remaining integral converges: near zero, $\Lambda=O(r)$ and $q'/q=O(r^{-1})$; near $a$, $q'/q$ is bounded and the logarithmic singularity of $\Lambda$ is integrable.

Writing $R=\int_0^a L\fussdd\log q$, integration by parts followed by the substitution $u=q$ gives
\begin{align*}
\int_0^a\log q\,F\fussdd r
&=2\int_0^a\log q\fussdd r-R
+\frac32\int_0^1\frac{\log(1+u)}u\fussdd u
+\frac52\int_0^1\frac{\log(1-u)}u\fussdd u\\
&=2\int_0^a\log q\fussdd r-R-\frac{7\pi^2}{24}.
\end{align*}
Indeed, the series and integral definitions of the dilogarithm \cite[Eqs.~25.12.1, 25.12.2]{DLMF} give the two integrals as $-\Li(-1)=\pi^2/12$ and $-\Li(1)=-\pi^2/6$. For the alternating value, absolute convergence allows us to separate even terms: $\Li(-1)=2\sum_{n\ge1}(2n)^{-2}-\zeta(2)=-\zeta(2)/2$. The weighted sum is $(3/2)(\pi^2/12)-(5/2)(\pi^2/6)=-7\pi^2/24$.

An elementary antiderivative of $\log q=\log4+\log r-2\log(1+r^2)$ is $r\log q+3r-4\arctan r$, as can be checked by differentiation. Since $q(a)=1$ and $r\log q\to0$ at zero, we obtain $\int_0^a\log q\fussdd r=3a-4\arctan a$. Inserting this into \eqref{fuss:Fint} yields
\begin{equation}\label{fuss:Hfinal}
 H=6a-8\arctan a-R.
\end{equation}

For the nonharmonic part, denote its generating function by $Q(x)$ and put $C(x)=\sum_{k\ge0}\fussB x^k/(2k+1)$. The partial fraction decomposition
\[
\frac{4k+1}{(2k+1)(3k+1)(3k+2)}=-\frac1{3k+1}-\frac5{3k+2}+\frac4{2k+1}
\]
follows by multiplying by the common denominator: the resulting numerator on the right is $-(2k+1)(3k+2)-5(2k+1)(3k+1)+4(3k+1)(3k+2)=4k+1$. Using $1/(3k+2)=1/(3k+1)-1/((3k+1)(3k+2))$ gives $Q=5A-6G+4C$. Coefficient comparison also gives $(2\theta+1)C=G/(4-3G)$.

The analytic solution is
\[
 C=\frac G2+\frac{G^2}{2r}\arctan r,\qquad r=\sqrt{G-1}.
\]
To verify it, let $K=(1+r^2)^2/(2r)$ and $B=r(1+r^2)/(1-3r^2)$, so that $2\theta=B\,d/dr$ and $C=(1+r^2)/2+K\arctan r$. For $0<r\le a$,
\[
 K'=-\frac{(1+r^2)(1-3r^2)}{2r^2},\qquad BK'+K=0.
\]
Thus the arctangent terms cancel, leaving
\begin{align*}
(2\theta+1)C
&=\frac{1+r^2}{2}+B\left(r+\frac{K}{1+r^2}\right)\\
&=\frac{1+r^2}{2}+\frac{(1+r^2)(1+3r^2)}{2(1-3r^2)}
=\frac{1+r^2}{1-3r^2}=\frac{G}{4-3G}.
\end{align*}
The apparent singularity at zero is removable: $\arctan r/r=\sum_{n\ge0}(-1)^nr^{2n}/(2n+1)$ for $|r|<1$, obtained by integrating the geometric expansion of $(1+r^2)^{-1}$. Hence the expression is analytic in $r^2=G-1$ near zero. The analytic solution is unique by coefficientwise division by $2k+1$. Since $r^2\le a^2<1$ on our interval, the same power series represents the expression there, and real-analytic continuation gives equality on $[0,x_0]$.

At $r=a$, $G^2=4a$, so $C(x_0)=G/2+2\arctan a$, where $G=G(x_0)$. Therefore
\begin{align*}
Q(x_0)&=\frac{G(8-3G)}2-6G+2G+8\arctan a\\
&=-\frac32G^2+8\arctan a=8\arctan a-6a.
\end{align*}
Adding \eqref{fuss:Hfinal}, the sum in \eqref{fuss:main} is exactly $-R$.

\subsection{Evaluation using a real cubic ladder}
Let $u=2r/(1+r^2)$ and $\sigma=u(a)$. Since $du/dr=2(1-r^2)/(1+r^2)^2>0$ on $[0,a]$, this is a valid change of variable. Direct algebra gives
\[
1\pm u=\frac{(1\pm r)^2}{1+r^2},\qquad L=3\log(1+u)+5\log(1-u),\qquad q=\frac{u^2}{r}.
\]
Here $0<\sigma<1$, since $0<a<1$ and $1+a^2-2a=(1-a)^2>0$. As $q(a)=1$, we have $a=\sigma^2$; the definition of $\sigma$ yields $1+\sigma^4=2\sigma$. Factoring $\sigma^4-2\sigma+1=(\sigma-1)(\sigma^3+\sigma^2+\sigma-1)$ and excluding $\sigma=1$ gives $\sigma+\sigma^2+\sigma^3=1$. This identifies the positive root uniquely, since $s+s^2+s^3$ is strictly increasing for $s\ge0$.

For $r>0$, $d\log q=2d\log u-d\log r$, hence
\[
R=R_1-R_2,\qquad R_1=2\int_0^a L\fussdd\log u,\qquad R_2=\int_0^a L\fussdd\log r.
\]
Both integrals converge: $L=O(r)$ near zero, $u=2r+O(r^3)$, and $L$ is regular at $a<1$. On the real interval $-1<z<1$, the integral definition \cite[Eq.~25.12.2]{DLMF} gives
\[
\Li'(z)=-\frac{\log(1-z)}z,\qquad \Li(0)=0,
\]
with the derivative's removable value $1$ at zero. In particular, $d\Li(-u)/du=-\log(1+u)/u$ by the chain rule. Changing variables in $R_1$ yields
\begin{align*}
R_1&=\int_0^\sigma\frac{6\log(1+u)+10\log(1-u)}u\fussdd u\\
&=-6\Li(-\sigma)-10\Li(\sigma).
\end{align*}
For $R_2$, return to the expression for $L$ in terms of $r$:
\begin{align*}
R_2&=\int_0^a\frac{6\log(1+r)+10\log(1-r)-8\log(1+r^2)}r\fussdd r\\
&=-6\Li(-a)-10\Li(a)+4\Li(-a^2).
\end{align*}
In the last term we used $v=r^2$, which gives $dr/r=dv/(2v)$ and $\int_0^a\log(1+r^2)\,dr/r=-\Li(-a^2)/2$. Substituting $a=\sigma^2$ into $R=R_1-R_2$ yields
\begin{align*}
R={}&-6\Li(-\sigma)-10\Li(\sigma)+6\Li(-\sigma^2)+10\Li(\sigma^2)-4\Li(-\sigma^4).
\end{align*}
The duplication identity is the case $m=2$ of \cite[Eq.~25.12.5]{DLMF}; it also follows directly from the absolutely convergent defining series \cite[Eq.~25.12.1]{DLMF} for $|z|<1$:
\[
\Li(z)+\Li(-z)=2\sum_{n\ge1}\frac{z^{2n}}{(2n)^2}=\frac12\Li(z^2).
\]
Using this identity three times and collecting coefficients gives
\[
R=-4\Li(\sigma)+\Li(\sigma^2)+7\Li(\sigma^4)-2\Li(\sigma^8).
\]
Every argument in this reduction is strictly between $-1$ and $1$, and all logarithms have positive real arguments. The earlier values at $\pm1$ are defined by absolutely convergent series and, for $+1$, an integrable endpoint in the integral representation. Thus no complex analytic continuation or choice of logarithmic branch is required.

The two external evaluations are Lewin's Eqs.~(100b), (100c), on p.~319 of \cite{lewin}, whose Eq.~(99) specifies the same positive root $\sigma+\sigma^2+\sigma^3=1$:
\begin{align*}
\Li(\sigma^4)&=3\Li(\sigma^2)+4\Li(\sigma)-\frac{\pi^2}{2}+4\log^2\sigma,\\
\Li(\sigma^8)&=4\Li(\sigma^4)-\Li(\sigma^2)-4\Li(\sigma)+\frac{\pi^2}{3}-2\log^2\sigma.
\end{align*}
These identities use the ordinary dilogarithm as defined in \cite[Eqs.~(1), (2)]{lewin}. Substituting the second into $R$ gives
\[
 R=4\Li(\sigma)+3\Li(\sigma^2)-\Li(\sigma^4)-\frac{2\pi^2}{3}+4\log^2\sigma.
\]
The first identity reduces this to $\pi^2/2-2\pi^2/3=-\pi^2/6$. Since the original series equals $-R$, the assertion follows.\hfill$\square$

\section{Quartic beta moments and formulas (4.19) and (4.20)}\label{sec:quartic}
We first establish the polylogarithmic identity used for the quartic sums. Related parameter methods for reciprocal-binomial and harmonic series appear in \cite{pain,LiChu2024}. The proofs below also recover some of Sun's earlier evaluations and yield both series in Remark 4.18.
\subsection{Logarithmic beta moments and the main theorem}\label{lerch:local:moments}
For integers $n\ge0$, $s\ge1$, write $H_n^{(s)}=\sum_{j=1}^n j^{-s}$ (the empty sum is zero), and $H_n=H_n^{(1)}$. For $u,v$ positive integers and $p\ge0$ an integer, define
\begin{equation}\label{lerch:eq:moment}
 g_p(x)=\frac{[-\log(1-x)]^p}{p!},\qquad
 M_p(u,v)=\int_0^1 x^{u-1}(1-x)^{v-1}g_p(x)\lerchdd x.
\end{equation}
Here $g_0=1$, and, with the auxiliary convention $g_{-1}=0$ and $M_{-1}=0$, we have $g_p'=g_{p-1}/(1-x)$ for $p\ge0$ on $(0,1)$. For $p\ge0$, each $g_p$ is integrable, with $\int_0^1 g_p(x)\lerchdd x=1$, by the substitution $y=-\log(1-x)$ and the gamma integral.

\begin{lemma}[Harmonic moment formula]\label{lerch:lem:beta}
For positive integers $u,v$, and $|z|<v$,
\begin{equation}\label{lerch:eq:betaGF}
 \sum_{p\ge0}\frac{M_p(u,v)}{\lerchB(u,v)}z^p
 =\frac{\lerchB(u,v-z)}{\lerchB(u,v)}
 =\prod_{j=v}^{u+v-1}(1-z/j)^{-1}.
\end{equation}
In particular, writing $\Delta_s=H_{u+v-1}^{(s)}-H_{v-1}^{(s)}$,
\begin{align}
 M_0(u,v)&=\lerchB(u,v)=\frac{(u-1)!(v-1)!}{(u+v-1)!},\label{lerch:eq:beta}\\
 M_1(u,v)&=\lerchB(u,v)\Delta_1,\qquad
 M_2(u,v)=\tfrac12\lerchB(u,v)(\Delta_1^2+\Delta_2).\label{lerch:eq:firstmom}
\end{align}
More generally $M_p/\lerchB$ is the coefficient of $z^p$ in $\exp(\sum_{s\ge1}\Delta_s z^s/s)$.
\end{lemma}
\begin{proof}
Expand $(1-x)^{-z}=\exp(-z\log(1-x))$ in the Euler beta integral. For $|z|\le r<v$, the absolute sum is bounded by the integrable function $x^{u-1}(1-x)^{v-r-1}$. The beta--gamma formula and gamma recurrence \cite[Eqs.~5.12.1, 5.5.1, 5.4.1]{DLMF} give the product and factorial evaluations. Expanding the logarithm of each factor at zero gives the exponential series, and extracting the first two coefficients gives \eqref{lerch:eq:firstmom}.
\end{proof}

Write $\Log$ for the principal logarithm on $\mathbb C\setminus(-\infty,0]$, with argument in $(-\pi,\pi)$. We take the principal polylogarithm $\operatorname{Li}_s$ on $\mathbb C\setminus[1,\infty)$, agreeing with $\sum_{n\ge1}z^n/n^s$ for $|z|<1$. For positive integer $s$, the integral representation \cite[Eq.~25.12.11]{DLMF} is
\begin{equation}\label{lerch:eq:polyint}
 \operatorname{Li}_s(h)=\frac{h}{(s-1)!}\int_0^\infty\frac{y^{s-1}}{e^y-h}\lerchdd y,\qquad h\notin[1,\infty).
\end{equation}

\begin{theorem}[Polylogarithmic identity with exact remainder]\label{lerch:thm:q}
Let $q\ge2$, $p\ge0$ be integers and let $t\in\mathbb C$ satisfy
\[
 f(x)=x^{q-1}(1-x),\quad m=f(t),\quad |m|>M_q:=\frac{(q-1)^{q-1}}{q^q}.
\]
Define the polynomial (with its removable value at $x=t$)
\begin{equation}\label{lerch:eq:w}
 w(x)=q\frac{m-f(x)}{x-t}+f'(x)=\sum_{j=0}^{q-2}w_jx^j,
 \qquad u_{j,k}=(q-1)(k-1)+j+1.
\end{equation}
For $k\ge1$, put
\begin{equation}\label{lerch:eq:Ak}
 a_{p,k}=\sum_{j=0}^{q-2}w_jM_p(u_{j,k},k)
 +\frac1k M_{p-1}((q-1)k+1,k).
\end{equation}
Then the series is absolutely convergent and
\begin{equation}\label{lerch:eq:generalq}
 \boxed{\displaystyle\sum_{k=1}^\infty\frac{a_{p,k}}{m^k}
 =q\operatorname{Li}_{p+1}\!\left(\frac1{1-t}\right).}
\end{equation}
For every integer $N\ge0$, the exact remainder is
\begin{equation}\label{lerch:eq:remainder}
 R_N=q\operatorname{Li}_{p+1}\!\left(\frac1{1-t}\right)-\sum_{k=1}^N\frac{a_{p,k}}{m^k}
 =q\int_0^1\frac{g_p(x)}{x-t}\left(\frac{f(x)}m\right)^N\lerchdd x.
\end{equation}
In particular, with $r=M_q/|m|$ and $\delta=\operatorname{dist}(t,[0,1])>0$,
\begin{equation}\label{lerch:eq:bound}
 |R_N|\le \frac{q}{\delta}r^N.
\end{equation}
\end{theorem}
\begin{proof}
Since $f'(x)=x^{q-2}(q-1-qx)$, the maximum of $f$ on $[0,1]$ is $M_q$, attained at $(q-1)/q$. Thus $t\notin[0,1]$, $\delta>0$, and $|f(x)/m|\le r<1$. Polynomial division gives
\[
 \frac{m-f(x)}{x-t}=x^{q-1}+(t-1)\sum_{j=0}^{q-2}t^{q-2-j}x^j.
\]
Multiplying by $x-t$ verifies the identity by telescoping. The leading term of $q(m-f)/(x-t)$ cancels that of $f'$, giving \eqref{lerch:eq:w} and explicitly
\begin{equation}\label{lerch:eq:wexplicit}
 w(x)=(qt-1)x^{q-2}+q(t-1)\sum_{j=0}^{q-3}t^{q-2-j}x^j,
\end{equation}
where the sum is empty for $q=2$.

By \eqref{lerch:eq:moment}, the first term of \eqref{lerch:eq:Ak} is $\int_0^1 w f^{k-1}g_p\lerchdd x$. The second is $k^{-1}\int_0^1 f^k g_{p-1}/(1-x)\lerchdd x$. Integrating by parts on truncated intervals gives
\begin{equation}\label{lerch:eq:ibp}
 \int_0^1 f'f^{k-1}g_p\lerchdd x=-\frac1k\int_0^1 f^k\frac{g_{p-1}}{1-x}\lerchdd x.
\end{equation}
Indeed $f^k g_p$ vanishes at both endpoints: at one it is $O((1-x)^k|\log(1-x)|^p)$, and at zero $f^k=O(x^{(q-1)k})$ while $g_p$ is bounded. The integrands are absolutely integrable by the same endpoint estimates. Substitution of \eqref{lerch:eq:w} and \eqref{lerch:eq:ibp} cancels the second term of \eqref{lerch:eq:Ak} at every index:
\begin{equation}\label{lerch:eq:telesc}
 \frac{a_{p,k}}{m^k}=q\int_0^1\frac{g_p(x)}{x-t}
 \left[\left(\frac{f(x)}m\right)^{k-1}-\left(\frac{f(x)}m\right)^k\right]\lerchdd x.
\end{equation}
This finite telescoping identity is the key step. Summing from $1$ to $N$ leaves $q\int_0^1 g_p(x)(1-(f/m)^N)/(x-t)\lerchdd x$. The series is absolutely convergent: \eqref{lerch:eq:telesc} bounds the $k$th term in modulus by $q(1+r)r^{k-1}/\delta$. Even the individual moment series converge absolutely, since the first integrands are bounded after summing moduli by $\sum_j |w_j| g_p/(|m|(1-r))$, and the correction by $x^{q-1}g_{p-1}/(|m|(1-r))$, both integrable. The exact remainder integral is bounded by $qr^N/\delta$, using $\int g_p=1$.

Finally set $h=(1-t)^{-1}$. If $h\in[1,\infty)$ then $t\in[0,1)$, a contradiction. Substituting $u=1-x$ and then $y=-\log u$ gives
\[
 \int_0^1\frac{g_p(x)}{x-t}\lerchdd x
 =\frac{h}{p!}\int_0^1\frac{(-\log u)^p}{1-hu}\lerchdd u
 =\frac{h}{p!}\int_0^\infty\frac{y^p}{e^y-h}\lerchdd y
 =\operatorname{Li}_{p+1}(h).
\]
The integrals are absolutely convergent by $h\notin[1,\infty)$, and \eqref{lerch:eq:polyint} specifies the principal value without further branch choices. This proves \eqref{lerch:eq:generalq}--\eqref{lerch:eq:bound}.
\end{proof}

\paragraph{Reciprocal-binomial structure.} All moments in \eqref{lerch:eq:Ak} are a rational function of $k$ times $\binom{qk}{k}^{-1}$, multiplied by harmonic polynomials from \eqref{lerch:eq:betaGF}. For example,
\[
 \lerchB(u_{j,k},k)\binom{qk}{k}=\frac{((q-1)(k-1)+j)!\,(qk)!}{k\,((q-1)k)!\,(qk-q+1+j)!},\quad
 \lerchB((q-1)k+1,k)=\frac1{k\binom{qk}{k}}.
\]
These follow by finite factorial cancellation. In particular $p=1$ yields the dilogarithmic identity with correction $1/(k^2\binom{qk}{k})$. For $p=0$ the correction in \eqref{lerch:eq:Ak} is zero by convention, since $g_0'=0$; the right side is then $q\operatorname{Li}_1(h)=-q\Log(1-h)$, where $h=(1-t)^{-1}$, with the same remainder and bound.

\subsection{Quartic specialization}\label{lerch:local:quartic}
For $k\ge1$ define
\begin{gather*}
 A_k=(3k-1)(3k-2),\quad B_k=k(k+1),\quad C_k=k(4k-1),\\
 d_k=kA_k\binom{4k}{k},\quad L_k=H_{4k-1}-H_{k-1}.
\end{gather*}
\begin{corollary}[Quartic identity]\label{lerch:thm:quartic}
Let $m=t^3(1-t)$ with $t\in\mathbb C$ and $|m|>27/256$. Put
\begin{align*}
 a&=4t^3-1,& b&=-4t(t-1)(t+1),& c&=4t(t-1)(2t+1),\\
 P_t(k)&=aA_k+bB_k+cC_k, & R_t(k)&=b(2k+1)+c(5k-1)-\frac{3A_k}{4k}.
\end{align*}
Then
\begin{equation}\label{lerch:eq:main}
 \sum_{k\ge1}\frac{P_t(k)L_k-R_t(k)}{d_k m^k}=3\Li\left(\frac1{1-t}\right).
\end{equation}
\end{corollary}
\begin{proof}
For $q=4$, \eqref{lerch:eq:wexplicit} reads $w(x)=(4t-1)x^2+4t(t-1)x+4t^2(t-1)=ax^2+b(1-x)^2+c(1-x)$ by expansion. The factorial formula gives
\begin{equation}\label{lerch:eq:moments}
 \frac{A_k}{d_k}=\tfrac34\lerchB(3k,k),\quad \frac{B_k}{d_k}=\tfrac34\lerchB(3k-2,k+2),\quad
 \frac{C_k}{d_k}=\tfrac34\lerchB(3k-2,k+1).
\end{equation}
Indeed the ratios of the latter two beta moments to the first are $B_k/A_k$ and $C_k/A_k$, while $\lerchB(3k,k)=4/[3k\binom{4k}{k}]$. Multiplying $f^{k-1}$ by the three basis terms $x^2,(1-x)^2,1-x$ gives precisely these beta kernels. Their harmonic factors at $p=1$ are $L_k$, $L_k-1/k-1/(k+1)$ and $L_k-1/k-1/(4k-1)$ by \eqref{lerch:eq:firstmom}. The latter corrections multiplied by $B_k,C_k$ give $2k+1,5k-1$. Finally $3/(4k^2\binom{4k}{k})=3A_k/(4kd_k)$. Thus multiplying \eqref{lerch:eq:generalq} by $3/4$ yields \eqref{lerch:eq:main}.
\end{proof}
\subsection{Quartic applications at logarithmic order zero}\label{lerch:sec:extra}
We retain the notation of Section~\ref{lerch:local:quartic}. For the logarithmic order $p=0$, the same beta moments in \eqref{lerch:eq:moments}, with no harmonic factors or correction, give
\begin{equation}\label{lerch:eq:quarticzero}
 \sum_{k\ge1}\frac{P_t(k)}{d_km^k}=3\operatorname{Li}_1((1-t)^{-1})=-3\Log\left(\frac{t}{t-1}\right).
\end{equation}

\subsubsection{Recovery of Sun's Theorem 1.3}
The following table gives $m=t^3(1-t)$ and the polynomial $P_t(k)/\lambda$ obtained by expansion. Dividing \eqref{lerch:eq:quarticzero} by $\lambda$ recovers all four identities of Sun's Theorem 1.3 \cite[p.~3]{Sun}.
\begin{center}
\begin{tabular}{rrrll}
\hline
$t$&$m$&$\lambda$&$P_t(k)/\lambda$& Series value\\ \hline
$-1$&$-2$&$-1$&$77k^2-53k+10$&$-3\log 2$\\
$2$&$-8$&$1$&$415k^2-343k+62$&$-3\log 2$\\
$-2$&$-24$&$-3$&$187k^2-131k+22$&$\log(2/3)$\\
$4$&$-192$&$3$&$1261k^2-989k+170$&$\log(3/4)$\\ \hline
\end{tabular}
\end{center}
Here the series value refers to $\sum_{k\ge1} P_t(k)/(\lambda d_km^k)$. The rows correspond, in order, to (1.5)--(1.8) of \cite{Sun}. All logarithm arguments are positive.

\subsubsection{Formula (4.19) and its non-harmonic precursor (1.3)}
Define Sun's constant \cite[Eq.~1.14]{Sun}
\[
 K=\sum_{n\ge0}\left(\frac{1}{(3n+1)^2}-\frac{1}{(3n+2)^2}\right).
\]
Take $t=1+i/\sqrt3$, so $m=8/9$ and $(1-t)^{-1}=i\sqrt3$. Direct expansion of the quartic coefficients gives
\[
 \operatorname{Im}P_t(k)=\frac{4\sqrt3}{9}(95k^2-84k+16),\quad
 \operatorname{Im}R_t(k)=\frac{4\sqrt3}{9}(25k-12).
\]
Taking imaginary parts in \eqref{lerch:eq:main} and multiplying by $m/(4\sqrt3/9)$ gives
\begin{equation}\label{lerch:eq:sun419}
 \sum_{k\ge1}\frac{(95k^2-84k+16)L_k-25k+12}{d_k}
 \left(\frac98\right)^{k-1}=2\sqrt3\operatorname{Im}\Li(i\sqrt3).
\end{equation}
To evaluate the right side, let $C(\phi)=\sum_{n\ge1}\sin(n\phi)/n^2$. The classical integral \cite[Eq.~25.12.9]{DLMF} (or integration of the Abel-regularized logarithmic series) gives $C(\phi)=-\int_0^\phi\log(2\sin(u/2))\lerchdd u$ for $0\le\phi\le2\pi$. Splitting the absolutely convergent sine series into residue classes modulo three gives $C(2\pi/3)=\sqrt3 K/2$. Separating even and odd indices gives $C(2\phi)=2(C(\phi)+C(\phi+\pi))$, whence $C(\pi/3)=\tfrac32 C(2\pi/3)$ using $C(4\pi/3)=-C(2\pi/3)$.
By the principal dilogarithm derivative along the imaginary axis,
\begin{align*}
 \operatorname{Im}\Li(i\sqrt3)&=\int_0^{\sqrt3}\frac{\arctan u}{u}\lerchdd u\\
 &=\frac{\pi}{6}\log3-\int_0^{\pi/3}\log(\tan v)\lerchdd v\\
 &=\frac{\pi}{6}\log3+\frac12\{C(2\pi/3)+C(\pi/3)\}
 =\frac{\pi}{6}\log3+\frac{5\sqrt3}{8}K.
\end{align*}
The derivative of the principal dilogarithm gives $\frac{\mathrm d}{\mathrm du}\operatorname{Im}\Li(iu)=\arctan u/u$ for $u>0$, with a removable value at zero. Integration by parts and $v=\arctan u$ give the second line; the lower boundary term $\arctan u\log u$ tends to zero. More explicitly, for $0<\alpha<\pi/2$,
\[
 \int_0^\alpha\log(2\sin v)\lerchdd v=-\tfrac12 C(2\alpha),\qquad
 \int_0^\alpha\log(2\cos v)\lerchdd v=\tfrac12 C(\pi-2\alpha),
\]
where the second equality uses $C(\pi)=0$. Subtracting these equations at $\alpha=\pi/3$ gives the third line. The logarithmic singularity at zero is integrable. Thus \eqref{lerch:eq:sun419} equals $\pi\log3/\sqrt3+15K/4$, exactly Sun's (4.19), previously proved by Le Lan~\cite[Theorem 2(i)]{LeLan}. The same parameter in \eqref{lerch:eq:quarticzero} gives Sun's (1.3):
\[
 \sum_{k\ge1}\frac{95k^2-84k+16}{d_k}\left(\frac98\right)^{k-1}
 =2\sqrt3\operatorname{Im}\operatorname{Li}_1(i\sqrt3)=\frac{2\pi}{\sqrt3},
\]
since $\arg(1-i\sqrt3)=-\pi/3$.

\subsubsection{Formula (4.20): two roots with the same parameter \texorpdfstring{$m$}{m}}
Set $m=1/9>27/256$, $f=x^3(1-x)$, $D=1-9f$, and
\[
 A(x)=x^2-\left(\frac12+\frac{i\sqrt3}{6}\right)x-\frac16+\frac{i\sqrt3}{6},\qquad
 W(x)=-3x^2+6x-2.
\]
For real $x$, multiplication gives $D(x)=9|A(x)|^2$, and the polynomial identity $m-f(x)=A(x)\overline{A(\bar x)}$ holds for complex $x$. If $t_1,t_2$ are the roots of $A$ (counted with multiplicity), then $f(t_j)=m$, and both satisfy Theorem~\ref{lerch:thm:q}. For $0\le x<1$, $\operatorname{Im}A(x)=\sqrt3(1-x)/6>0$, and $A(1)=1/3$. Thus $\theta(x)=\arg A(x)$ extends continuously on $[0,1]$ with $\theta(0)=2\pi/3$, $\theta(1)=0$. Direct multiplication by $\overline{A(x)}$ gives
\begin{equation}\label{lerch:eq:angle}
 \theta'(x)=\operatorname{Im}\frac{A'(x)}{A(x)}=-\frac{\sqrt3}{2}\frac{W(x)}{D(x)}.
\end{equation}
For clarity, $\operatorname{Im}(A'\overline A)=-\sqrt3 W/18$ and $|A|^2=D/9$.
Let $w_{t_j}$ denote the polynomial weight in \eqref{lerch:eq:w} for the root $t_j$. Since $A$ is monic, $A'/A=1/(x-t_1)+1/(x-t_2)$, also if the roots coincide. Neither root lies on $[0,1]$, because $m>\max_{[0,1]} f$. Thus on this interval
\[
 w_{t_1}(x)+w_{t_2}(x)=4(m-f(x))\frac{A'(x)}{A(x)}+2f'(x).
\]
As $m,f,f'$ are real, its imaginary part is $4(m-f)\theta'=-2\sqrt3 W/9$ by \eqref{lerch:eq:angle} and $m-f=D/9$. Write $P_0(k)=13k^2-15k+2=A_k-4B_k+2C_k$. Since $W=x^2-4(1-x)^2+2(1-x)$, \eqref{lerch:eq:moments} shows that
\begin{equation}\label{lerch:eq:Wmoment}
 \int_0^1 f(x)^{k-1}W(x)\lerchdd x=\frac{4P_0(k)}{3d_k}.
\end{equation}
Consequently, by \eqref{lerch:eq:quarticzero} (or its integral proof), the sum of the imaginary parts of the two order-zero quartic identities is $-2\sqrt3\sum_{k\ge1}9^{k-1}P_0(k)/d_k=3\int_0^1\theta'(x)\lerchdd x=-2\pi$. Hence
\begin{equation}\label{lerch:eq:sun420}
 \sum_{k\ge1}\frac{9^{k-1}P_0(k)}{d_k}=\frac\pi{\sqrt3}.
\end{equation}
This recovers (4.20), previously proved by Le Lan~\cite[Theorem 1(i), Eq.~(1.1), Section 3.1, p.~8]{LeLan}. No explicit solution of the quadratic is required.

\subsubsection{The two identities in Sun's Remark 4.18}\label{lerch:sec:remark418}
In \cite[p.~20, Remark 4.18]{Sun} (\href{https://arxiv.org/pdf/2307.03086v10#page=20}{original PDF, p.~20}), Sun proposes two unnumbered evaluations as sufficient conditions for (4.20), but reports that his integration method in Section 2 of the cited paper does not establish either. We prove both by rational reduction to (4.20). The latter is already established in Le Lan~\cite[Theorem 1(i), Eq.~(1.1), Section 3.1, p.~8]{LeLan} (\href{https://arxiv.org/pdf/2609.22304v2#page=8}{original PDF, p.~8}), and independently recovered in \eqref{lerch:eq:sun420}. Thus either proof of (4.20) may serve as the starting point.
\begin{theorem}\label{lerch:thm:remark418}
Both evaluations in Sun's Remark 4.18 hold:
\begin{align}
 T_1&:=\sum_{k\ge1}\frac{(221k^2-6411k+844)9^{k-1}}{k\binom{4k}{k}}
 =243-\frac{20\pi}{\sqrt3},\label{lerch:eq:remark418a}\\
 T_2&:=\sum_{k\ge1}\frac{(65k^2-1829k-580)9^{k-1}}{(4k+1)\binom{4k}{k}}
 =52+\frac{8\pi}{3\sqrt3}.\label{lerch:eq:remark418b}
\end{align}
\end{theorem}
\begin{proof}
Retain $f=x^3(1-x)$, $D=1-9f$, $W=-3x^2+6x-2$, and set $r=9f$. Since $0\le r\le243/256<1$, $D\ge13/256$ on $[0,1]$. Write $S_0$ for the series in \eqref{lerch:eq:sun420}. Equation~\eqref{lerch:eq:Wmoment} and geometric summation give
\begin{equation}\label{lerch:eq:remark418base}
 \int_0^1\frac{W}{D}\lerchdd x=\frac43 S_0=\frac{4\pi}{3\sqrt3}.
\end{equation}
This is also exactly the rational integral evaluated in \cite[Section 3.1, p.~8]{LeLan}.
By the factorial beta formula \eqref{lerch:eq:beta},
\begin{align*}
 \frac1{k\binom{4k}{k}}&=\frac34\lerchB(3k,k)=\frac34\int_0^1 x^2 f^{k-1}\lerchdd x,\\
 \frac1{(4k+1)\binom{4k}{k}}&=\lerchB(3k+1,k+1)=\int_0^1 f^k\lerchdd x.
\end{align*}
Both series converge absolutely, and termwise integration is legitimate by uniform absolute convergence of the integrand series: the weights $x^2,f$ are bounded and the remaining terms are bounded by a constant times $(1+k^2)(243/256)^{k-1}$. Differentiating the geometric series gives $\sum_{k\ge1} k r^{k-1}=D^{-2}$ and $\sum_{k\ge1} k^2r^{k-1}=(1+r)D^{-3}$. Consequently $T_i=\int_0^1 R_i(x)\lerchdd x$, where
\begin{align*}
 R_1&=\frac{3x^2}{4}\left(\frac{221(1+r)}{D^3}-\frac{6411}{D^2}+\frac{844}{D}\right),\\
 R_2&=f\left(\frac{65(1+r)}{D^3}-\frac{1829}{D^2}-\frac{580}{D}\right).
\end{align*}
The following explicit rational certificates eliminate all higher-order poles:
\begin{align*}
 U_1={}&D(-588x^3+249x^2+123x+54)\\
 &+816x^3-204x^2-153x-459/4,\\
 U_2={}&D(-6x^3+9x^2-51x+12)\\
 &+60x^3-15x^2-(85x+80)/9.
\end{align*}
They satisfy
\begin{align}
 R_1&=\left(\frac{U_1}{D^2}\right)'-15\frac WD,\label{lerch:eq:remark418cert1}\\
 R_2&=\left(\frac{U_2}{D^2}\right)'+2\frac WD+\frac{580}{9}.\label{lerch:eq:remark418cert2}
\end{align}
For reproducibility, these are polynomial identities after multiplication by $D^3$. Specifically, substitute $D=1-9x^3+9x^4$, $D'=9x^2(4x-3)$ and expand the two equalities
\begin{align*}
 DU_1'-2D'U_1&=\tfrac34x^2[221(1+r)-6411D+844D^2]+15WD^2,\\
 DU_2'-2D'U_2&=f[65(1+r)-1829D-580D^2]-2WD^2-\tfrac{580}{9}D^3.
\end{align*}
The certificates can also be found by equating coefficients with $U_i=D A_i+B_i$, where $A_i,B_i$ are polynomials of degree at most three. No symbolic-integration oracle or numerical approximation is required to verify them. Since $D(0)=D(1)=1$, their boundary terms are
\[
 U_1(0)=-243/4,\quad U_1(1)=729/4,\qquad
 U_2(0)=28/9,\quad U_2(1)=-28/3.
\]
Integration of \eqref{lerch:eq:remark418cert1}--\eqref{lerch:eq:remark418cert2} therefore gives the exact relations
\begin{equation}\label{lerch:eq:remark418equiv}
 T_1=243-20S_0,\qquad T_2=52+\tfrac83 S_0.
\end{equation}
Substituting \eqref{lerch:eq:sun420} proves both evaluations. Moreover, each evaluation is equivalent to (4.20), since the respective coefficients of $S_0$ are nonzero. This also establishes the converse to the implications mentioned by Sun.
\end{proof}
These are consequences of the already proved (4.20) together with the rational certificates above. We do not claim priority over other possible derivations of the unnumbered identities.

\section{Formulas (4.21) and (4.22)}\label{sec:bw}
We evaluate (4.21) by the Bloch--Wigner dilogarithm and then use a linear relation to derive (4.22).
\subsection{Statement and context}
For integers $n\geq 1$, let $H_n=\sum_{j=1}^n j^{-1}$ and $H_0=0$. Define
\[
 P(k)=13k^2-15k+2,\qquad d_k=k(3k-1)(3k-2)\binom{4k}{k}.
\]
Let $\chi_{-3}$ be the real character modulo $3$, equal to $0,1,-1$ on the residue classes $0,1,2$ respectively. In accordance with Sun's notation \cite[p.~4, Eq.~(1.14)]{Sun}, put
\begin{equation}\label{bw:eq:K}
 K=L(2,\chi_{-3})=\sum_{n=0}^{\infty}\left(\frac1{(3n+1)^2}-\frac1{(3n+2)^2}\right).
\end{equation}
In particular, $K$ is not Catalan's constant, denoted by $G$ in \cite[Eq.~(1.13)]{Sun}.
\begin{theorem}[Sun's formula (4.21)]\label{bw:thm:main}
The series below converges absolutely and satisfies
\begin{equation}\label{bw:eq:main}
 S:=\sum_{k=1}^{\infty}\frac{9^{k-1}}{d_k}
 \left[P(k)(3H_{2k-1}-4H_{k-1})+12(4k-1)\right]=\frac{27}{4}K.
\end{equation}
\end{theorem}
The statement is the first identity of Conjecture 4.19 in \cite[p.~20, Eq.~(4.21)]{Sun}, version 10 (6 February 2026). Sun's Remark 4.20 identifies the nonharmonic series (4.20) as motivation. The beta-moment basis also occurs in Le Lan \cite[Lemmas 1--2, Eqs.~(2.1), (2.3)--(2.5)]{LeLan}. We reproduce those moments and use the classical Bloch--Wigner identities from Zagier \cite[Ch.~I, \S3, pp.~10--11]{Zagier}; no neighboring conjectural evaluation is assumed.

\subsection{The beta-moment and harmonic generating-function reductions}\label{bw:local:reduction}
\subsubsection{Three beta moments}
Write $B(u,v)=\int_0^1 x^{u-1}(1-x)^{v-1}\bwdd x$ for $u,v>0$. By the beta--gamma identity and $\Gamma(n+1)=n!$ (\cite[Eqs.~5.12.1 and 5.4.1]{DLMF}), for positive integers $u,v$,
\begin{equation}\label{bw:eq:beta}
 B(u,v)=\frac{(u-1)!(v-1)!}{(u+v-1)!}.
\end{equation}
Set
\[
 a_k=(3k-1)(3k-2),\quad b_k=k(k+1),\quad c_k=k(4k-1),\quad f(x)=x^3(1-x).
\]
For $k\geq1$ the following table records the moments; all arguments of $B$ are positive, including at $k=1$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Weight $g(x)$ & $\displaystyle\int_0^1 f(x)^{k-1}g(x)\bwdd x$ & Value after multiplication by $3/4$\\
\midrule
$x^2$ & $B(3k,k)$ & $a_k/d_k$\\
$(1-x)^2$ & $B(3k-2,k+2)$ & $b_k/d_k$\\
$1-x$ & $B(3k-2,k+1)$ & $c_k/d_k$\\
\bottomrule
\end{tabular}
\end{center}
For verification, $d_k=k a_k(4k)!/[k!(3k)!]$. The first moment is $(3k-1)!(k-1)!/(4k-1)!=4/(3k\binom{4k}{k})$. By \eqref{bw:eq:beta} the ratios of the second and third moments to the first are $k(k+1)/a_k$ and $k(4k-1)/a_k$ respectively. These give the stated table independently of the literature. The first two moments agree with \cite[Lemma 2, Eqs.~(2.3)--(2.4)]{LeLan}. In Eq.~(2.5), p.~4, of that source (arXiv version 2), the exponent $3k-1$ on the integration variable is a typographical error: it must be $3k-3$. Indeed the third moment in our table is $B(3k-2,k+1)$, so multiplication by $3/4$ gives
\[
 \frac{4k-1}{(3k-1)(3k-2)\binom{4k}{k}}
 =\frac34\int_0^1 x^{3k-3}(1-x)^k\,\mathrm dx.
\]
All subsequent uses here rely on the beta--gamma derivation above, not on the misprinted integral.

The polynomial decompositions needed here are
\begin{align}
 P(k)&=a_k-4b_k+2c_k,\\
 12(4k-1)&=-6a_k+6b_k+12c_k.
\end{align}
Indeed $a_k=9k^2-9k+2$, $b_k=k^2+k$, $c_k=4k^2-k$; comparison of the three coefficients proves both equalities. Put
\begin{align}
 W(x)&=\frac34[x^2-4(1-x)^2+2(1-x)]
      =\frac34(-3x^2+6x-2),\label{bw:eq:W}\\
 R(x)&=\frac34[-6x^2+6(1-x)^2+12(1-x)]
      =\frac{27}{2}-18x.\label{bw:eq:R}
\end{align}
If $z=9f(x)$, the table gives exactly
\begin{equation}\label{bw:eq:weights}
 \int_0^1 W(x)z^{k-1}\bwdd x=\frac{9^{k-1}P(k)}{d_k},\qquad
 \int_0^1 R(x)z^{k-1}\bwdd x=\frac{9^{k-1}12(4k-1)}{d_k}.
\end{equation}

\subsubsection{Harmonic generating function}
For real $|s|<1$, absolute convergence and the logarithmic power series (\cite[Eq.~4.6.1]{DLMF}) give
\[
 F(s):=\sum_{n\geq0}H_ns^n
 =\frac{1}{1-s}\sum_{j\geq1}\frac{s^j}{j}
 =-\frac{\log(1-s)}{1-s}.
\]
For $0<s<1$, put $z=s^2$ and $T=\artanh(s)/s$, where $\artanh(s)=\frac12\log((1+s)/(1-s))$. Extracting odd powers and simplifying over the common denominator gives
\[
 \sum_{k\geq1}H_{2k-1}z^{k-1}
 =\frac{F(s)-F(-s)}{2s}
 =\frac{T-\tfrac12\log(1-z)}{1-z}.
\]
Subtracting $4F(z)$ from three times this expression yields
\begin{equation}\label{bw:eq:combinedGF}
 \sum_{k\geq1}(3H_{2k-1}-4H_{k-1})z^{k-1}
 =\frac{3T+\tfrac52\log(1-z)}{1-z}.
\end{equation}
These identities extend to $z=0$ by continuity, with $T(0)=1$.

\subsubsection{Absolute convergence and the integral for the series}
Because $f'(x)=x^2(3-4x)$, the maximum of $f$ on $[0,1]$ is $27/256$ at $x=3/4$. Consequently
\begin{equation}\label{bw:eq:bound}
 0\leq z=9f(x)\leq r_0:=243/256<1.
\end{equation}
Also $0\leq M_k:=H_{2k-1}-H_{k-1}\leq1$ (there are $k$ terms each at most $1/k$) and $H_{k-1}\leq k-1$. The absolute value of the $k$th integrand obtained from \eqref{bw:eq:weights} is bounded by
\[
 (\|W\|_\infty(k+2)+\|R\|_\infty)r_0^{k-1}.
\]
The sum of these bounds is finite. Integrating the bounds proves absolute convergence of \eqref{bw:eq:main}, and the Weierstrass majorant test and dominated convergence permit termwise integration. Set $D=1-z>0$. Geometric summation of the $R$ term and \eqref{bw:eq:combinedGF} give
\begin{equation}\label{bw:eq:realint}
 S=\int_0^1\frac{W(x)\left(\frac52\log D+3\frac{\artanh\sqrt z}{\sqrt z}\right)+R(x)}{D}\bwdd x.
\end{equation}
All apparent singularities at $z=0$ are removable because $\artanh s/s\to1$. No complex logarithms have entered the proof so far.

\subsection{Rationalization and an exact derivative}\label{bw:local:rational}
Make the substitution
\begin{equation}\label{bw:eq:sub}
 x=\frac{v^2}{1+v^2},\quad h=1+v^2,\quad
 \frac{\bwdd x}{\bwdd v}=\frac{2v}{h^2},\quad
 s=\sqrt z=\frac{3v^3}{h^2},\qquad 0<v<\infty.
\end{equation}
The map is a smooth strictly increasing bijection from $(0,\infty)$ onto $(0,1)$. Moreover $0<s\leq\sqrt{r_0}<1$. Set
\begin{equation}\label{bw:eq:Apm}
 E_\pm=h^2\mp3v^3,\qquad A_\pm(v)=\frac{3(v^2\mp2v+2)}{4E_\pm},\qquad
 L_\pm(v)=\log(1\mp s).
\end{equation}
Both $E_\pm=h^2(1\mp s)$ are strictly positive. In particular $\log D=L_++L_-$ and $\artanh s=(L_--L_+)/2$.

The following three identities follow from the substitution without a separate partial-fraction calculation. Since $W=3(h^2-3)/(4h^2)$ and $x'=2v/h^2$,
\[
 \frac{Wx'}s=\frac{h^2-3}{2v^2h^2},\qquad
 A_\pm=\frac{1}{2v^2}+\frac{Wx'}{2s(1\mp s)}.
\]
Indeed, the second right-hand side equals
\[
 \frac{2(h^2\mp3v^3)+h^2-3}{4v^2 E_\pm}
 =\frac{3(v^2\mp2v+2)}{4E_\pm},
\]
using $h^2-1=v^2(v^2+2)$. Adding and subtracting these two expressions yields
\begin{equation}\label{bw:eq:rationalpair}
 \frac{Wx'}D=A_+-A_-,\qquad
 \frac{3Wx'}{sD}=3(A_++A_-)-\frac3{v^2}.
\end{equation}
Finally, $s'=3v^2(3-v^2)/h^3$ and \eqref{bw:eq:R} give
\[
 Rx'=\left(\frac{27}2-\frac{18v^2}{h}\right)\frac{2v}{h^2}
 =\frac{9v(3-v^2)}{h^3}=\frac{3s'}v.
\]

Let $J(v)$ denote the integrand of \eqref{bw:eq:realint} after \eqref{bw:eq:sub}, so $S=\int_0^\infty J(v)\bwdd v$. Substitution of \eqref{bw:eq:rationalpair} and $Rx'=3s'/v$, followed by $\log D=L_++L_-$ and $\artanh s=(L_--L_+)/2$, gives
\begin{align}
 J(v)\bwdd v={}&\bwdd\left(\frac{3\artanh s}{v}\right)\notag\\
 &+\left[A_+(L_++4L_-)-A_-(4L_++L_-)\right]\bwdd v.
 \label{bw:eq:rationalint}
\end{align}
In fact the derivative term is $-3\artanh(s)/v^2+3s'/[v(1-s^2)]$. The expression $3\artanh(s)/v$ tends to zero at both ends because $s=O(v^3)$ near zero and $s=O(v^{-1})$ at infinity. Its derivative is respectively $O(v)$ and $O(v^{-3})$ by the formula for $s'$. The remaining terms are integrable since $A_\pm=O(1)$ at zero and $O(v^{-2})$ at infinity and $L_\pm=O(s)$ at both endpoints.

\subsection{The Bloch--Wigner function and complex polynomial identities}
\subsubsection{Conventions and standard functional identities}
Write $\BW$ for the Bloch--Wigner dilogarithm, the continuous single-valued real function on $\mathbb C\cup\{\infty\}$ defined off the classical cut by
\begin{equation}\label{bw:eq:BW}
 \BW(w)=\im\Li(w)+\log|w|\argd(1-w).
\end{equation}
Here $\Li$ is the principal dilogarithm and $\argd(1-w)$ the principal argument (\cite[Eqs.~4.2.2--4.2.3, 25.12.1--25.12.2]{DLMF}). The extension is real analytic away from $0,1,\infty$ and vanishes on the extended real axis (\cite[Ch.~I, \S3, pp.~10--11]{Zagier}). We use its symmetries \cite[p.~11, Eq.~(3)]{Zagier},
\begin{equation}\label{bw:eq:sym}
 \BW(\conj w)=-\BW(w),\quad
 \BW(1-w)=\BW(1/w)=-\BW(w),\quad
 \BW(1/(1-w))=\BW(w),
\end{equation}
and the five-term relation \cite[p.~11, Eq.~(4)]{Zagier}, written after reflection of its last three arguments as
\begin{equation}\label{bw:eq:five}
 \BW(X)+\BW(Y)=\BW(XY)+\BW\left(\frac{X(1-Y)}{1-XY}\right)
 +\BW\left(\frac{Y(1-X)}{1-XY}\right),\qquad XY\ne1.
\end{equation}
The differential used below is
\begin{equation}\label{bw:eq:diff}
 \bwdd\BW(w)=\log|w|\bwdd\argd(1-w)-\log|1-w|\bwdd\argd w.
\end{equation}
Indeed $\Li'(w)=-\Log(1-w)/w$ (\cite[Eq.~25.12.2]{DLMF}); taking imaginary parts of $\bwdd\Li(w)$ and differentiating the correction $\log|w|\argd(1-w)$ gives \eqref{bw:eq:diff}. For any nonzero differentiable curve $c$, the notation $\bwdd\argd c=\im(\bwdd c/c)$ denotes the argument differential, not a discontinuous principal argument. This makes the right-hand side smooth away from $w=0,1$; real analyticity extends the formula across the classical cut. All subsequent uses of arguments are in this differential sense, so no branch corrections are needed.

Let $\omega=e^{2\pi i/3}$. Then $\omega^2+\omega+1=0$, $\conj\omega=\omega^2$ and $\omega-\omega^2=i\sqrt3$. The absolutely convergent dilogarithm series on the unit circle, grouped by residue classes modulo three, gives
\begin{equation}\label{bw:eq:omegaK}
 \BW(\omega)=\sum_{n\geq1}\frac{\sin(2\pi n/3)}{n^2}=\frac{\sqrt3}{2}K.
\end{equation}

\subsubsection{Two quadratic polynomials}
Define for real $v>0$
\begin{equation}\label{bw:eq:ab}
 a=v^2-(2+\omega)v+\omega,\qquad b=v^2+(2+\omega)v+\omega.
\end{equation}
We will use $A=\log|a|$, $B=\log|b|$, $C=\log h$, $\bwdd\alpha=\im(\bwdd a/a)$ and $\bwdd\beta=\im(\bwdd b/b)$. Note that these capital letters are distinct from the rational functions $A_\pm$ in \eqref{bw:eq:Apm} and from the beta function $B(u,v)$. Write $a=a_R+i a_I$, $b=b_R+i b_I$. Since $\omega=-1/2+i\sqrt3/2$, we have
\begin{align*}
 a_R=v^2-\tfrac32v-\tfrac12,&\quad a_I=\tfrac{\sqrt3}2(1-v),\\
 b_R=v^2+\tfrac32v-\tfrac12,&\quad b_I=\tfrac{\sqrt3}2(1+v).
\end{align*}
Squaring and adding gives $|a|^2=v^4-3v^3+2v^2+1=E_+$ and $|b|^2=v^4+3v^3+2v^2+1=E_-$. Both are nonzero by \eqref{bw:eq:bound}. Hence
\begin{equation}\label{bw:eq:logs}
 L_+=2(A-C),\qquad L_-=2(B-C).
\end{equation}
In addition,
\[
 \frac{\bwdd\alpha}{\bwdd v}=\frac{a_Ra_I'-a_Ia_R'}{|a|^2}
 =\frac{\sqrt3(v^2-2v+2)}{2E_+},\quad
 \frac{\bwdd\beta}{\bwdd v}=-\frac{\sqrt3(v^2+2v+2)}{2E_-}.
\]
For example, the first numerator follows from $-a_R-(1-v)(2v-3/2)=v^2-2v+2$; the second from $b_R-(1+v)(2v+3/2)=-v^2-2v-2$. Therefore
\begin{equation}\label{bw:eq:args}
 A_+\bwdd v=\frac{\sqrt3}{2}\bwdd\alpha,\qquad -A_-\bwdd v=\frac{\sqrt3}{2}\bwdd\beta.
\end{equation}
Thus the second line of \eqref{bw:eq:rationalint}, divided by $\sqrt3$, is the differential form
\begin{equation}\label{bw:eq:complexint}
 \eta=(A+4B-5C)\bwdd\alpha+(4A+B-5C)\bwdd\beta.
\end{equation}

\subsection{Reduction to a quartic dilogarithmic trace}
\subsubsection{Two exact Bloch--Wigner differentials}
The following polynomial identities are the central algebraic step:
\begin{equation}\label{bw:eq:factor}
 ab-\conj{ab}=-i\sqrt3 h,\qquad
 a-\omega^2\conj b=(1-\omega^2)v^2.
\end{equation}
Indeed $(2+\omega)^2=3+3\omega$ and $\omega^2+\omega+1=0$ give
\[
 ab=v^4-(3+\omega)v^2+\omega^2,\quad
 \omega^2\conj b=\omega^2v^2-(2+\omega)v+\omega.
\]
Subtracting the conjugate of $ab$ and subtracting $\omega^2\conj b$ from $a$ prove \eqref{bw:eq:factor}.

Set
\begin{equation}\label{bw:eq:g}
 g=\frac{ab}{-i\sqrt3 h},\qquad g_1=\frac{a}{(1-\omega^2)v^2},\qquad c=\log\sqrt3.
\end{equation}
Equation \eqref{bw:eq:factor} gives
\[
 1-g=-\frac{\conj{ab}}{-i\sqrt3 h},\qquad
 1-g_1=-\frac{\omega^2\conj b}{(1-\omega^2)v^2}.
\]
In particular neither $g$ nor $g_1$ equals $0$ or $1$ on the open integration interval; all the differential formulas are therefore legitimate there. The identities also imply the following table. Here $\ell=\log v$ and $\Theta=\alpha+\beta$ denotes an argument differential, $\bwdd\Theta=\bwdd\alpha+\bwdd\beta$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & $g$ & $g_1$\\
\midrule
$\log|w|$ & $A+B-C-c$ & $A-2\ell-c$\\
$\log|1-w|$ & $A+B-C-c$ & $B-2\ell-c$\\
$\bwdd\argd w$ & $\bwdd\Theta$ & $\bwdd\alpha$\\
$\bwdd\argd(1-w)$ & $-\bwdd\Theta$ & $-\bwdd\beta$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $|1-\omega^2|=\sqrt3$, and positive real factors $h,v^2$ and constant nonzero complex factors have zero argument differential; conjugation reverses its sign. Applying \eqref{bw:eq:diff} to the two columns gives
\begin{align}
 \bwdd\BW(g)&=-2(A+B-C-c)\bwdd\Theta,\label{bw:eq:dg}\\
 \bwdd\BW(g_1)&=-(B-2\ell-c)\bwdd\alpha-(A-2\ell-c)\bwdd\beta.\label{bw:eq:dg1}
\end{align}
Since $z=s^2=9v^6/h^4$, we have $\log z=4c+6\ell-4C$. Inserting this equality in \eqref{bw:eq:dg}--\eqref{bw:eq:dg1}, the coefficient of $\bwdd\alpha$ in $-\frac12\bwdd\BW(g)-3\bwdd\BW(g_1)+\log z\bwdd\Theta$ is
\[
 (A+B-C-c)+3(B-2\ell-c)+(4c+6\ell-4C)=A+4B-5C.
\]
Interchanging $A,B$ gives the coefficient of $\bwdd\beta$. Hence, pointwise,
\begin{equation}\label{bw:eq:split}
 \eta=-\tfrac12\bwdd\BW(g)-3\bwdd\BW(g_1)+\log z\bwdd\Theta.
\end{equation}

\subsubsection{The two algebraic roots and their trace}
In the variable $x=v^2/h$ from \eqref{bw:eq:sub}, define
\begin{equation}\label{bw:eq:Y}
 Y(x)=6x^2-3x-1-i\sqrt3(1-x)=6(x-t_1)(x-t_2).
\end{equation}
Using $v^2=xh$ and $1/h=1-x$, the expression for $ab$ following \eqref{bw:eq:factor} gives
\begin{align*}
 \frac{ab}{h^2}&=x^2-(3+\omega)x(1-x)+\omega^2(1-x)^2\\
 &=3x^2+(-1+\omega)x+\omega^2=\frac{Y(x)}2.
\end{align*}
In the last line the identities $\omega^2=-1-\omega$ and $\omega-\omega^2=i\sqrt3$ were used. For a real $x$,
\begin{align}
 |Y(x)|^2&=(6x^2-3x-1)^2+3(1-x)^2\notag\\
 &=36x^4-36x^3+4=4[1-9x^3(1-x)].\label{bw:eq:Ynorm}
\end{align}
The equality is also an identity of polynomials $Y(x)\conj Y(x)=4[1-9x^3(1-x)]$ when $\conj Y$ denotes the polynomial with conjugate coefficients, not pointwise conjugation at a nonreal $x$. Evaluating at either root of $Y$ therefore gives
\begin{equation}\label{bw:eq:root}
 t_j^3(1-t_j)=\frac19\qquad(j=1,2).
\end{equation}
The roots cannot be real: the imaginary part of $Y$ at a real argument vanishes only at $x=1$, where $Y(1)=2$. In particular neither is $0$ or $1$. As $h^2/2>0$, the logarithmic derivative of the factorization \eqref{bw:eq:Y} gives
\[
 \bwdd\argd(ab)=\bwdd\argd Y(x)=\sum_{j=1}^2\bwdd\argd(x-t_j).
\]
Consequently the last term in \eqref{bw:eq:split} becomes
\begin{equation}\label{bw:eq:I}
 \log z\bwdd\Theta=\sum_{j=1}^2\log(9x^3(1-x))\bwdd\argd(x-t_j).
\end{equation}

\begin{lemma}[General logarithmic root primitive]\label{bw:lem:rootint}
Let $a_0,b_0$ be positive integers, let $t\notin\mathbb R$, and put $m=t^{a_0}(1-t)^{b_0}$. For $0<x<1$,
\begin{align}
 \bwdd\left[a_0\BW(x/t)+b_0\BW\left(\frac{1-x}{1-t}\right)\right]
 &=\log\left|\frac{x^{a_0}(1-x)^{b_0}}{m}\right|\bwdd\argd(x-t).
 \label{bw:eq:rootprimitive}
\end{align}
In particular,
\begin{equation}\label{bw:eq:rootintegral}
 \int_0^1\log\left|\frac{x^{a_0}(1-x)^{b_0}}{m}\right|\bwdd\argd(x-t)
 =-(a_0+b_0)\BW(t),
\end{equation}
with absolute convergence.
\end{lemma}
\begin{proof}
Apply \eqref{bw:eq:diff} to $w=x/t$ and $w=(1-x)/(1-t)$. Each has constant argument on $(0,1)$; the corresponding $1-w$ is a nonzero constant multiple of $x-t$. Thus the two differentials are $(\log x-\log|t|)\bwdd\argd(x-t)$ and $(\log(1-x)-\log|1-t|)\bwdd\argd(x-t)$, respectively. Their weighted sum is \eqref{bw:eq:rootprimitive}. The argument differential is bounded on $[0,1]$ since $t$ is nonreal, and both endpoint logarithms are integrable. By continuity and \eqref{bw:eq:sym}, the bracket has endpoint values $b_0\BW(t)$ at zero and $-a_0\BW(t)$ at one. Subtracting proves the integral identity.
\end{proof}

\subsubsection{An explicit primitive for the original integral}
Apply Lemma~\ref{bw:lem:rootint} to each $t_j$ in \eqref{bw:eq:I} with $(a_0,b_0,m)=(3,1,1/9)$, as permitted by \eqref{bw:eq:root}. Combining the primitives, define
\begin{align}
 \Phi(v)={}&\frac{3\artanh(s)}v-\frac{\sqrt3}{2}\BW(g)-3\sqrt3\,\BW(g_1)\notag\\
 &+\sqrt3\sum_{j=1}^2\left[3\BW(x/t_j)+\BW\left(\frac{1-x}{1-t_j}\right)\right].
 \label{bw:eq:primitive}
\end{align}
Equations \eqref{bw:eq:rationalint}, \eqref{bw:eq:complexint}, \eqref{bw:eq:split}, \eqref{bw:eq:I} and \eqref{bw:eq:rootprimitive} prove $\Phi'(v)=J(v)$ for every $v>0$. By absolute integrability of $J$ and the fundamental theorem on compact intervals, $S=\Phi(\infty)-\Phi(0)$.

To evaluate the endpoints write $T_0=\BW(t_1)+\BW(t_2)$. From \eqref{bw:eq:g} and \eqref{bw:eq:ab},
\[
 g(0)=\frac{\omega^2}{-i\sqrt3}=\frac{1}{1-\omega^2}=g_1(\infty),\qquad
 |g(\infty)|=|g_1(0)|=\infty,
\]
where the latter equalities denote divergence in modulus. The finite value follows from $\omega^2(1-\omega^2)=\omega^2-\omega$, and the infinite limits from the leading powers in \eqref{bw:eq:g}. By \eqref{bw:eq:sym} the finite value has Bloch--Wigner value $-\BW(\omega)$, while $\BW(\infty)=0$. The elementary term $3\artanh(s)/v$ vanishes at both ends by the estimates of Section~\ref{bw:local:rational}. Lemma~\ref{bw:lem:rootint} supplies the root endpoint values. Thus
\begin{equation}\label{bw:eq:endpoints}
 \Phi(0)=\sqrt3\left(\tfrac12\BW(\omega)+T_0\right),\qquad
 \Phi(\infty)=\sqrt3\left(3\BW(\omega)-3T_0\right).
\end{equation}
The only remaining calculation is the algebraic trace $T_0$.

\subsection{Evaluation of the algebraic trace by the five-term relation}
\begin{lemma}[Trace identity]\label{bw:lem:trace}
For the two roots in \eqref{bw:eq:Y},
\begin{equation}\label{bw:eq:trace}
 \BW(t_1)+\BW(t_2)=-\tfrac12\BW(\omega).
\end{equation}
\end{lemma}
\begin{proof}
We spell out the two five-term substitutions and their algebraic prerequisites.

\paragraph{First substitution.}
The coefficients in \eqref{bw:eq:Y}, or equivalently $Y/2=3x^2+(-1+\omega)x+\omega^2$, give by Vieta
\begin{equation}\label{bw:eq:vieta}
 t_1+t_2=\frac{1-\omega}{3},\qquad t_1t_2=\frac{\omega^2}{3},\qquad
 (1-t_1)(1-t_2)=\frac13.
\end{equation}
The last equality follows by subtracting the sum from $1$ and adding the product. The ratio of $(1-t_1)(1-t_2)$ to $t_1t_2$ is the known root of unity $\omega$. This motivates choosing two arguments whose product is that ratio and whose other five-term arguments reduce to the reflected original roots. Define
\[
 u=\frac{1-t_2}{t_1},\qquad v_0=\frac{1-t_1}{t_2}.
\]
These numbers are finite and nonzero since the $t_j$ are neither zero nor one. Equations \eqref{bw:eq:vieta} give $uv_0=1/\omega^2=\omega$. Moreover
\[
 u+v_0=\frac{(t_1+t_2)-(t_1+t_2)^2+2t_1t_2}{t_1t_2}=2+\omega.
\]
For the last equality use $(1-\omega)^2=-3\omega$ and $1+\omega+\omega^2=0$; equivalently the numerator is $(1+2\omega^2)/3$, and division by $\omega^2/3$ gives $2+\omega$. Hence $(1-u)(1-v_0)=1-(2+\omega)+\omega=-1$, so neither is one.

The two extra arguments in \eqref{bw:eq:five} simplify without any functional identity beyond Vieta:
\begin{align*}
 \frac{u(1-v_0)}{1-uv_0}
 &= (1-t_2)\frac{t_1+t_2-1}{t_1t_2(1-\omega)}=1-t_2,\\
 \frac{v_0(1-u)}{1-uv_0}&=1-t_1.
\end{align*}
Indeed $t_1+t_2-1=-(2+\omega)/3=\omega^2(1-\omega)/3$. In particular the denominators are nonzero. Applying \eqref{bw:eq:five} to $(u,v_0)$ and using reflection in \eqref{bw:eq:sym} yields
\begin{equation}\label{bw:eq:firstfive}
 \BW(u)+\BW(v_0)=\BW(\omega)-\BW(t_1)-\BW(t_2).
\end{equation}

\paragraph{Second substitution.}
Put $r=u-1\ne0$. From $(1-u)(1-v_0)=-1$ we get $v_0=1-1/r$. From $u+v_0=2+\omega$ it follows that $r-1/r=\omega$, or
\begin{equation}\label{bw:eq:quadratic}
 r^2=1+\omega r.
\end{equation}
The symmetries \eqref{bw:eq:sym} show that
\begin{equation}\label{bw:eq:udiff}
 \BW(u)+\BW(v_0)=\BW(1+r)+\BW(1-1/r)=\BW(r)-\BW(-r).
\end{equation}
To evaluate this difference, choose two new five-term arguments whose complementary factors are reciprocal, so their Bloch--Wigner values cancel by reflection and inversion. The relation $r^2=1+\omega r$ suggests $X=\omega/r$ and $Y=-\omega r$. Set $\varepsilon=-\omega^2=e^{i\pi/3}$ and use this pair in \eqref{bw:eq:five}. These arguments are nonzero, and $XY=-\omega^2=\varepsilon\ne1$. By \eqref{bw:eq:quadratic},
\[
 1-X=1-\omega/r=1/r^2,\qquad 1-Y=1+\omega r=r^2,
 \qquad 1-XY=1+\omega^2=-\omega.
\]
In particular $X,Y\ne1$. As $(1-X)(1-Y)=1$, we have
\[
 \BW(X)=-\BW(1-X)=-\BW(1/r^2),\qquad
 \BW(Y)=-\BW(1-Y)=-\BW(r^2)=\BW(1/r^2).
\]
Their sum vanishes. The other two arguments in \eqref{bw:eq:five} are exactly
\[
 \frac{X(1-Y)}{1-XY}=-r,\qquad \frac{Y(1-X)}{1-XY}=1/r.
\]
It follows that
\[
 0=\BW(\varepsilon)+\BW(-r)+\BW(1/r)
   =\BW(\varepsilon)+\BW(-r)-\BW(r),
\]
whence
\begin{equation}\label{bw:eq:seconddone}
 \BW(r)-\BW(-r)=\BW(\varepsilon).
\end{equation}
All the operations above involve exact identities of algebraic numbers and the single-valued function $\BW$; no branch choices or numerical root approximations are required.

\paragraph{Unit-circle evaluation.}
Since $\varepsilon^2=\omega$ and $-\varepsilon=\omega^2$, the absolutely convergent power series on the unit circle implies
\[
 \Li(\varepsilon)+\Li(-\varepsilon)=\frac12\Li(\varepsilon^2).
\]
This follows by retaining only even powers in the sum of the two series. Taking imaginary parts gives the duplication relation at these unit-circle arguments, since the modulus logarithms in \eqref{bw:eq:BW} vanish. Thus
\[
 \BW(\omega)=2[\BW(\varepsilon)+\BW(\omega^2)]
 =2\BW(\varepsilon)-2\BW(\omega),
\]
which is $\BW(\varepsilon)=\frac32\BW(\omega)$. Combining \eqref{bw:eq:firstfive}, \eqref{bw:eq:udiff} and \eqref{bw:eq:seconddone} proves
\[
 \BW(t_1)+\BW(t_2)=\BW(\omega)-\BW(\varepsilon)=-\tfrac12\BW(\omega).
\]
\end{proof}

\subsection{Completion of the proof}
Lemma~\ref{bw:lem:trace} gives $T_0=-\frac12\BW(\omega)$. Therefore \eqref{bw:eq:endpoints} simplifies to
\[
 \Phi(0)=0,\qquad \Phi(\infty)=\frac{9\sqrt3}{2}\BW(\omega).
\]
Finally \eqref{bw:eq:omegaK} and $S=\Phi(\infty)-\Phi(0)$ give $S=27K/4$, proving Theorem~\ref{bw:thm:main}. \hfill$\square$

\subsection{The companion formula (4.22)}\label{sec:companion}
In this subsection we use the moment notation from Section~\ref{sec:quartic}: specifically $W_0(x)=-3x^2+6x-2$ and $g_{\log}(x)=-\log(1-x)$, rather than the scaled $W$ in \eqref{bw:eq:W} or the complex argument $g_1$ used above. The other moment quantities retain their definitions from that section.
Let $S_{21},S_{22}$ denote the left sides of Sun's (4.21) and (4.22), respectively:
\begin{align*}
 S_{21}&=\sum_{k\ge1}\frac{9^{k-1}}{d_k}\left[P_0(k)(3H_{2k-1}-4H_{k-1})+12(4k-1)\right],\\
 S_{22}&=\sum_{k\ge1}\frac{9^{k-1}}{d_k}\left[P_0(k)(8H_{4k-1}-9H_{2k-1})-160k+84\right].
\end{align*}
Both sums converge absolutely: the polynomial factors and harmonic numbers have at most polynomial growth, while \eqref{lerch:eq:moments} bounds the normalized polynomials by a constant times $(27/256)^{k-1}$, and $9\cdot27/256<1$. The same moment bounds apply to constant and linear corrections since $A_k,B_k,C_k$ span the quadratics.
\begin{theorem}\label{lerch:thm:relation}
 With the above notation,
 \begin{equation}\label{lerch:eq:relation}
 3S_{21}+S_{22}=\frac{4\pi\log3}{\sqrt3}-3K.
 \end{equation}
 In particular, Sun's two proposed evaluations $S_{21}=27K/4$ and $S_{22}=4\pi\log3/\sqrt3-93K/4$ are equivalent.
\end{theorem}
\begin{proof}
The combined numerator is $8[P_0(k)L_k-(2k-6)]-4P_0(k)H_{k-1}$. By the differentiated moments in the proof of Corollary~\ref{lerch:thm:quartic},
\[
 \int_0^1 f^{k-1}W_0 g_{\log}\lerchdd x=\frac{4}{3d_k}[P_0(k)L_k-(2k-6)],
\]
since $-4(2k+1)+2(5k-1)=2k-6$. Use this, \eqref{lerch:eq:Wmoment}, and the elementary generating function $\sum_{k\ge1}H_{k-1}z^{k-1}=-\log(1-z)/(1-z)$, obtained by summing $H_n=\sum_{j=1}^n j^{-1}$ in geometric series. As $0\le9f\le243/256<1$, termwise integration is dominated by a constant times $1+g_{\log}$. Therefore
\begin{equation}\label{lerch:eq:relationint}
 3S_{21}+S_{22}=3\int_0^1\frac{W_0(x)}{D(x)}\log\frac{D(x)}{(1-x)^2}\lerchdd x.
\end{equation}
Let $Z=3A(x)/(1-x)$ for $0\le x<1$. Its imaginary part is the constant $\sqrt3/2$, its argument is $\theta(x)$, and $D/(1-x)^2=|Z|^2=3/(4\sin^2\theta)$. By \eqref{lerch:eq:angle}, the integral becomes
\[
 4\sqrt3\int_0^{2\pi/3}\log\frac{\sqrt3}{2\sin\theta}\lerchdd\theta
 =4\sqrt3\left(\frac\pi3\log3+\frac12 C(4\pi/3)\right)
 =\frac{4\pi\log3}{\sqrt3}-3K.
\]
The substitution may equivalently be justified by the chain rule on $[0,1-\epsilon]$, followed by the convergent logarithmic endpoint limit; monotonicity of $\theta$ is not needed. The final statement follows by subtraction of either claimed value from \eqref{lerch:eq:relation}.
\end{proof}

\begin{corollary}[Sun's formula (4.22)]\label{thm:companion}
With the notation above,
\[
 S_{22}=\frac{4\pi\log 3}{\sqrt3}-\frac{93}{4}K.
\]
\end{corollary}
\begin{proof}
Substitute the evaluation $S_{21}=27K/4$ from Theorem~\ref{bw:thm:main} into \eqref{lerch:eq:relation}.
\end{proof}
\subsection{Numerical checks and a tail bound}
As a numerical check (not a premise of the proof), summing $3000$ terms at 75-decimal-digit working precision gives $S=5.27379128705128250385\ldots$, consistent with $27K/4$ (observed difference $9.69\times10^{-69}$). Numerical differentiation of \eqref{bw:eq:primitive} at $v=1/5,4/5,3/2,3$ also agrees with $J(v)$ to the working precision. The majorant in Section~\ref{bw:local:reduction}, with $\|W\|_\infty=3/2$, $\|R\|_\infty=27/2$, gives the rigorous absolute tail bound after $N$ terms
\[
 r_0^N\left[\frac{\frac32(N+1)+\frac{33}{2}}{1-r_0}+\frac{3r_0}{2(1-r_0)^2}\right],\qquad r_0=243/256,
\]
by summing the geometric series and its derivative.

\section{Further quartic evaluations (4.23) through (4.25)}\label{sec:three}
The notation \(d_k\) and \(L_k\) is as in the quartic identity of Section~\ref{lerch:local:quartic}.
\subsection{An independent proof of formula (4.23)}\label{lerch:sec:423}
Set $P(k)=77k^2-53k+10$. Put $M_k=H_{2k-1}-H_{k-1}$ and $Q(k)=209k^2-113k+18$. Sun's formula (4.23) states that
\begin{equation}\label{lerch:eq:sun423}
 J:=\sum_{k\ge1}\frac{P(k)M_k-Q(k)/(2k)}{(-2)^k d_k}=3\log^2 2.
\end{equation}

For completeness we give the generating-function proof of \eqref{lerch:eq:sun423}. It is independent of Theorem~\ref{lerch:thm:q} and uses principal complex logarithms in its final step.

\subsubsection{Reduction to a logarithmic integral}
For $0\le b\le27/512$ set $L=\log(1+b)$ and $T=\arctan\sqrt b/\sqrt b$, with $T(0)=1$. Expansion of two geometric series gives
\begin{equation}\label{lerch:eq:K}
 \sum_{k\ge1}(-b)^{k-1}M_k
 =\int_0^1\frac{\lerchdd u}{(1+bu)(1+bu^2)}=\frac{L/2+T}{1+b}.
\end{equation}
Indeed the coefficient of $(-b)^{k-1}$ is $\sum_{n=0}^{k-1}1/(k+n)=M_k$. The absolute double series is bounded by $(1-27/512)^{-2}$. The integral evaluation uses the identity
\[
 \frac1{(1+bu)(1+bu^2)}=\frac1{1+b}\left(\frac b{1+bu}+\frac{1-bu}{1+bu^2}\right).
\]
Also $\sum_{k\ge1}(-b)^{k-1}/k=L/b$, continuously at zero. Now let $b=x^3(1-x)/2$ and
\[
 A=\tfrac{15}{4}x^2+6(1-x),\qquad B=\tfrac{27}{4}x^2+24(1-x).
\]
Since $P=5A_k+8C_k$ and $Q=9A_k+32C_k$, the beta moments in \eqref{lerch:eq:moments} give
\[
 \int_0^1 b^{k-1}A\lerchdd x=2^{1-k}P(k)/d_k,\qquad
 \int_0^1 b^{k-1}B\lerchdd x=2^{1-k}Q(k)/d_k.
\]
Using $0\le M_k\le1$, bounded weights and $b\le27/512$, dominated convergence proves absolute convergence and permits summation under the integrals. The factors $(-2)^{-k}$ in \eqref{lerch:eq:sun423} then give
\begin{equation}\label{lerch:eq:Jinitial}
 J=\int_0^1\left\{-\frac{A}{2(1+b)}(L/2+T)+\frac B{4b}L\right\}\lerchdd x.
\end{equation}
Put $U=3L/4-3\log(1+x)$. Direct differentiation using $2(1+b)=(1+x)(2-2x+2x^2-x^3)$ shows $2(1+b)U'=-A$. Moreover, $L'T=(\arctan^2\sqrt b)'$ and $L'L=(L^2/2)'$ have zero integrals, since $b$ vanishes at both ends. Hence \eqref{lerch:eq:Jinitial} becomes
\begin{equation}\label{lerch:eq:Jreal}
 J=\int_0^1\left[\left(\frac{27}{8x(1-x)}+\frac{12}{x^3}-\frac{3}{2(1+x)}\right)L-\frac{3T}{1+x}\right]\lerchdd x.
\end{equation}
The terms are integrable at the endpoints since $L=O(b)$ and $T$ is bounded.

\subsubsection{Rational parametrization and complex packaging}
Substitute $x=2v^2/(1+2v^2)$, $0<v<\infty$, and put
\[
 s=\sqrt b=\frac{2v^3}{(1+2v^2)^2},\quad \theta=\arctan s,\quad L=\log(1+s^2).
\]
Since $T=\theta/s$, direct substitution in \eqref{lerch:eq:Jreal} gives $J=\int_0^\infty(E'L+F'\theta)\lerchdd v$, where
\begin{align*}
 E&=\tfrac{27}{4}\log v-\tfrac32\log(v^2+1/4)+\tfrac32\log(v^2+1/2)-6/v^2-3/(2v^4),\\
 F&=6\arctan(2v)+6/v.
\end{align*}
For verification, their derivatives are
\[
 E'=\frac{27}{4v}+\frac{6(1+2v^2)}{v^5}-\frac{6v}{(1+2v^2)(1+4v^2)},\qquad F'=-\frac{6(1+2v^2)}{v^2(1+4v^2)}.
\]
At zero $s=O(v^3)$, $s'=O(v^2)$, so $L=O(v^6)$, $\theta=O(v^3)$, $L'=O(v^5)$, $\theta'=O(v^2)$. At infinity $s=O(v^{-1})$, $s'=O(v^{-2})$, giving $L=O(v^{-2})$, $\theta=O(v^{-1})$, $L'=O(v^{-3})$, $\theta'=O(v^{-2})$. These estimates show $EL$ and $F\theta$ vanish at both ends and all integrands in integration by parts converge absolutely. As $\theta'=L'/(2s)$,
\[
 J=-\int_0^\infty(E+F/(2s))L'\lerchdd v.
\]
Set $\alpha=\arctan(2v)$ and $\Phi=\log((v^2+1/4)/(v^2+1/2))-(9/2)\log v-4$. The equality $3/(vs)=6+6/v^2+3/(2v^4)$ gives $E+F/(2s)=3\alpha/s-3\Phi/2$. Consequently, with
\[
 W=\Log(1+is)=L/2+i\theta,\qquad V=3\Phi+6i\alpha,
\]
we have $J=\operatorname{Re}\int_0^\infty W'V\lerchdd v$. We use the principal branches specified in Section~\ref{lerch:local:moments}; see also \cite[\S4.2(i), \S25.12(i)]{DLMF}. The formula for $W$ is valid since $1+is$ has positive real part. Let
\[
 G(v)=\frac{v^3}{v-i/2},\qquad D_0(v)=\frac{1+4v^2}{(1+2v^2)^2}.
\]
Direct differentiation yields
\[
 -V'=\frac{12v}{1+2v^2}+\frac{27}{2v}-\frac6{v-i/2}
 =6G'/G-\tfrac32s'/s.
\]
Here $\alpha'=2/(1+4v^2)$, $G'/G=3/v-1/(v-i/2)$ and $s'/s=3/v-8v/(1+2v^2)$. At zero and infinity, respectively, $W=O(v^3),O(v^{-1})$, $W'=O(v^2),O(v^{-2})$, and $V=O(1+|\log v|)$, $V'=O(v^{-1})$. Thus $WV$ tends to zero and the integration by parts is valid by absolute integrability. The $s'/s$ contribution vanishes because $Ws'/s=-(\Li(-is))'$ and $s$ tends to zero at both ends. We obtain
\[
 J=6\operatorname{Re}\int_0^\infty \Log(1+is)\frac{G'}G\lerchdd v.
\]
The exact factorization $1+is=D_0(1+G)$ follows from $G=(4v^4+2iv^3)/(1+4v^2)$. Both $G$ and $1+G$ lie in the open first quadrant, and $D_0>0$, so $\Log(1+is)=\log D_0+\Log(1+G)$ without any branch correction.

\subsubsection{Evaluation using a common cutoff}
With a common finite upper cutoff $R$, write
\[
 J/6=\lim_{R\to\infty}(J_1(R)+J_2(R)),\quad
 J_1=-\operatorname{Re}\Li(-G(R)),\quad
 J_2=\int_0^R\log D_0\,\frac{\lerchdd}{\lerchdd v}\log|G|\lerchdd v.
\]
The first equality uses $\Li'(z)=-\Log(1-z)/z$ and the vanishing lower endpoint $G=O(v^3)$; also $\log D_0=O(v^4)$ there. By inversion \cite[Eq.~25.12.4]{DLMF},
\[
 \Li(-G)+\Li(-1/G)=-\pi^2/6-\tfrac12\Log^2G.
\]
The arguments $-G,-1/G,G$ lie in the third, second and first quadrants, respectively, so the principal branches apply. Let $\varepsilon=(1+4R^2)^{-1}$. The substitution $y=(1+4v^2)^{-1}$ gives
\[
 D_0=\frac{4y}{(1+y)^2},\quad |G|=\frac{(1-y)^{3/2}}{4y},\quad
 \lerchdd\log|G|=-\left(\frac1y+\frac{3}{2(1-y)}\right)\lerchdd y.
\]
As $R\to\infty$, $\arg G(R)=O(R^{-1})$ and $\Li(-1/G(R))=O(R^{-2})$ by the series at zero. Therefore inversion gives
\begin{equation}\label{lerch:eq:J1}
 J_1(R)=\frac{\pi^2}{6}+\frac12(\log4+\log\varepsilon)^2+o(1).
\end{equation}
In the squared logarithm the discarded term $\tfrac32\log(1-\varepsilon)$ is $O(\varepsilon)$, producing $O(\varepsilon(1+|\log\varepsilon|))=o(1)$.
The transformed real integral is
\begin{align*}
 J_2(R)={}&-\log4\log\varepsilon-\tfrac12\log^2\varepsilon
 -2\int_\varepsilon^1\frac{\log(1+y)}y\lerchdd y\\
 &+\tfrac32\int_\varepsilon^1
 \frac{\log y-2\log((1+y)/2)}{1-y}\lerchdd y.
\end{align*}
The remaining integrals converge absolutely on $(0,1)$: the only unbounded endpoint factor is an integrable $\log y$ at zero, and the numerators in the second integral vanish linearly at one. From the dilogarithm integral \cite[Eq.~25.12.2]{DLMF} and the series for $\zeta(2)$,
\[
 \int_0^1\frac{\log(1+y)}y\lerchdd y=\frac{\pi^2}{12},\quad
 \int_0^1\frac{\log y}{1-y}\lerchdd y=-\frac{\pi^2}{6},\quad
 \int_0^1\frac{\log((1+y)/2)}{1-y}\lerchdd y=-\Li(1/2).
\]
For the second identity expand $(1-y)^{-1}$ and apply monotone convergence to $-\log y$; for the third substitute $u=1-y$. Reflection at $1/2$ gives $2\Li(1/2)=\pi^2/6-\log^2 2$. In particular,
\[
 J_2(R)=-\log4\log\varepsilon-\tfrac12\log^2\varepsilon
 -\tfrac{5\pi^2}{12}+3\Li(1/2)+o(1).
\]
Adding this to \eqref{lerch:eq:J1} before taking the limit cancels the terms in $\log^2\varepsilon$ and $\log\varepsilon$, leaving $\tfrac12\log^2 4-\pi^2/4+3\Li(1/2)+o(1)$. The separate limits of $J_1$ and $J_2$ are not finite, so the common cutoff is essential. Substitution of the reflection value gives
\[
 \lim_{R\to\infty}(J_1+J_2)=\tfrac12\log^2 4-\tfrac32\log^2 2=\tfrac12\log^2 2.
\]
Hence $J=3\log^2 2$, proving (4.23).

\subsection{Formula (4.24): the specialization \texorpdfstring{$t=-1$}{t=-1}}
For $t=-1$, $m=-2$ and $(a,b,c)=(-5,0,-8)$. Define $P(k)=77k^2-53k+10$. Direct expansion gives $P_{-1}(k)=-P(k)$ and $R_{-1}(k)=-(187k^2-59k+6)/(4k)$. Negating \eqref{lerch:eq:main} yields
\begin{equation}\label{lerch:eq:residual}
 I:=\sum_{k\ge1}\frac{P(k)L_k-(187k^2-59k+6)/(4k)}{(-2)^k d_k}
 =-3\Li(1/2)=-\frac{\pi^2}{4}+\frac32\log^2 2.
\end{equation}
Here the last step uses Euler's reflection formula at $1/2$ \cite[Eq.~25.12.6]{DLMF}. Use the value of $J$ from \eqref{lerch:eq:sun423}. Absolute convergence allows subtraction of $J$ from $2I$. The correction in the combined numerator is
\[
 -\frac{187k^2-59k+6}{2k}+\frac{209k^2-113k+18}{2k}=11k-27+6/k.
\]
It follows that
\begin{equation}\label{lerch:eq:sun424}
 \sum_{k\ge1}\frac{P(k)(2H_{4k-1}-H_{2k-1}-H_{k-1})+11k-27+6/k}{(-2)^k d_k}
 =-\frac{\pi^2}{2},
\end{equation}
which is precisely (4.24) in Sun's Conjecture 4.21. Thus (4.25) follows directly from the parametric theorem, while (4.24) follows from the theorem and (4.23).

\subsection{Formula (4.25): the specialization \texorpdfstring{$t=2$}{t=2}}
For $t=2$, $m=-8$ and $(a,b,c)=(31,-24,40)$. Thus
\[
 P_2(k)=415k^2-343k+62,\qquad R_2(k)=\frac{581k^2-229k-6}{4k}.
\]
By \eqref{lerch:eq:main} and $\Li(-1)=-\pi^2/12$ (separate even and odd terms in the dilogarithm series, using $\zeta(2)=\pi^2/6$ \cite[Eqs.~25.12.1, 25.6.1]{DLMF}),
\begin{equation}\label{lerch:eq:sun425}
 \sum_{k\ge1}\frac{(415k^2-343k+62)L_k-(581k^2-229k-6)/(4k)}{(-8)^k d_k}
 =-\frac{\pi^2}{4}.
\end{equation}
This is Sun's (4.25), the identity in Conjecture 4.23 of \cite{Sun}.

\section{Gauss summation and formulas (4.26) and (4.27)}\label{sec:gauss}

\subsection{Statement of the two identities and context}
For a nonnegative integer $n$, put $H_n=\sum_{j=1}^n j^{-1}$, with $H_0=0$. Define, for $k\geq0$,
\begin{equation}\label{gauss:eq:CP}
 C_k=\frac{\binom{3k}{k}\binom{4k}{k}^{2}}
 {(3k+1)(3k+2)1024^k},\qquad
 P(k)=88k^3+108k^2+36k+3.
\end{equation}
In Conjecture 4.25, dated 12 February 2025, Sun \cite[pp.~20--21, Eqs.~(4.26)--(4.27)]{Sun} proposes the following two evaluations. Equation numbers attributed to Sun throughout this article refer to arXiv version 10, dated 6 February 2026.
\begin{theorem}[Sun's two formulas]\label{gauss:thm:sun}
Both series converge absolutely, and
\begin{align}
 \sum_{k=0}^\infty C_k\big[P(k)(2H_{2k}-3H_k)+40k^2+56k+14\big]
 &=\frac{32\log 2}{\pi},\label{gauss:eq:s26}\\
 \sum_{k=0}^\infty C_k\big[P(k)(2H_{4k}-3H_{2k})+40k^2+32k+8\big]
 &=\frac{16\log 2}{\pi}.\label{gauss:eq:s27}
\end{align}
\end{theorem}
Here and throughout, $\log 2$ is the natural logarithm of $2$. Sun's Remark 4.26 cites Chu and Zhang \cite[Example 110, p.~508]{ChuZhang} for the nonharmonic evaluation
\begin{equation}\label{gauss:eq:base}
 \sum_{k=0}^\infty C_kP(k)=\frac{8}{\pi}.
\end{equation}
Our approach is to obtain a two-parameter identity from the classical Gauss summation, recover \eqref{gauss:eq:base}, and differentiate the same identity in two directions. Thus the cubic polynomial and the two quadratic corrections will arise from one rational weight. The original Example 110 has been checked directly. To compare normalizations, put
\[
 h_n(q)=q^n\frac{(\tfrac12)_n(\tfrac14)_n^2(\tfrac34)_n^2}
 {(1)_n^3(\tfrac43)_n(\tfrac53)_n}.
\]
Here $(u)_n=u(u+1)\cdots(u+n-1)$, with $(u)_0=1$. The factorial decomposition proved in Lemma~\ref{lichu:lem} yields, for any $M\ne0$,
\[
 \frac{\binom{3n}{n}\binom{4n}{n}^2}{(3n+1)(3n+2)M^n}
 =\tfrac12 h_n\!\left(\frac{16384}{27M}\right).
\]
In fact the powers of $4,2,3$ in that decomposition give $4^8/(2^2 3^3)=16384/27$. Thus at $M=1024$ the Pochhammer weight in Example 110 is $2C_n$, and its polynomial is $P(n)$. Its value $16/\pi$ therefore agrees exactly with \eqref{gauss:eq:base}. We recover this evaluation independently below. Hypergeometric series acceleration and WZ methods have a substantial literature; see, for related Dougall-based work, \cite{ChuZhang,Guillera}. No priority claim is made for those general methods or for \eqref{gauss:eq:base}.

\subsection{The parameter identity}
Let
\begin{equation}\label{gauss:eq:domain}
 \Omega=\{(a,b)\in\C^2: |a-1/2|<1/4,\ |b-1/2|<1/4\}.
\end{equation}
For each nonnegative integer $k$ use the abbreviations
\begin{equation}\label{gauss:eq:ABC}
 A=a,\qquad B=b+k,\qquad C=1+2k,\qquad \delta=C-A-B.
\end{equation}
These capital letters depend on the indicated index and are distinct from the binomial weight $C_k$ in \eqref{gauss:eq:CP}. Define
\begin{align}
 Q_k(a,b)&=\frac{\Gamma(C-A)\Gamma(C-B)\Gamma(A+k)\Gamma(B+k)}
 {\Gamma(A)\Gamma(B)\Gamma(\delta+1)\Gamma(C+k+2)\Gamma(k+1)},\label{gauss:eq:Q}\\
 N_k(a,b)&=k(C+k)(C+k+1)\notag\\
 &\quad +(C-A)(C-B)\left(C-A+1-\frac{k(A+k)}{B}\right).\label{gauss:eq:N}
\end{align}
\begin{theorem}[Accelerated Gauss summation]\label{gauss:thm:gauss}
For every $(a,b)\in\Omega$,
\begin{equation}\label{gauss:eq:main}
 \boxed{\displaystyle\sum_{k=0}^\infty Q_k(a,b)N_k(a,b)=1.}
\end{equation}
The series is absolutely and locally uniformly convergent on $\Omega$. Its terms are holomorphic there, and parameter derivatives of all finite orders may be taken term by term. The limiting ratio of the successive gamma factors is $16/27$.
\end{theorem}
The point $(a,b)=(1/2,1/2)$ is on the boundary of the convergence region of the unaccelerated Gauss series used below. The assertion at this point is not obtained by evaluating a divergent ${}_2F_1(1)$: the accelerated series is holomorphic throughout \eqref{gauss:eq:domain}, and its identity is first established on a strictly convergent real region before analytic continuation.

\subsection{Proof by a normalized Gauss series}
\subsubsection{The normalized summand}
Recall the Pochhammer symbol $(z)_l=z(z+1)\cdots(z+l-1)$, with $(z)_0=1$, and $(z)_l=\Gamma(z+l)/\Gamma(z)$ whenever the latter quotient is defined. The gamma recurrence $\Gamma(z+1)=z\Gamma(z)$ gives this formula \cite[Eq.~5.5.1]{DLMF}. The defining hypergeometric series and Gauss's classical summation at unity give
\begin{equation}\label{gauss:eq:gauss}
 \sum_{l=0}^\infty\frac{(A)_l(B)_l}{(C)_l\,l!}
 =\frac{\Gamma(C)\Gamma(C-A-B)}{\Gamma(C-A)\Gamma(C-B)}
\end{equation}
for $C$ not a nonpositive integer and $\Re(C-A-B)>0$ (see \cite[Eqs.~15.2.1, 15.4.20]{DLMF}). In the real region $A,B>0$, $C>A+B$, define
\begin{equation}\label{gauss:eq:p}
 p_l(A,B,C)=\frac{\Gamma(C-A)\Gamma(C-B)\Gamma(A+l)\Gamma(B+l)}
 {\Gamma(A)\Gamma(B)\Gamma(C-A-B)\Gamma(C+l)\Gamma(l+1)}.
\end{equation}
Multiplication of \eqref{gauss:eq:gauss} by its reciprocal right-hand side gives
\begin{equation}\label{gauss:eq:normalized}
 p_l(A,B,C)>0,\qquad \sum_{l=0}^\infty p_l(A,B,C)=1.
\end{equation}
The positivity follows because all gamma arguments are positive. We will apply these facts with $a,b\in(1/4,1/2)$, so that $a+b<1$. In particular, with $n,j\geq0$, set
\begin{equation}\label{gauss:eq:F}
 F(n,j)=p_{n+j}(a,b+n,1+2n).
\end{equation}
For the next calculations write $A=a$, $B=b+n$, $C=1+2n$, $l=n+j$, and $\delta=C-A-B=n+1-a-b$. In this real region every $\delta$ is positive.

\subsubsection{A rational telescoping certificate}
Define, for these parameters,
\begin{align}
 U(l)&=\frac{B(C-A+1)-l(A+l)}{(C+l)(C+l+1)},\label{gauss:eq:U}\\
 R(l)&=\frac{l}{\delta}+\frac{(C-A)(C-B)}{B\delta}\,U(l),\label{gauss:eq:R}\\
 G(n,j)&=R(n+j)F(n,j).\label{gauss:eq:G}
\end{align}
In \eqref{gauss:eq:G}, the parameters of $R$ are those at $n$ and do not change as $j$ varies.
\begin{lemma}[Telescoping relation]\label{gauss:lem:WZ}
For the real parameters and indices specified above,
\begin{equation}\label{gauss:eq:WZ}
 F(n+1,j)-F(n,j)=G(n,j+1)-G(n,j).
\end{equation}
\end{lemma}
\begin{proof}
We give an elementary verification of the certificate \eqref{gauss:eq:R}. By the gamma recurrence applied to \eqref{gauss:eq:p}, the successive-$j$ quotient is
\begin{equation}\label{gauss:eq:r}
 r(l):=\frac{F(n,j+1)}{F(n,j)}=
 \frac{(A+l)(B+l)}{(C+l)(l+1)}.
\end{equation}
The shift $n\mapsto n+1$ at fixed $j$ replaces $(A,B,C,l,\delta)$ by $(A,B+1,C+2,l+1,\delta+1)$. Thus the quotient in the other direction is
\begin{align}
 q(l):=\frac{F(n+1,j)}{F(n,j)}
 &=\frac{(C-A)(C-A+1)(C-B)}{B\delta}\notag\\
 &\quad\times\frac{(A+l)(B+l)(B+l+1)}
 {(C+l)(C+l+1)(C+l+2)(l+1)}.\label{gauss:eq:q}
\end{align}
For example, the factor $(C-A)(C-A+1)$ arises from $\Gamma(C+2-A)/\Gamma(C-A)$, and the factor $B\delta$ from $\Gamma(B+1)/\Gamma(B)$ and $\Gamma(\delta+1)/\Gamma(\delta)$. The other gamma ratios in \eqref{gauss:eq:p} give the remaining factors of \eqref{gauss:eq:q}. All denominators are nonzero in the real region.

After division by $F(n,j)>0$, \eqref{gauss:eq:WZ} is equivalent to
\begin{equation}\label{gauss:eq:cert}
 r(l)R(l+1)-R(l)=q(l)-1.
\end{equation}
To verify this without a symbolic computation package, put $M=(C-A)(C-B)/(B\delta)$. The contribution from the first term of $R$ is
\begin{align*}
 r(l)\frac{l+1}{\delta}-\frac{l}{\delta}+1
 &=\frac{(A+l)(B+l)-l(C+l)+\delta(C+l)}{\delta(C+l)}\\
 &=\frac{AB+C\delta}{\delta(C+l)}
 =\frac{MB}{C+l},
\end{align*}
since $AB+C(C-A-B)=(C-A)(C-B)$. The definition of $U$ also gives
\begin{equation}\label{gauss:eq:Usimple}
 \frac{B}{C+l}-U(l)
 =\frac{(A+l)(B+l)}{(C+l)(C+l+1)}
 =r(l)\frac{l+1}{C+l+1}.
\end{equation}
Indeed the numerator after subtraction is $B(C+l+1)-B(C-A+1)+l(A+l)=(A+l)(B+l)$.
Combining these identities yields
\begin{align*}
 r(l)R(l+1)-R(l)+1
 &=M\left[r(l)U(l+1)-U(l)+\frac B{C+l}\right]\\
 &=Mr(l)\left[U(l+1)+\frac{l+1}{C+l+1}\right].
\end{align*}
In the last bracket the common denominator is $(C+l+1)(C+l+2)$ and the numerator is
\begin{align*}
 B(C-A+1)&-(l+1)(A+l+1)+(l+1)(C+l+2)\\
 &=(C-A+1)(B+l+1).
\end{align*}
The result is exactly \eqref{gauss:eq:q}. This proves \eqref{gauss:eq:cert} and hence \eqref{gauss:eq:WZ}.
\end{proof}

\subsubsection{Summation of the certificate in the second index}
For fixed $n$, the gamma-ratio asymptotic \cite[Eq.~5.11.12]{DLMF},
\begin{equation}\label{gauss:eq:asym}
 \frac{\Gamma(x+c)}{\Gamma(x+d)}\sim x^{c-d}\qquad(x\to+\infty),
\end{equation}
shows that $p_l(A,B,C)=O(l^{-\delta-1})$. Explicitly, pair $\Gamma(A+l)/\Gamma(l+1)$ and $\Gamma(B+l)/\Gamma(C+l)$; the exponents sum to $A-1+B-C=-\delta-1$. As $U(l)=O(1)$ from its rational formula, $R(l)=O(l+1)$. Therefore, for fixed $n$,
\begin{equation}\label{gauss:eq:Glim}
 G(n,j)=O(j^{-\delta})\longrightarrow 0\qquad(j\to\infty).
\end{equation}
The sum $T_n=\sum_{j=0}^\infty F(n,j)$ exists by \eqref{gauss:eq:normalized} and is the tail of a positive normalized Gauss series. Summing \eqref{gauss:eq:WZ} for $0\leq j\leq J$ and then taking $J\to\infty$ using \eqref{gauss:eq:Glim} gives
\begin{equation}\label{gauss:eq:telesc}
 T_{n+1}-T_n=-G(n,0),\qquad G(n,0)=T_n-T_{n+1}.
\end{equation}
In particular $T_0=1$ by \eqref{gauss:eq:normalized}. Summation over $n=0,\ldots,K$ now gives the exact finite identity
\begin{equation}\label{gauss:eq:finite}
 \sum_{n=0}^K G(n,0)=1-T_{K+1}.
\end{equation}
No interchange of two infinite sums is required: the first limit was at fixed $n$, followed by a finite telescoping sum.

\subsubsection{Control of the remaining Gauss tail}
We next prove $T_n\to0$. For fixed $n$, the full normalized sequence $p_l(A,B,C)$ is positive and has total mass one. If $\delta>1$, its first moment can be evaluated by the same Gauss formula. In fact for $l\geq1$, putting $m=l-1$ and using $l/l!=1/m!$ gives
\begin{align*}
 \sum_{l=0}^\infty l\,p_l(A,B,C)
 &=\frac{\Gamma(C-A)\Gamma(C-B)}{\Gamma(C)\Gamma(\delta)}
   \frac{AB}{C}\sum_{m=0}^\infty
   \frac{(A+1)_m(B+1)_m}{(C+1)_m\,m!}.
\end{align*}
The shifted Gauss series has excess $(C+1)-(A+1)-(B+1)=\delta-1>0$. By \eqref{gauss:eq:gauss}, the series on the right is
\[
 \frac{\Gamma(C+1)\Gamma(\delta-1)}
 {\Gamma(C-A)\Gamma(C-B)}.
\]
After cancellation and the gamma recurrence, the first moment becomes
\begin{equation}\label{gauss:eq:moment}
 \sum_{l=0}^\infty l\,p_l(A,B,C)=\frac{AB}{\delta-1}.
\end{equation}
In the parameter choice of \eqref{gauss:eq:F}, $\delta-1=n-a-b>0$ for every $n\geq1$ in the real region. Since $l/n\geq1$ for $l\geq n$ and the terms are nonnegative,
\begin{equation}\label{gauss:eq:tail}
 0\leq T_n=\sum_{l=n}^\infty p_l(a,b+n,1+2n)
 \leq\frac{a(b+n)}{n(n-a-b)}\longrightarrow0.
\end{equation}
The right-hand side is $O(n^{-1})$. This positivity estimate is used only in the real region; the complex parameter statement will follow by holomorphy.

\subsubsection{The accelerated diagonal and its holomorphic extension}
We identify $G(n,0)$ explicitly. Substituting $l=n$ into \eqref{gauss:eq:R}, and combining its two fractions, gives
\begin{equation}\label{gauss:eq:diagR}
 R(n)=\frac{N_n(a,b)}{\delta(C+n)(C+n+1)},
\end{equation}
with $N_n$ as in \eqref{gauss:eq:N}. Multiplying $R(n)$ by $F(n,0)=p_n(A,B,C)$ and applying $\delta\Gamma(\delta)=\Gamma(\delta+1)$ and $(C+n)(C+n+1)\Gamma(C+n)=\Gamma(C+n+2)$ yields
\begin{equation}\label{gauss:eq:diag}
 G(n,0)=Q_n(a,b)N_n(a,b).
\end{equation}
Thus \eqref{gauss:eq:finite} and \eqref{gauss:eq:tail} prove \eqref{gauss:eq:main} for $a,b\in(1/4,1/2)$. In particular the potentially singular factor $1/\delta$ of the certificate at $n=0$ has been absorbed into $\Gamma(\delta+1)$ in the diagonal; the resulting term is regular near $a+b=1$.

To extend the equality to all of $\Omega$, first note that $1/4<\Re a,\Re b<3/4$ on this domain. Every gamma argument in \eqref{gauss:eq:Q} has positive real part: the smallest possible real parts of $C-A$ and $C-B$ exceed $1/4$, and $\Re(\delta+1)=k+2-\Re(a+b)>k+1/2$. The remaining arguments are also positive in real part. Since the gamma function is holomorphic and nonzero on this half-plane (\cite[\S5.2(i)]{DLMF}), $Q_k$ is holomorphic on $\Omega$. Likewise $B=b+k$ never vanishes there, so $N_k$ is holomorphic.

The gamma recurrence gives an exact successive-index quotient for $Q_k$:
\begin{equation}\label{gauss:eq:Qratio}
 \frac{Q_{k+1}}{Q_k}=
 \frac{(C-A)(C-A+1)(C-B)(A+k)(B+k)(B+k+1)}
 {B(\delta+1)(C+k+2)(C+k+3)(C+k+4)(k+1)},
\end{equation}
where the symbols on the right are taken at index $k$. The shifts are again $B\mapsto B+1$ and $C\mapsto C+2$, with $k\mapsto k+1$. The leading powers of $k$ are of degree six in both numerator and denominator. Dividing by $k^6$, their limiting coefficients are $2\cdot2\cdot1\cdot1\cdot2\cdot2=16$ and $1\cdot1\cdot3\cdot3\cdot3\cdot1=27$, respectively. Since the coefficients of the lower-order terms are bounded on each compact subset of $\Omega$, the quotient tends to $16/27$ uniformly there.

Fix any compact subset $E\subset\Omega$ and any $r\in(16/27,1)$. For all sufficiently large $k$, \eqref{gauss:eq:Qratio} implies $\sup_E |Q_{k+1}/Q_k|\leq r$. By iteration and boundedness of the finitely many initial $Q_k$, there is a constant $M_E$ such that $|Q_k|\leq M_Er^k$ on $E$ for all $k$. The explicit formula \eqref{gauss:eq:N} gives $|N_k|\leq L_E(1+k)^3$: in particular $|k(A+k)/B|=O(k)$ uniformly on $E$. Hence
\begin{equation}\label{gauss:eq:majorant}
 |Q_kN_k|\leq M_E L_E(1+k)^3r^k\qquad((a,b)\in E),
\end{equation}
a summable bound. The sum in \eqref{gauss:eq:main} is locally uniformly convergent and holomorphic. For completeness, on any smaller closed polydisc contained in $\Omega$ one can take a slightly larger closed polydisc still contained in $\Omega$ and apply the Cauchy integral formula successively in the two variables. The uniform convergence on its boundary circles permits the sum to be taken inside the Cauchy integrals, giving termwise parameter derivatives of all finite orders.

Finally fix a real $b\in(1/4,1/2)$. The holomorphic function of $a$ given by the sum minus one vanishes for $a\in(1/4,1/2)$; the one-variable identity theorem makes it zero for every $|a-1/2|<1/4$. For each such complex $a$, repeat the argument in $b$, using the real interval $(1/4,1/2)$. The equality follows throughout $\Omega$, including the central point. This completes the proof of Theorem~\ref{gauss:thm:gauss}. \hfill$\square$

\subsection{Specialization to the known series for \texorpdfstring{$8/\pi$}{8/pi}}
Set $a=b=1/2$ in \eqref{gauss:eq:Q}. Since $A=1/2$, $B=k+1/2$, $C=1+2k$, and $\delta=k$, cancellation gives
\begin{equation}\label{gauss:eq:Qhalf}
 Q_k\base=\frac{\Gamma(2k+1/2)^2\Gamma(k+1/2)}
 {\Gamma(1/2)\Gamma(k+1)^2\Gamma(3k+3)}.
\end{equation}
The special value $\Gamma(1/2)=\sqrt\pi$ and gamma recurrence imply
\begin{equation}\label{gauss:eq:halfgamma}
 \Gamma(j+1/2)=\sqrt\pi\,\frac{(2j)!}{4^j j!}\qquad(j\geq0);
\end{equation}
this also follows directly from \cite[Eqs.~5.4.1--5.4.2]{DLMF}. Substituting $j=2k$ and $j=k$ in \eqref{gauss:eq:Qhalf} yields
\begin{equation}\label{gauss:eq:Qbinom}
 Q_k\base=\pi\frac{(4k)!^2}{(2k)!(k!)^3(3k+2)!\,4^{5k}}=\pi C_k.
\end{equation}
For the second equality, multiply the factorial expressions for $\binom{3k}{k}$ and $\binom{4k}{k}^2$: their product is $(4k)!^2/[(k!)^3(2k)!(3k)!]$. The factors $(3k+1)(3k+2)$ then produce $(3k+2)!$, and $4^{5k}=1024^k$.

For the weight \eqref{gauss:eq:N}, use $(A+k)/B=1$ at the same point. Then
\begin{align}
 N_k\base&=k(3k+1)(3k+2)+(2k+1/2)(k+1/2)(k+3/2)\notag\\
 &=\frac{88k^3+108k^2+36k+3}{8}=\frac{P(k)}8.\label{gauss:eq:Nhalf}
\end{align}
For example, the first term expands to $9k^3+9k^2+2k$, and the second to $2k^3+\frac92 k^2+\frac52 k+\frac38$. Inserting \eqref{gauss:eq:Qbinom} and \eqref{gauss:eq:Nhalf} into \eqref{gauss:eq:main} gives $1=(\pi/8)\sum_{k\geq0}C_k P(k)$. This proves \eqref{gauss:eq:base} directly. The terms at $k=0$ pose no exception: $C_0=1/2$, $Q_0=\pi/2$, and $N_0=3/8$.

\subsection{Differentiation and the harmonic-number weights}
Introduce local variables
\begin{equation}\label{gauss:eq:uv}
 a=1/2-u,\qquad b=1/2-v,
\end{equation}
and regard $Q_k,N_k$ as composed with these affine parameter changes. Write $\partial_u$, $\partial_v$ for the resulting derivatives, and evaluate all displayed derivatives below at $u=v=0$ unless a general argument is explicitly given. Theorem~\ref{gauss:thm:gauss} justifies differentiation of the series. In particular no derivative is taken of the boundary-case unaccelerated series.

\subsubsection{Logarithmic derivatives of the gamma factor}
Use the digamma function $\psi(z)=\Gamma'(z)/\Gamma(z)$, which is well defined at all the positive arguments of interest. For nonnegative integers $j$, the standard values are (\cite[Eqs.~5.4.12--5.4.15]{DLMF})
\begin{align}
 \psi(j+1)&=H_j-\gamma,\label{gauss:eq:psi1}\\
 \psi(j+1/2)&=2H_{2j}-H_j-\gamma-2\log2.\label{gauss:eq:psihalf}
\end{align}
The half-integer formula follows from $\psi(1/2)=-\gamma-2\log2$ by adding $\sum_{i=0}^{j-1}(i+1/2)^{-1}=2H_{2j}-H_j$; for $j=0$ the sum is empty. Here $\gamma$ denotes Euler's constant.

The gamma factor is nonzero on $\Omega$, so logarithmic derivatives can be written as $\partial Q_k/Q_k$ without choosing a branch of a complex logarithm. Before specializing, use the affine derivatives $\partial_u A=-1$, $\partial_v B=-1$, $\partial_u\delta=\partial_v\delta=1$, while $C,k$ are constant. The chain rule in \eqref{gauss:eq:Q} gives
\begin{align}
 \frac{\partial_u Q_k}{Q_k}&=\psi(C-A)-\psi(A+k)+\psi(A)-\psi(\delta+1),\label{gauss:eq:Qu}\\
 \frac{\partial_v Q_k}{Q_k}&=\psi(C-B)-\psi(B+k)+\psi(B)-\psi(\delta+1).\label{gauss:eq:Qv}
\end{align}
The signs come respectively from the numerator arguments $C-A,A+k$ and denominator arguments $A,\delta+1$, and analogously for $B$. Substituting the central values in these expressions produces
\begin{align*}
 \left.\frac{\partial_u Q_k}{Q_k}\right|_{0}
 &=\psi(2k+1/2)-\psi(k+1/2)+\psi(1/2)-\psi(k+1),\\
 \left.\frac{\partial_v Q_k}{Q_k}\right|_{0}
 &=2\psi(k+1/2)-\psi(2k+1/2)-\psi(k+1).
\end{align*}
Using \eqref{gauss:eq:psi1}--\eqref{gauss:eq:psihalf} now gives, after cancellation of $\gamma$,
\begin{align}
 L_u(k):=\left.\frac{\partial_u Q_k}{Q_k}\right|_{0}
 &=2H_{4k}-3H_{2k}-2\log2,\label{gauss:eq:Lu}\\
 L_v(k):=\left.\frac{\partial_v Q_k}{Q_k}\right|_{0}
 &=5H_{2k}-2H_{4k}-3H_k-2\log2.\label{gauss:eq:Lv}
\end{align}
For instance, in \eqref{gauss:eq:Lu} the harmonic contribution is $(2H_{4k}-H_{2k})-(2H_{2k}-H_k)-H_k=2H_{4k}-3H_{2k}$. Adding \eqref{gauss:eq:Lu} and \eqref{gauss:eq:Lv} gives the second needed direction:
\begin{equation}\label{gauss:eq:Lsum}
 L_u(k)+L_v(k)=2H_{2k}-3H_k-4\log2.
\end{equation}
Thus the harmonic factors in Sun's two identities arise exactly from two different logarithmic derivatives of the same gamma product.

\subsubsection{Derivatives of the rational weight}
The polynomial corrections come from differentiating $N_k$, not from a separate summation. To track the calculation, set
\[
 X=C-A,\qquad Y=C-B,\qquad J=C-A+1-\frac{k(A+k)}{B}.
\]
Then $N_k=k(C+k)(C+k+1)+XYJ$. The first term is independent of $u,v$. The derivatives of $X$ and $Y$ are $\partial_u X=\partial_v Y=1$, $\partial_v X=\partial_u Y=0$. Also
\[
 \partial_u J=1+\frac{k}{B},\qquad
 \partial_v J=-\frac{k(A+k)}{B^2},
\]
by differentiating the quotient and recalling $\partial_v B=-1$. The product rule therefore gives
\begin{align}
 \partial_u N_k&=YJ+XY\left(1+\frac{k}{B}\right),\label{gauss:eq:Nu}\\
 \partial_v N_k&=XJ-XY\frac{k(A+k)}{B^2}.\label{gauss:eq:Nv}
\end{align}
At $u=v=0$, the values are $X=2k+1/2$, $Y=B=A+k=k+1/2$, and $J=k+3/2$. In particular, \eqref{gauss:eq:Nu} becomes
\begin{align}
 \left.\partial_u N_k\right|_0
 &=(k+1/2)(k+3/2)+(2k+1/2)^2\notag\\
 &=5k^2+4k+1.\label{gauss:eq:Nu0}
\end{align}
Similarly \eqref{gauss:eq:Nv} gives
\begin{equation}\label{gauss:eq:Nv0}
 \left.\partial_v N_k\right|_0=(2k+1/2)(k+3/2-k)=3k+\frac34.
\end{equation}
Consequently
\begin{align}
 8\left.\partial_u N_k\right|_0&=40k^2+32k+8,\label{gauss:eq:cor27}\\
 8\left.(\partial_u+\partial_v)N_k\right|_0&=40k^2+56k+14.\label{gauss:eq:cor26}
\end{align}
These are precisely the rational corrections in Eqs.~\eqref{gauss:eq:s27} and \eqref{gauss:eq:s26}, respectively.

\subsection{Proof of Theorem~\ref{gauss:thm:sun}}
Apply $\partial_u+\partial_v$ to \eqref{gauss:eq:main} in the local variables \eqref{gauss:eq:uv}. Its right-hand side is constant, so the derivative is zero. Using \eqref{gauss:eq:Qbinom}, \eqref{gauss:eq:Nhalf}, \eqref{gauss:eq:Lsum}, and \eqref{gauss:eq:cor26}, the product rule yields
\begin{align*}
 0=\frac{\pi}{8}\sum_{k=0}^\infty C_k\big[&P(k)(2H_{2k}-3H_k-4\log2)\\
 &+40k^2+56k+14\big].
\end{align*}
Rearranging and using \eqref{gauss:eq:base}, we obtain
\[
 \sum_{k=0}^\infty C_k[P(k)(2H_{2k}-3H_k)+40k^2+56k+14]
 =4\log2\cdot\frac8\pi=\frac{32\log2}{\pi}.
\]
This is \eqref{gauss:eq:s26}, namely Sun's formula (4.26).

For the second formula use $\partial_u$ alone. Equations \eqref{gauss:eq:Lu} and \eqref{gauss:eq:cor27} give
\begin{align*}
 0=\frac{\pi}{8}\sum_{k=0}^\infty C_k\big[&P(k)(2H_{4k}-3H_{2k}-2\log2)\\
 &+40k^2+32k+8\big].
\end{align*}
Rearrangement and \eqref{gauss:eq:base} then give
\[
 \sum_{k=0}^\infty C_k[P(k)(2H_{4k}-3H_{2k})+40k^2+32k+8]
 =2\log2\cdot\frac8\pi=\frac{16\log2}{\pi}.
\]
This is \eqref{gauss:eq:s27}, namely Sun's formula (4.27). The absolute convergence of the two sums follows either from the local uniform convergence argument for the differentiated series together with \eqref{gauss:eq:base}, or directly from $C_{k+1}/C_k\to16/27$ by \eqref{gauss:eq:Qratio} and \eqref{gauss:eq:Qbinom}, since $P(k)=O(k^3)$ and $H_{4k}=O(1+\log(k+1))$. All rearrangements are therefore justified. \hfill$\square$

\subsection{Consequences and supplementary verification}
Theorem~\ref{gauss:thm:gauss} gives further identities by taking higher and mixed derivatives. For example, writing $\mathcal L_k=(\partial_u Q_k)/Q_k$ at general local parameters, the second $u$-derivative of \eqref{gauss:eq:main} states
\begin{equation}\label{gauss:eq:second}
 0=\sum_{k=0}^\infty Q_k\left[N_k(\mathcal L_k^2+\partial_u\mathcal L_k)+2\mathcal L_k\partial_u N_k+\partial_u^2 N_k\right].
\end{equation}
This follows solely from the product rule and $\partial_u^2 Q_k=Q_k(\mathcal L_k^2+\partial_u\mathcal L_k)$. In particular one may evaluate it at $u=v=0$ to obtain identities involving second-order harmonic numbers using derivatives of the digamma function. The present paper does not claim that such higher derivatives resolve any additional specific conjecture.

As supplementary numerical consistency checks, we summed 500 terms of the accelerated parameter series using the recurrence \eqref{gauss:eq:Qratio}, and 500 terms of the three specialized series with 85-decimal-digit working precision. For the latter sums, the weight was updated by the exact ratio
\begin{equation}\label{gauss:eq:Cratio}
 \frac{C_{k+1}}{C_k}=\frac{16}{27}\,
 \frac{(k+1/2)(k+1/4)^2(k+3/4)^2}
 {(k+1)^3(k+4/3)(k+5/3)},\qquad C_0=\frac12,
\end{equation}
which follows by expanding \eqref{gauss:eq:Qratio} at the central parameters and canceling equal factors, or directly from the factorial formula in \eqref{gauss:eq:Qbinom}. The harmonic numbers were accumulated via $H_j=H_{j-1}+1/j$. The specialized values agree with the corresponding right-hand sides to the displayed digits:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Series & Value (rounded to 34 decimal places)\\
\midrule
\eqref{gauss:eq:base} & $2.5464790894703253723021402139602298$\\
\eqref{gauss:eq:s26} & $7.0603392048848509886866058277759261$\\
\eqref{gauss:eq:s27} & $3.5301696024424254943433029138879631$\\
\bottomrule
\end{tabular}
\end{center}
At 85-digit working precision the absolute discrepancies in these three tests were below $6\cdot10^{-85}$. For the parameter identity, tested at $(a,b)=(0.5,0.5),(0.4,0.47),(0.52,0.44)$ and $(0.49+0.03i,0.51+0.02i)$, the observed absolute discrepancies were below $4\cdot10^{-85}$. These are numerical checks, not certified error bounds or premises of the proof. The certificate \eqref{gauss:eq:cert} and the three rational weight evaluations were also checked by symbolic algebra, but the explicit hand derivations above suffice.

\section{Formulas (4.28) and (4.29) from Li and Chu}\label{sec:lichu}

\subsection{Statement and notation}
For integers $n\geq 0$, let $H_n=\sum_{j=1}^n j^{-1}$ and $O_n=\sum_{j=1}^n (2j-1)^{-1}$, with both empty sums equal to zero. Set
\begin{equation}\label{lichu:weight}
 P(n)=368n^3+400n^2+118n+9,\qquad
 w_n=\frac{\binom{3n}{n}\binom{4n}{n}^{2}}{(3n+1)(3n+2)4096^n}.
\end{equation}
\begin{theorem}[Sun, \cite{Sun}, Conjecture 4.27, p.~21]
The following series converge absolutely, and their values are
\begin{align}
 S_{28}&=\sum_{n=0}^{\infty}w_n\bigl[P(n)(H_{2n}+H_n)-128n^2-136n-31\bigr]
 =-64\Ltwo,\label{lichu:s28}\\
 S_{29}&=\sum_{n=0}^{\infty}w_n\bigl[P(n)(2H_{4n}-5H_{2n})+192n^2+212n+46\bigr]
 =96\Ltwo.\label{lichu:s29}
\end{align}
These are equations (4.28) and (4.29), respectively, in version 10 of \cite{Sun}.
\end{theorem}
The essential input is the set of coefficient identities in Li and Chu \cite[Section 2.8, items 2--4]{LiChu2026}, derived there from their hypergeometric transformation (23). We use those identities as published theorems; no conjectural evaluation is used as a premise.

\subsection{Conversion of the factorial weight and convergence}
Write $(a)_n=\prod_{j=0}^{n-1}(a+j)$, with $(a)_0=1$, and introduce the weight from \cite[Section 2.8]{LiChu2026}:
\begin{equation}\label{lichu:V}
 V_n=\left(\frac4{27}\right)^n
 \frac{(\tfrac12)_n(\tfrac14)_n^2(\tfrac34)_n^2}
 {(1)_n^3(\tfrac43)_n(\tfrac53)_n}.
\end{equation}
\begin{lemma}\label{lichu:lem}
For every integer $n\geq0$, $V_n=2w_n$.
\end{lemma}
\begin{proof}
The factorial definition of the binomial coefficient gives
\[
 w_n=\frac{(4n)!^2}{(n!)^3(2n)!(3n+2)!\,4096^n}.
\]
Grouping factors by residue class gives the three finite-product formulas
\begin{align*}
 (4n)!&=4^{4n}(\tfrac14)_n(\tfrac12)_n(\tfrac34)_n(1)_n,\\
 (2n)!&=2^{2n}(\tfrac12)_n(1)_n,\\
 (3n+2)!&=2\,3^{3n}(1)_n(\tfrac43)_n(\tfrac53)_n.
\end{align*}
For the last equality, start with $2!$ and group the factors $3j+3,3j+4,3j+5$ for $0\leq j<n$. The first two equalities follow by grouping consecutive blocks of four and two factors. Substitution and cancellation, using $n!=(1)_n$, yield
\[
 w_n=\frac12\left(\frac{4^8}{2^2\,3^3\,4096}\right)^n
 \frac{(\tfrac12)_n(\tfrac14)_n^2(\tfrac34)_n^2}
 {(1)_n^3(\tfrac43)_n(\tfrac53)_n}=\frac{V_n}{2}.
\]
This includes $n=0$, for which $w_0=1/2$ and $V_0=1$.
\end{proof}
The corresponding nonharmonic evaluation is Chu and Zhang \cite[Example 106, p.~508]{ChuZhang}, also cited in Sun's Remark 4.28. Their summand is $V_nP(n)$, with value $32/\pi$; dividing by two gives $16/\pi$ in the normalization of \eqref{lichu:weight}. This historical evaluation is not a premise of the harmonic proof.

The ratio of successive weights is
\[
 \frac{V_{n+1}}{V_n}=\frac4{27}
 \frac{(n+\tfrac12)(n+\tfrac14)^2(n+\tfrac34)^2}
 {(n+1)^3(n+\tfrac43)(n+\tfrac53)}<\frac4{27}.
\]
Indeed each numerator factor is less than $n+1$, and each denominator factor is at least $n+1$. Thus $0<V_n\leq(4/27)^n$. The harmonic numbers satisfy $0\leq H_j\leq j$ and $0\leq O_j\leq j$. All summands in this note are therefore bounded in modulus by a constant times $(n+1)^4(4/27)^n$. The latter series converges by the ratio test. This proves absolute convergence and justifies the additions and scalar multiplications of series below.

\subsection{The published identities of Li and Chu}
For concision define
\[
 A(n)=31+136n+128n^2,\quad
 B(n)=7+46n+32n^2,\quad C(n)=39+166n+160n^2.
\]
The three identities needed from \cite[Section 2.8]{LiChu2026} are, in their original normalization,
\begin{align}
 \sum_{n=0}^{\infty}V_n\bigl[2A(n)-P(n)(3H_n+2O_n)\bigr]
 &=256\Ltwo,\label{lichu:lc1}\\
 \sum_{n=0}^{\infty}V_n\bigl[B(n)-P(n)(4O_n-3O_{2n})\bigr]
 &=32\Ltwo,\label{lichu:lc2}\\
 \sum_{n=0}^{\infty}V_n\bigl[C(n)-P(n)(2H_n+O_{2n})\bigr]
 &=160\Ltwo.\label{lichu:lc3}
\end{align}
More precisely, \eqref{lichu:lc1}, \eqref{lichu:lc2}, and \eqref{lichu:lc3} correspond to the coefficient specializations $\Lambda_1(1,1,0,0)$ (item 3), $\Lambda_1(2,2,0,3)$ (item 2), and $\Lambda_1(2,2,0,-1)$ (item 4), respectively. The common cubic polynomial is exactly $P(n)$ in \eqref{lichu:weight}.

\subsection{Proof of Sun's formula (4.28)}
Separating even and odd denominators in $H_{2n}$ gives
\begin{equation}\label{lichu:odd}
 H_{2n}=\tfrac12H_n+O_n,\qquad H_{4n}=\tfrac12H_{2n}+O_{2n}.
\end{equation}
These elementary identities also hold at $n=0$ and agree with the notation of \cite[Section 1]{LiChu2026}. In particular,
\[
 3H_n+2O_n=3H_n+2H_{2n}-H_n=2(H_n+H_{2n}).
\]
The summand on the left of \eqref{lichu:lc1} thus equals
\[
 2V_n[A(n)-P(n)(H_n+H_{2n})]
 =-4w_n[P(n)(H_n+H_{2n})-A(n)],
\]
where Lemma~\ref{lichu:lem} accounts for the second factor of two. Consequently \eqref{lichu:lc1} is precisely $-4S_{28}=256\log 2/\pi$. Dividing by $-4$ gives \eqref{lichu:s28}.

\subsection{Proof of Sun's formula (4.29)}
Add \eqref{lichu:lc2} and \eqref{lichu:lc3}. The polynomial terms combine to
\[
 B(n)+C(n)=46+212n+192n^2,
\]
and the harmonic terms combine to
\begin{align*}
 (4O_n-3O_{2n})+(2H_n+O_{2n})
 &=4O_n-2O_{2n}+2H_n\\
 &=4(H_{2n}-\tfrac12H_n)-2(H_{4n}-\tfrac12H_{2n})+2H_n\\
 &=5H_{2n}-2H_{4n},
\end{align*}
by \eqref{lichu:odd}. Hence the sum of the two published identities reads
\[
 192\Ltwo=\sum_{n=0}^{\infty}V_n
 [P(n)(2H_{4n}-5H_{2n})+192n^2+212n+46].
\]
By Lemma~\ref{lichu:lem}, the right-hand side is $2S_{29}$. Division by two proves \eqref{lichu:s29}, completing the theorem. \hfill\(\square\)

\subsection{Numerical check and scope}
As an independent check of the transcription and normalization (not as a premise of the proof), the partial sums over $0\leq n\leq100$, computed with 90-decimal-digit working precision, give
\begin{align*}
 S_{28}^{(100)}&=-14.120678409769701977373211655551852\ldots,\\
 S_{29}^{(100)}&=\phantom{-}21.181017614654552966059817483327778\ldots .
\end{align*}
The observed absolute differences from the corresponding closed forms are approximately $9.52\times10^{-84}$ and $1.40\times10^{-83}$. The first summands are $-31/2$ and $23$, respectively, which also check the normalization at $n=0$.

\section{An alternating acceleration for formula (4.30)}\label{sec:alternating}

\subsection{Introduction and statement}
For $n\geq 0$, let $H_n=\sum_{j=1}^n j^{-1}$, with $H_0=0$, and put
\begin{equation}\label{alternating:eq:PQ}
\begin{aligned}
P(n)&=896n^3+992n^2+296n+21,\\
Q(n)&=576n^2+544n+110,\qquad D_n=(3n+1)(3n+2),\\
B_n&=\frac{\binom{3n}{n}\binom{4n}{n}^2}{(-2^{14})^n}.
\end{aligned}
\end{equation}
In Conjecture~4.29 of \cite{Sun}, dated 12 February 2025, Sun proposed the following identity (numbered (4.30) in version~10).
\begin{theorem}[Sun's identity (4.30)]\label{alternating:thm:sun}
\begin{equation}\label{alternating:eq:sun}
\sum_{n=0}^{\infty}\frac{B_n}{D_n}
\bigl[P(n)(4H_{4n}-4H_{2n}+3H_n)-Q(n)\bigr]
=-\frac{256\log 2}{\pi}.
\end{equation}
\end{theorem}
The motivation, recorded in Remark~4.30 of \cite{Sun}, is the evaluation
\begin{equation}\label{alternating:eq:known}
\sum_{n=0}^{\infty}\frac{B_nP(n)}{D_n}=\frac{32}{\pi},
\end{equation}
which is Chu and Zhang \cite[Example~97, p.~507]{ChuZhang}. Their original value is $64/\pi$ with Pochhammer weight $h_n(-1/27)$, defined in Section~\ref{sec:gauss}; the general factorial decomposition there, at $M=-16384$, gives $B_n/D_n=h_n(-1/27)/2$. The polynomial is identical, so their evaluation is exactly \eqref{alternating:eq:known} after division by two. We recover it independently below. Their work develops accelerated hypergeometric series through summation by parts. The coefficient-extraction approach to harmonic series is also developed in Li and Chu \cite{LiChu2026}, in particular for alternating series evaluated using a classical very-well-poised ${}_4F_3(-1)$ summation. We use this established methodology, but give the particular acceleration and all its coefficient calculations directly. No claim of priority for the resulting proof is made here.

\subsection{Elementary recurrences}\label{alternating:local:recurrence}
Write $(x)_j=\prod_{r=0}^{j-1}(x+r)$, with $(x)_0=1$, and define
\begin{equation}\label{alternating:eq:F}
\F(a,b,c,d)=\sum_{j=0}^{\infty}(-1)^j(a+2j)W_j,
\quad W_j=\frac{(b)_j(c)_j(d)_j}{(1+a-b)_j(1+a-c)_j(1+a-d)_j}.
\end{equation}
We initially use positive real parameters, with positive denominator parameters, satisfying
\begin{equation}\label{alternating:eq:condition}
\Delta=3+3a-2(b+c+d)>1.
\end{equation}
By the gamma-ratio estimate \cite[Eq.~5.11.12]{DLMF}, $W_j=O(j^{-\Delta})$ for fixed parameters. Moreover,
\[
\frac{(a+2j+2)W_{j+1}}{(a+2j)W_j}
=1+\frac{1-\Delta}{j}+O(j^{-2}).
\]
Thus the positive magnitudes eventually decrease to zero, and \eqref{alternating:eq:F} converges by the alternating-series test. We apply the following identities only in this domain.
\begin{lemma}\label{alternating:lem:rec}
Let the parameters satisfy the conditions above. Then
\begin{align}
\F(a,b,c,d)&=a-b+\frac{b(1+a-c-d)}{(1+a-c)(1+a-d)}
\F(a+1,b+1,c,d),\label{alternating:eq:A}\\
\F(a,b,c,d)&=a-\frac{bcd}{(1+a-b)(1+a-c)(1+a-d)}
\F(a+2,b+1,c+1,d+1).\label{alternating:eq:B}
\end{align}
The analogue of \eqref{alternating:eq:A} with $b$ and $c$ interchanged also holds.
\end{lemma}
\begin{proof}
For \eqref{alternating:eq:A}, put $u=b(1+a-c-d)/[(1+a-c)(1+a-d)]$ and let $W'_j$ denote the weight with parameters $(a+1,b+1,c,d)$. The identities $(x+1)_j/(x)_j=(x+j)/x$ give
\begin{equation}\label{alternating:eq:shiftW}
u W'_j=W_j\frac{(b+j)(1+a-c-d)}{(1+a-c+j)(1+a-d+j)}.
\end{equation}
Set $T_j=(-1)^j(a-b+j)W_j$. We claim that
\begin{equation}\label{alternating:eq:tel}
(-1)^j\bigl[(a+2j)W_j-u(a+1+2j)W'_j\bigr]=T_j-T_{j+1}.
\end{equation}
Indeed, the ratio $W_{j+1}/W_j$ equals
\[
\frac{(b+j)(c+j)(d+j)}{(1+a-b+j)(1+a-c+j)(1+a-d+j)}.
\]
After dividing \eqref{alternating:eq:tel} by $(-1)^j W_j$, the asserted equality is
\begin{align*}
&a+2j-\frac{(b+j)(1+a-c-d)(a+1+2j)}{(1+a-c+j)(1+a-d+j)}\\
&\qquad=a-b+j+\frac{(b+j)(c+j)(d+j)}{(1+a-c+j)(1+a-d+j)}.
\end{align*}
To verify it, cancel $a-b+j$ and divide by $b+j$. The resulting equality is simply
\[
(1+a-c+j)(1+a-d+j)
=(1+a-c-d)(a+1+2j)+(c+j)(d+j),
\]
which follows by multiplication. Summing \eqref{alternating:eq:tel} from $j=0$ to $J$ gives $T_0-T_{J+1}$. Since $T_0=a-b$ and $T_{J+1}=O(J^{1-\Delta})\to0$, \eqref{alternating:eq:A} follows. The shifted series converges because its value of $\Delta$ is $\Delta+1$. The symmetry in $b,c,d$ gives the other recurrence of type \eqref{alternating:eq:A}.

For \eqref{alternating:eq:B}, separate the term $j=0$, equal to $a$. In the tail set $j=k+1$. Use $(x)_{k+1}=x(x+1)_k$ and $(-1)^{k+1}=-(-1)^k$; the resulting parameters are $(a+2,b+1,c+1,d+1)$. Their value of $\Delta$ is unchanged. This yields \eqref{alternating:eq:B} with the stated coefficient.
\end{proof}

\subsection{A three-step acceleration}
Apply \eqref{alternating:eq:A} first to $b$, next to $c$ in the shifted series, and finally apply \eqref{alternating:eq:B}. With
\begin{align*}
u&=\frac{b(1+a-c-d)}{(1+a-c)(1+a-d)},&
v&=\frac{c(1+a-b-d)}{(1+a-b)(2+a-d)},
\end{align*}
the intermediate identities read
\begin{align*}
\F(a,b,c,d)&=a-b+u\F(a+1,b+1,c,d),\\
\F(a+1,b+1,c,d)&=a+1-c+v\F(a+2,b+1,c+1,d),\\
\F(a+2,b+1,c+1,d)&=a+2\\
&\quad-\frac{(b+1)(c+1)d}{(2+a-b)(2+a-c)(3+a-d)}\\
&\qquad\times\F(a+4,b+2,c+2,d+1).
\end{align*}
Substitution gives the single recurrence
\begin{equation}\label{alternating:eq:accelerate}
\F(a,b,c,d)=R+M\F(a+4,b+2,c+2,d+1),
\end{equation}
where
\begin{align}
R&=a-b+u(a+1-c)+uv(a+2),\label{alternating:eq:R}\\
M&=-\frac{uv(b+1)(c+1)d}{(2+a-b)(2+a-c)(3+a-d)}.\label{alternating:eq:M}
\end{align}
The combined step increases $\Delta$ by $2$, so convergence is maintained throughout the iteration.

\subsection{A parametric gamma-quotient identity}
For $n\geq0$, specialize to
\begin{equation}\label{alternating:eq:params}
a_n=\tfrac12+4n-t,\quad b_n=c_n=\tfrac12+2n+t,\quad d_n=\tfrac12+n-t.
\end{equation}
Denote the corresponding values in \eqref{alternating:eq:R}--\eqref{alternating:eq:M} by $R_n(t), M_n(t)$, and define $A_0(t)=1$, $A_n(t)=\prod_{j=0}^{n-1}M_j(t)$ for $n\geq1$. Direct substitution gives the following explicit formulas:
\begin{align}
R_n(t)&=\frac{P(n)-Q(n)t-(96n+52)t^2-8t^3}{32D_n},\label{alternating:eq:Rexplicit}\\
M_n(t)&=-\frac{(2n+1-2t)(4n+1+2t)^2(4n+3+2t)^2}{1536(n+1)(3n+1)(3n+2)(n+1-t)^2}.\label{alternating:eq:Mexplicit}
\end{align}
For clarity, the intermediate simplifications in this substitution are
\[
u=\frac{2n+\tfrac12+t}{2(3n+1)},\qquad
v=\frac{2n+\tfrac12+t}{2(3n+2)},
\]
because $1+a_n-c_n-d_n=n+\tfrac12-t$ and $1+a_n-c_n=2n+1-2t$. If $x=4n+1+2t$, the unexpanded numerator of $R_n(t)$ over $32D_n$ is
\begin{equation*}
32D_n(2n-2t)+8(3n+2)x(2n+1-2t)+x^2(8n+5-2t).
\end{equation*}
Expanding this polynomial gives \eqref{alternating:eq:Rexplicit}; in \eqref{alternating:eq:M}, the remaining factors are $b_n+1=c_n+1=(4n+3+2t)/2$, $d_n=(2n+1-2t)/2$, $2+a_n-b_n=2(n+1-t)$ and $3+a_n-d_n=3(n+1)$, yielding \eqref{alternating:eq:Mexplicit}.

\begin{theorem}[Parametric identity]\label{alternating:thm:param}
For $|t|<1/20$ (complex $t$),
\begin{equation}\label{alternating:eq:param}
\boxed{\displaystyle
\alternatingG(t):=\frac{\Gamma(1-2t)^2}{\Gamma(\tfrac12-t)\Gamma(\tfrac12-3t)}
=\sum_{n=0}^{\infty} A_n(t)R_n(t).}
\end{equation}
The series is locally uniformly convergent and may be differentiated termwise to any finite order on this disk.
\end{theorem}
\begin{proof}
We first work with real $|t|<1/20$. All numerator and denominator parameters are positive and $\Delta_n=\tfrac32+2n-5t>1$. Applying \eqref{alternating:eq:accelerate} repeatedly gives the finite identity
\begin{equation}\label{alternating:eq:finite}
\F(a_0,b_0,c_0,d_0)=\sum_{n=0}^{N-1} A_n(t)R_n(t)+A_N(t)\F(a_N,b_N,c_N,d_N).
\end{equation}
We prove that its remainder vanishes. For $N\geq2$, the two ratios of Pochhammer symbols involving $b_N,c_N$ in \eqref{alternating:eq:F} lie between $0$ and $1$, since their denominator parameters exceed their numerator parameters by $\tfrac12-3t>0$. The denominator parameter of the third ratio is $1+a_N-d_N=1+3N$, and exceeds $d_N$ by $\tfrac12+2N+t\geq3$. Hence for all $j\geq0$,
\begin{align*}
0<W_j&\leq \frac{(d_N)_j}{(d_N+3)_j}
=\frac{(d_N)_3}{(d_N+j)_3}
\leq C\frac{N^3}{(N+j)^3}.
\end{align*}
The constant $C$ is independent of real $|t|<1/20$, $N\geq2$, and $j\geq0$. Also $a_N+2j\leq C'(N+j)$. Consequently
\begin{align*}
|\F(a_N,b_N,c_N,d_N)|
&\leq C''N^3\sum_{j=0}^{\infty}(N+j)^{-2}\\
&\leq C''N^3(N^{-2}+N^{-1})=O(N^2).
\end{align*}
Here the second inequality follows by comparison with the integral of $x^{-2}$.

From \eqref{alternating:eq:Mexplicit}, the leading coefficients in $n$ show that
\begin{equation}\label{alternating:eq:ratio}
M_n(t)\longrightarrow -\frac1{27}
\end{equation}
uniformly for complex $|t|\leq1/20$. Indeed, dividing numerator and denominator by $n^5$ yields the limit $-512/(1536\cdot9)=-1/27$, with an error $O(1/n)$ uniform on the closed disk. Therefore, for any fixed $1/27<\rho<1$, there is a constant $C_\rho$ such that $|A_N(t)|\leq C_\rho\rho^N$ uniformly on that disk (bound the finitely many initial factors separately). The remainder in \eqref{alternating:eq:finite} is $O(N^2\rho^N)$ for real $t$ and tends to zero.

It remains to evaluate the initial series. The classical very-well-poised ${}_4F_3(-1)$ summation is recorded in Li and Chu \cite[\S2.6]{LiChu2026}, with reference to Bailey \cite[\S4.4, Eq.~(3), p.~28]{Bailey}. In the parameter range needed here it states
\begin{equation}\label{alternating:eq:dougall}
\sum_{j=0}^{\infty}\frac{(-1)^j(a+2j)(a)_j(b)_j(c)_j}{a\,j!\,(1+a-b)_j(1+a-c)_j}
=\frac{\Gamma(1+a-b)\Gamma(1+a-c)}{\Gamma(1+a)\Gamma(1+a-b-c)}.
\end{equation}
For completeness, we derive this formula from Rogers--Dougall summation \cite[Eq.~16.4.9]{DLMF}, so that the proof does not depend on access to Bailey's book. Assume $a,b,c>0$, $1+a-b,1+a-c,1+a-b-c>0$, and $\Delta_*=3+a-2(b+c)>1$. Write
\[
 U_j=\frac{(a+2j)(a)_j(b)_j(c)_j}{a\,j!\,(1+a-b)_j(1+a-c)_j}.
\]
Setting the fourth ordinary upper parameter in Rogers--Dougall's ${}_5F_4(1)$ sum equal to $-N$, for an integer $N\geq0$, yields the terminating identity
\[
 \sum_{j=0}^N (-1)^j U_j\,v_{N,j}
 =\frac{(1+a)_N(1+a-b-c)_N}{(1+a-b)_N(1+a-c)_N},
 \qquad v_{N,j}=\prod_{r=0}^{j-1}\frac{N-r}{N+1+a+r}.
\]
Here $v_{N,0}=1$, and we extend $v_{N,j}=0$ for $j>N$. Indeed $(1+a/2)_j/(a/2)_j=(a+2j)/a$, and $(-N)_j/(1+a+N)_j=(-1)^j v_{N,j}$. The gamma factors on the evaluated side of Rogers--Dougall combine to the four rising factorials by the gamma recurrence. The convergence condition $1+a-b-c+N>0$ and all lower-parameter conditions hold.

For fixed $j$, $v_{N,j}\to1$; also $0\leq v_{N,j}\leq1$ and the sequence decreases in $j$, since the successive ratio before termination is $(N-j)/(N+1+a+j)$. Gamma-ratio asymptotics \cite[Eq.~5.11.12]{DLMF} give $U_j=O(j^{1-\Delta_*})$, and the exact successive ratio is
\[
 \frac{U_{j+1}}{U_j}=
 \frac{a+2j+2}{a+2j}\,
 \frac{(a+j)(b+j)(c+j)}{(j+1)(1+a-b+j)(1+a-c+j)}
 =1+\frac{1-\Delta_*}{j}+O(j^{-2}).
\]
Consequently $U_j$ is eventually decreasing to zero. For any sufficiently large $J$, the alternating-series remainder from $j=J$ is bounded in absolute value by $U_J$, uniformly in $N$, both with and without the factors $v_{N,j}$. Taking $N\to\infty$ in the finitely many terms $j<J$, then $J\to\infty$, justifies the limit without assuming absolute convergence. On the right, the gamma recurrence and the same gamma-ratio asymptotic give
\[
 \frac{(1+a)_N(1+a-b-c)_N}{(1+a-b)_N(1+a-c)_N}
 \longrightarrow
 \frac{\Gamma(1+a-b)\Gamma(1+a-c)}{\Gamma(1+a)\Gamma(1+a-b-c)},
\]
since the powers of $N$ in the two gamma ratios cancel. This proves \eqref{alternating:eq:dougall} under the stated sufficient conditions.

For $a=a_0=1/2-t$, $b=b_0=c=c_0=1/2+t$ and real $|t|\leq1/20$, these conditions hold: $1+a-b=1+a-c=1-2t\geq9/10$, $1+a-b-c=1/2-3t\geq7/20$, and $\Delta_*=3/2-5t\geq5/4$. Since $d_0=a_0$, the denominator $(1+a_0-d_0)_j$ in \eqref{alternating:eq:F} is $(1)_j=j!$. Hence \eqref{alternating:eq:dougall}, multiplied by $a_0$, and $\Gamma(1+a_0)=a_0\Gamma(a_0)$ give
\begin{align*}
\F(a_0,b_0,c_0,d_0)
&=\frac{\Gamma(1+a_0-b_0)\Gamma(1+a_0-c_0)}{\Gamma(a_0)\Gamma(1+a_0-b_0-c_0)}\\
&=\frac{\Gamma(1-2t)^2}{\Gamma(\tfrac12-t)\Gamma(\tfrac12-3t)}.
\end{align*}
The limiting form of \eqref{alternating:eq:finite} now proves \eqref{alternating:eq:param} for real $t$.

For the extension to complex $t$, the denominators of the rational functions in \eqref{alternating:eq:Rexplicit}--\eqref{alternating:eq:Mexplicit} are nonzero: $n+1$, $3n+1$, $3n+2$ are positive and $|n+1-t|\ge n+19/20$ on $|t|\le1/20$. The gamma arguments $1-2t$, $1/2-t$ and $1/2-3t$ have real parts at least $9/10$, $9/20$ and $7/20$, respectively. These strict bounds persist on a slightly larger disk, so each $A_n(t)R_n(t)$ and $\alternatingG(t)$ is holomorphic on a neighborhood of the closed disk. Equations \eqref{alternating:eq:Rexplicit} and \eqref{alternating:eq:ratio} give $|R_n(t)|\leq C(n+1)$ and $|A_n(t)R_n(t)|\leq CC_\rho(n+1)\rho^n$ uniformly there. The Weierstrass $M$-test and the theorem on locally uniform limits of holomorphic functions imply that the sum is holomorphic in the open disk and can be differentiated termwise (by the Cauchy integral formula). The identity theorem extends the real equality to the entire open disk. No choice of a complex logarithm is needed in this argument.
\end{proof}

\subsection{Extracting the harmonic identity}
\subsubsection{The coefficient at the origin}
From \eqref{alternating:eq:Rexplicit},
\begin{equation}\label{alternating:eq:Rvalues}
R_n(0)=\frac{P(n)}{32D_n},\qquad R'_n(0)=-\frac{Q(n)}{32D_n}.
\end{equation}
We next verify that $A_n(0)=B_n$. Indeed,
\begin{align*}
B_n&=\frac{(4n)!^2}{(n!)^3(2n)!(3n)!(-2^{14})^n},\\
\frac{B_{n+1}}{B_n}
&=-\frac{\prod_{r=1}^4(4n+r)^2}{2^{14}(n+1)^3(2n+1)(2n+2)(3n+1)(3n+2)(3n+3)}\\
&=-\frac{(2n+1)(4n+1)^2(4n+3)^2}{1536(n+1)^3D_n}=M_n(0).
\end{align*}
Since $A_0(0)=B_0=1$ and the ratios agree, $A_n(0)=B_n$ by induction. Setting $t=0$ in \eqref{alternating:eq:param} and using $\Gamma(1)=1$, $\Gamma(1/2)=\sqrt\pi$ \cite[\S5.4(i)]{DLMF}, we recover \eqref{alternating:eq:known} after multiplication by $32$.

\subsubsection{The derivative of the weights}
All $M_j(0)$ are nonzero. Differentiating the finite product $A_n$ and dividing by $A_n(0)$ gives
\begin{equation}\label{alternating:eq:prodder}
\frac{A'_n(0)}{A_n(0)}=\sum_{j=0}^{n-1}\frac{M'_j(0)}{M_j(0)}.
\end{equation}
This is just the product rule; it does not use a logarithm of negative numbers. From the linear factors in \eqref{alternating:eq:Mexplicit},
\begin{equation}\label{alternating:eq:Mlogder}
\frac{M'_j(0)}{M_j(0)}=-\frac2{2j+1}+\frac4{4j+1}+\frac4{4j+3}+\frac2{j+1}.
\end{equation}
For $n\geq0$ the elementary identities
\begin{align*}
\sum_{j=0}^{n-1}\frac1{2j+1}&=H_{2n}-\tfrac12 H_n,\\
\sum_{j=0}^{n-1}\left(\frac1{4j+1}+\frac1{4j+3}\right)&=H_{4n}-\tfrac12 H_{2n}
\end{align*}
follow by separating the even and odd denominators. Inserting them into \eqref{alternating:eq:prodder}--\eqref{alternating:eq:Mlogder} gives
\begin{equation}\label{alternating:eq:H}
A'_n(0)=B_n(4H_{4n}-4H_{2n}+3H_n).
\end{equation}
The empty sums for $n=0$ give the same result.

\subsubsection{The derivative of the gamma quotient}
Let $\psi(z)=\Gamma'(z)/\Gamma(z)$. Using the chain and quotient rules,
\begin{equation*}
\frac{\alternatingG'(t)}{\alternatingG(t)}=-4\psi(1-2t)+\psi(\tfrac12-t)+3\psi(\tfrac12-3t).
\end{equation*}
The standard evaluations \cite[Eqs.~5.4.12--5.4.13]{DLMF}
\[
\psi(1)=-\gamma,\qquad \psi(\tfrac12)=-\gamma-2\log 2
\]
imply
\begin{equation}\label{alternating:eq:Gder}
\alternatingG'(0)=\frac1\pi[-4\psi(1)+4\psi(\tfrac12)]=-\frac{8\log 2}{\pi}.
\end{equation}
Finally, Theorem~\ref{alternating:thm:param} justifies termwise differentiation of \eqref{alternating:eq:param} at $t=0$. Substituting \eqref{alternating:eq:Rvalues}, \eqref{alternating:eq:H} and \eqref{alternating:eq:Gder} gives
\[
-\frac{8\log 2}{\pi}
=\sum_{n=0}^{\infty}\frac{B_n}{32D_n}
\bigl[P(n)(4H_{4n}-4H_{2n}+3H_n)-Q(n)\bigr].
\]
Multiplying by $32$ yields \eqref{alternating:eq:sun}, proving Theorem~\ref{alternating:thm:sun}.

\section{Dougall-type acceleration for formulas (4.31) through (4.33)}\label{sec:dougall}

\subsection{Introduction and statement of the identities}
For integers $m\geq 0$ and $r\geq 1$, let
\[
H_m^{(r)}=\sum_{j=1}^m\frac{1}{j^r},\qquad H_m=H_m^{(1)},\qquad H_0^{(r)}=0.
\]
Set, for $k\geq1$,
\begin{equation}\label{dougall:eq:BP}
 P(k)=74k^3-84k^2+29k-3,\qquad
 B_k=\frac{256^k}{k^3(3k-1)(3k-2)\binom{3k}{k}\binom{4k}{k}^2}.
\end{equation}
In Conjecture 4.31(i), dated 17 February 2025, Sun \cite{Sun} proposed the three identities below. All equation numbers from Sun refer to version 10 (6 February 2026), not to conjecture numbers in other versions.
\begin{theorem}\label{dougall:thm:main}
With the notation in \eqref{dougall:eq:BP},
\begin{align}
\sum_{k=1}^\infty B_k\bigl[P(k)(3H_{2k-1}-4H_{k-1})-57k^2+33k-5\bigr]
 &=24\pi^2\log2-84\zeta(3),\tag{S4.31}\label{dougall:sun31}\\
\sum_{k=1}^\infty B_k\bigl[P(k)(4H_{4k-1}-7H_{2k-1})+51k^2-15k-1\bigr]
 &=24\pi^2\log2-84\zeta(3),\tag{S4.32}\label{dougall:sun32}\\
\sum_{k=1}^\infty B_k\bigl[P(k)(4H_{4k-1}^{(2)}-H_{2k-1}^{(2)}-4H_{k-1}^{(2)})+4k-4\bigr]
 &=2\pi^4.\tag{S4.33}\label{dougall:sun33}
\end{align}
\end{theorem}
These identities were motivated by the evaluation
\begin{equation}\label{dougall:eq:base}
 \sum_{k=1}^\infty B_kP(k)=6\pi^2,
\end{equation}
which is Chu and Zhang \cite[Example 51, p.~500]{ChuZhang}, also reproduced by Chen and Chu \cite[Theorem 3.3]{ChenChu}. In the original normalization let
\[
 J_n=\left(\frac{27}{64}\right)^n
 \frac{(1)_n^3(\tfrac13)_n(\tfrac23)_n}{(\tfrac32)_n(\tfrac54)_n^2(\tfrac74)_n^2}.
\]
Their polynomial is $P(n+1)=74n^3+138n^2+83n+16$. The factorial definition of $B_k$ gives
\[
 \frac{B_{k+1}}{B_k}=
 \frac{24k^3(3k-2)(3k-1)}{(2k+1)(4k+1)^2(4k+3)^2}.
\]
At $k=n+1$ this equals $J_{n+1}/J_n$, by the elementary rising-factorial recurrence. Since $B_1=8/3$ and $J_0=1$, induction gives $B_{n+1}=(8/3)J_n$. Multiplying the original value $9\pi^2/4$ by $8/3$ gives precisely \eqref{dougall:eq:base}.
Their work also contains the triple-step acceleration \cite[Theorem 27, p.~500]{ChuZhang}, whose precise relation to our parameter identity is established below. Chen and Chu \cite[Theorem 2.3 and subsequent discussion]{ChenChu} develop its $q$-analogue, and Guillera \cite{Guillera} treats related accelerations using the Wilf--Zeilberger algorithm. We use a contiguous relation in this established framework, but derive the transformation and boundary limit directly so that no unproved acceleration formula is required. In particular, we recover \eqref{dougall:eq:base} without using it as an assumption.

\subsection{A contiguous relation and its three-step iteration}
For $j\ge1$ write $(u)_j=\prod_{r=0}^{j-1}(u+r)$, with $(u)_0=1$. The gamma quotient $(u)_j=\dougallG(u+j)/\dougallG(u)$ is used wherever defined, and its removable values elsewhere are given by the polynomial definition. Define
\begin{equation}\label{dougall:eq:omega}
 \Om(a;b,c,d,e)=\sum_{j=0}^\infty(a+2j)T_j,\qquad
 T_j=\frac{(b)_j(c)_j(d)_j(e)_j}{(1+a-b)_j(1+a-c)_j(1+a-d)_j(1+a-e)_j}.
\end{equation}
This is the well-poised definition used in Chu and Zhang's subsequent recurrences \cite[Lemma 2, p.~482]{ChuZhang}; the displayed definitions on their pp.~478 and 480 misprint the two lower parameters $1+a-c$ and $1+a-d$ with a minus sign before $a$. The plus signs in \eqref{dougall:eq:omega} agree with the recurrence proof and the well-poised condition. The series is symmetric in $b,c,d,e$. Put $s=1+2a-b-c-d-e$. Away from poles in the lower parameters, gamma-ratio asymptotics \cite[\S5.11(iii), Eq.~5.11.12]{DLMF} give $T_j=O(j^{-2\Rea s-2})$ and absolute convergence for $\Rea s>0$. These bounds hold locally uniformly on compact parameter sets avoiding the lower-parameter poles (using $1/\Gamma$ for terminating upper parameters). More explicitly, on such compact sets the shifted Stirling expansion gives $\Gamma(j+u)/\Gamma(j+v)=j^{u-v}(1+O(j^{-1}))$ uniformly for the bounded offsets $u,v$ (\cite[\S5.11]{DLMF}). The remaining factors $\Gamma(1+a-b)/\Gamma(b)$ and their analogues are bounded there, so on a compact set with $\Rea s\geq\sigma>0$ the summands are $O(j^{-1-2\sigma})$. This proves normal convergence in the neighborhood used below.
\begin{lemma}\label{dougall:lem:rec}
For parameters in this domain with $a-b-e\ne0$ and with the lower parameters of the shifted series avoiding nonpositive integers, the following identity holds. The proof may first be carried out at generic points where all intermediate quotients are defined; continuity then gives the identity at any remaining points in the stated domain.
\begin{equation}\label{dougall:eq:rec}
 \Om(a;b,c,d,e)=r(a;b,c,d,e)+m(a;b,c,d,e)\Om(a+1;b+1,c,d,e+1),
\end{equation}
where
\begin{equation}\label{dougall:eq:rm}
 r=\frac{(a-b)(a-e)}{a-b-e},\qquad
 m=\frac{be(1+a-c-d)}{(1+a-c)(1+a-d)(b+e-a)}.
\end{equation}
\end{lemma}
\begin{proof}
The shifted summand uses $T'_j$ in place of $T_j$, with
\[
 \frac{T'_j}{T_j}=\frac{(b+j)(e+j)(1+a-c)(1+a-d)}{be(1+a-c+j)(1+a-d+j)}.
\]
Define $g_j=(j+a-b)(j+a-e)/(a-b-e)$ and $G_j=g_jT_j$. The certificate is
\begin{equation}\label{dougall:eq:cert}
 (a+2j)T_j-m(a+1+2j)T'_j=G_j-G_{j+1}.
\end{equation}
For an explicit verification, divide by $T_j$ and cancel the two factors $j+1+a-b$ and $j+1+a-e$ in $g_{j+1}T_{j+1}/T_j$. Multiplying the resulting equality by $(a-b-e)(j+1+a-c)(j+1+a-d)$ reduces it to
\begin{align*}
 &(a-b-e)(a+2j)(j+1+a-c)(j+1+a-d)\\
 &\quad+(1+a-c-d)(a+1+2j)(j+b)(j+e)\\
 &=(j+a-b)(j+a-e)(j+1+a-c)(j+1+a-d)\\
 &\quad-(j+b)(j+c)(j+d)(j+e).
\end{align*}
This polynomial identity can also be checked without expansion: the right side equals
\begin{align*}
 &\bigl[(j+a-b)(j+a-e)-(j+b)(j+e)\bigr](j+1+a-c)(j+1+a-d)\\
 &\quad+(j+b)(j+e)\bigl[(j+1+a-c)(j+1+a-d)-(j+c)(j+d)\bigr],
\end{align*}
and the bracketed differences are $(a-b-e)(a+2j)$ and $(1+a-c-d)(a+1+2j)$, respectively. Finally $G_0=r$ and $G_j=O(j^{-2\Rea s})\to0$. Summation of \eqref{dougall:eq:cert} proves \eqref{dougall:eq:rec}. The shifted parameters preserve $s$, so both sums converge.
\end{proof}
For fixed initial parameters put
\begin{equation}\label{dougall:eq:shift}
 (a_n,b_n,c_n,d_n,e_n)=(a+3n,b+n,c+n,d+n,e+3n),\qquad \Om_n=\Om(a_n;b_n,c_n,d_n,e_n).
\end{equation}
At each $n$, abbreviate $(A,B,C,D,E)=(a_n,b_n,c_n,d_n,e_n)$ and let $(r_i,m_i)$ be \eqref{dougall:eq:rm} evaluated at the following three points:
\begin{align*}
 i=1:&\quad(A;B,C,D,E),\\
 i=2:&\quad(A+1;C,B+1,D,E+1),\\
 i=3:&\quad(A+2;D,B+1,C+1,E+2).
\end{align*}
By symmetry of $\Om$ and Lemma \ref{dougall:lem:rec},
\begin{equation}\label{dougall:eq:three}
 \Om_n=R_n+M_n\Om_{n+1},\qquad R_n=r_1+m_1r_2+m_1m_2r_3,\quad M_n=m_1m_2m_3.
\end{equation}
Introduce the coordinates $x=b+e-a$, $y=c+e-a$, $z=d+e-a$ and the weight
\begin{equation}\label{dougall:eq:K}
 K_n=\frac{\dougallG(B)\dougallG(C)\dougallG(D)\dougallG(E)}{\dougallG(1+A-B)\dougallG(1+A-C)\dougallG(1+A-D)\dougallG(1+A-E)}
 \prod_{u\in(x,y,z)}\frac{\dougallG(n+u+s)}{\dougallG(n+u)}.
\end{equation}
Products indexed by tuples throughout this section count every entry with multiplicity, even when some parameters coincide. Direct substitution gives
\begin{align}\label{dougall:eq:M}
 M_n={}&\frac{BCD\,E(E+1)(E+2)}{(1+A-B)_2(1+A-C)_2(1+A-D)_2} \notag\\
 &\times\frac{(n+x+s)(n+y+s)(n+z+s)}{(n+x)(n+y)(n+z)}
 =\frac{K_{n+1}}{K_n}.
\end{align}
Indeed $1+A-C-D=n+x+s$, and the two analogous expressions are $1+A-B-D=n+y+s$ and $1+A-B-C=n+z+s$. The second equality follows from $\Gamma(v+1)=v\Gamma(v)$: $B,C,D$ increase by one, $E$ by three, $1+A-B,1+A-C,1+A-D$ by two, and $1+A-E$ stays fixed. Hence
\begin{equation}\label{dougall:eq:finite}
 -\sum_{n=0}^{N-1}K_nR_n=K_N\Om_N-K_0\Om_0.
\end{equation}
This is a finite identity. Its limit requires a separate argument, because $K_N\Om_N$ does not tend to zero.

\subsection{Evaluation of the boundary term}
\begin{lemma}\label{dougall:lem:boundary}
For real parameters sufficiently close to $(a,b,c,d,e)=(3/2,1/2,1,1,1)$, with $x>0$,
\begin{equation}\label{dougall:eq:lim}
 \lim_{N\to\infty}K_N\Om_N=\dougallG(s).
\end{equation}
\end{lemma}
\begin{proof}
For a concrete sufficient neighborhood use the coordinates $a=b+e-x$, $y=c-b+x$, $z=d-b+x$ and $s=1+b+e-c-d-2x$. Take the real parameters in the box
\[
 0<x<1/100,\quad |b-1/2|<1/100,\quad
 |c-1|,\ |d-1|,\ |e-1|<1/100.
\]
Then $s>44/100$, $y,z>47/100$; $a,b,c,d,e$ and the four lower parameters $1+a-b,1+a-c,1+a-d,1+a-e$ are positive. All shifted lower parameters remain positive, and $n+x,n+y,n+z$ are positive for $n\ge0$, so the preceding finite recurrence is applicable. All gamma arguments in the following boundary calculation are positive. The same proof works for any sufficiently close real parameters satisfying these positivity requirements. Fix such parameters. Define
\[
 D_N=\prod_{u\in(x,y,z)}\frac{\dougallG(N+u+s)}{\dougallG(N+u)}.
\]
By cancellation of the gamma factors in the Pochhammer symbols,
\begin{align}\label{dougall:eq:summand}
 K_N\Om_N&=D_N\sum_{j=0}^{\infty}(a+3N+2j)U_N(j),\\
 U_N(j)&=\frac{\dougallG(j+3N+e)}{\dougallG(j+1+a-e)}\prod_{v\in(b,c,d)}\frac{\dougallG(j+N+v)}{\dougallG(j+2N+1+a-v)}.\notag
\end{align}
The shifted gamma-ratio expansion (\cite[\S5.11(iii), Eqs.~5.11.12--5.11.13]{DLMF}) yields, for each fixed $u=x,y,z$,
\[
 \frac{\Gamma(N+u+s)}{\Gamma(N+u)}=N^s(1+O(N^{-1})).
\]
Multiplying the three estimates gives $D_N=N^{3s}(1+O(N^{-1}))$, in particular $D_N/N^{3s}\to1$. To estimate $U_N$, factor it as $Q_N(j)V_N(j)$, where
\[
 Q_N(j)=\frac{\dougallG(j+N+1)^3\dougallG(j+3N+1)}{\dougallG(j+2N+1)^3\dougallG(j+1)},
 \qquad V_N(j)=U_N(j)/Q_N(j).
\]
Let $f(v)=\log\dougallG(v)$ for $v>0$ and $\Delta_N f(v)=f(v+N)-f(v)$. The logarithm of $Q_N(j)$ is $\Delta_N^3 f(j+1)$. The fundamental theorem of calculus gives $\Delta_N f(v)=\int_0^N f'(v+u)\,\mathrm du$. Iterating it yields the integral of $f^{(3)}$ over $[0,N]^3$, with the argument equal to the initial point plus the three integration variables; here $f$ is smooth on $(0,\infty)$ and $f^{(3)}=\psi''$. Hence
\begin{equation}\label{dougall:eq:diff}
 \log Q_N(j)=\int_0^N\!\int_0^N\!\int_0^N
 \psi''(j+1+u+v+w)\,\dougalldd u\,\dougalldd v\,\dougalldd w.
\end{equation}
Here $\psi=\Gamma'/\Gamma$. For any $\eta>0$, on $v\ge\eta$ the series for $\psi'$ in \cite[Eq.~5.15.1]{DLMF} is bounded termwise by $(\eta+m)^{-2}$, and its series of derivatives by $2(\eta+m)^{-3}$. Both majorant series converge, so the Weierstrass test and the theorem on termwise differentiation justify
\[
 \psi''(v)=-2\sum_{m=0}^\infty(v+m)^{-3}.
\]
Integral comparison for the decreasing function $(v+t)^{-3}$ yields
\[
 -v^{-2}-2v^{-3}\leq\psi''(v)\leq-v^{-2}.
\]
It follows that
\begin{equation}\label{dougall:eq:boundQ}
 0<Q_N(j)\leq\exp\left(-\frac{N^3}{(j+1+3N)^2}\right).
\end{equation}
In fact, since $j+1\le j+1+u+v+w\le j+1+3N$ throughout the cube, the same inequalities give the two-sided bound
\[
 -\frac{N^3}{(j+1)^2}-\frac{2N^3}{(j+1)^3}
 \le\log Q_N(j)\le-\frac{N^3}{(j+1+3N)^2}.
\]
Write $t_j=j/N^{3/2}$. On any compact interval $[\eta,B]\subset(0,\infty)$ containing $t_j$, the outer expressions are $-t_j^{-2}+O_\eta(N^{-1/2})$, by dividing their denominators by the corresponding powers of $N^{3/2}$. Consequently $\log Q_N(j)=-t_j^{-2}+O_\eta(N^{-1/2})$ uniformly there. In particular $Q_N(j)\to\exp(-1/t^2)$ whenever $t_j\to t>0$.

The remaining factor is a product of gamma ratios with fixed offsets. For $v\geq1$ and fixed offsets $\alpha,\beta$ with positive arguments, \cite[Eq.~5.11.12]{DLMF} implies
\[
 \frac{\dougallG(v+\alpha)}{\dougallG(v+\beta)}\leq C v^{\alpha-\beta},
 \qquad \frac{\dougallG(v+\alpha)}{\dougallG(v+\beta)}v^{\beta-\alpha}\to1.
\]
Explicitly, with products over all three entries $(b,c,d)$ (including repeated entries),
\begin{align*}
 V_N(j)={}&\frac{\Gamma(j+3N+e)}{\Gamma(j+3N+1)}
 \frac{\Gamma(j+1)}{\Gamma(j+1+a-e)}\\
 &\times\prod_{v\in(b,c,d)}\frac{\Gamma(j+N+v)}{\Gamma(j+N+1)}
 \prod_{v\in(b,c,d)}\frac{\Gamma(j+2N+1)}{\Gamma(j+2N+1+a-v)}.
\end{align*}
The upper bound in the gamma-ratio estimate follows from the asymptotic for large $v$ and continuity on the remaining compact interval of positive arguments. The four contributions to the exponent are $e-1$, $e-a$, $b+c+d-3$ and $b+c+d-3a$. Their sum is
\[
 (b+c+d+e-4)-(4a-b-c-d-e)=-2s-2.
\]
In fact the four upper offsets relative to $j+rN+1$ are $b-1,c-1,d-1,e-1$ and the four lower offsets are $a-b,a-c,a-d,a-e$. For $j\geq N\geq1$ all the arguments $j+rN+1$ with $r=0,1,2,3$ are comparable to $j$, whence
\begin{equation}\label{dougall:eq:V}
 |V_N(j)|\leq C j^{-2s-2},\qquad V_N(j)j^{2s+2}\to1\quad(j/N^{3/2}\to t>0).
\end{equation}
The convergence is uniform on the same compact $t$ intervals. The second assertion follows since $N/j\to0$ there. When $0\leq j<N$, the arguments are bounded below by a positive constant and above by $4N+O(1)$, so the gamma-ratio bound gives $|V_N(j)|\leq C(N+1)^L$ for some fixed $L\geq0$. By \eqref{dougall:eq:boundQ}, $Q_N(j)\leq \e^{-c_0N}$ in this range, for example $c_0=1/25$ when $N\geq1$. Consequently the total contribution of the $N$ terms with $0\le j<N$ to \eqref{dougall:eq:summand} is $O(N^{3s+L+2}\e^{-N/25})$, since $D_N=O(N^{3s})$ and $a+3N+2j=O(N)$. This tends to zero.

For $j\geq N$, use $j+1+3N\leq5j$ and \eqref{dougall:eq:V} to obtain
\begin{equation}\label{dougall:eq:dom}
 |D_N(a+3N+2j)U_N(j)|\leq C N^{3s}j^{-2s-1}\exp(-N^3/(25j^2)).
\end{equation}
Write $h=N^{-3/2}$ and $t_j=jh$. The right side of \eqref{dougall:eq:dom} is $Ch\,t_j^{-2s-1}\e^{-1/(25t_j^2)}$. After dividing the left side's summand by $h$, the limits above give
\[
 h^{-1}D_N(a+3N+2j)U_N(j)\longrightarrow 2t^{-2s-1}\e^{-1/t^2}
 \quad(t_j\to t>0).
\]
For completeness, $g(t)=t^{-2s-1}\e^{-1/(25t^2)}$ is integrable: the substitution $u=1/(25t^2)$ proves integrability near zero, and $\int_B^\infty g(t)\,\mathrm dt\le B^{-2s}/(2s)$ since $s>0$. Its logarithmic derivative is
\[
 \frac{g'(t)}{g(t)}=-\frac{2s+1}{t}+\frac{2}{25t^3},
\]
so it increases up to $t_*=(2/(25(2s+1)))^{1/2}$ and decreases thereafter. For $\varepsilon+h<t_*$ and $B-h>t_*$, comparison of each mesh rectangle with its adjacent integral gives
\[
 h\sum_{0<jh\le\varepsilon}g(jh)\le\int_0^{\varepsilon+h}g(t)\,\mathrm dt,
 \qquad h\sum_{jh\ge B}g(jh)\le\int_{B-h}^\infty g(t)\,\mathrm dt.
\]
Thus the limsup as $h\to0$ of the two tail contributions in \eqref{dougall:eq:dom} tends to zero as $\varepsilon\downarrow0$ and $B\to\infty$. The terms with $j<N$ have already been shown to vanish in total. On $[\varepsilon,B]$, uniform convergence of the rescaled summands and the ordinary Riemann-sum theorem give the integral of the limiting function. Combining the compact interval and both tails proves
\[
 \lim_{N\to\infty}K_N\Om_N=2\int_0^\infty t^{-2s-1}\e^{-1/t^2}\,\dougalldd t
 =\int_0^\infty u^{s-1}\e^{-u}\,\dougalldd u=\dougallG(s),
\]
where $u=1/t^2$ and the last equality is Euler's integral \cite[Eq.~5.2.1]{DLMF}.
\end{proof}

\subsection{Regularization and the parameter identity}\label{dougall:local:regularization}
Use $(x,b,c,d,e)$ as independent coordinates, with $a=b+e-x$ and $y=c-b+x$, $z=d-b+x$. Let the base point in these coordinates be
\[
 p_0=(0,1/2,1,1,1).
\]
Since $K_0$ vanishes at $x=0$, while $r_1$ and $m_1$ have a pole there, we regularize before taking derivatives. Define
\begin{equation}\label{dougall:eq:WL}
 W_n=\frac{K_n}{n+x},\qquad L_n=-(n+x)R_n.
\end{equation}
The explicit regular formula is
\begin{align}\label{dougall:eq:W}
 W_n={}&\frac{\dougallG(B)\dougallG(C)\dougallG(D)\dougallG(E)}{\dougallG(1+A-B)\dougallG(1+A-C)\dougallG(1+A-D)\dougallG(1+A-E)}\notag\\
 &\times\frac{\dougallG(n+x+s)\dougallG(n+y+s)\dougallG(n+z+s)}{\dougallG(n+x+1)\dougallG(n+y)\dougallG(n+z)}.
\end{align}
For $L_n$ use the three rational terms
\begin{align}\label{dougall:eq:Lexplicit}
 L_n={}&(A-B)(A-E)\notag\\
 &+\frac{BE(1+A-C-D)(A+1-C)(A-E)}{(1+A-C)(1+A-D)(n+y)}\notag\\
 &+\frac{BCE(E+1)(1+A-C-D)(1+A-B-D)(A+2-D)(A-E)}{(1+A-C)(1+A-D)(1+A-B)(2+A-D)(n+y)(n+z)}.
\end{align}
To verify the signs and factors, substitute the three pairs in \eqref{dougall:eq:three} into $-(n+x)(r_1+m_1r_2+m_1m_2r_3)$, using $B+E-A=n+x$, $C+E-A=n+y$, $D+E-A=n+z$. Take the explicit complex polydisc
\[
 \mathcal P=\{(x,b,c,d,e): |x|,\ |b-1/2|,\ |c-1|,\ |d-1|,\ |e-1|<1/100\}.
\]
Here $\Rea s>44/100$, $\Rea y,\Rea z>47/100$ and $\Rea a>147/100$. In particular the real parts of $1+a-v$ for $v=b,c,d,e$ exceed $146/100$, those of $n+x+s,n+y+s,n+z+s$ exceed $n+43/100$, and those of $n+x+1,n+y,n+z$ exceed $n+47/100$. The other gamma arguments in \eqref{dougall:eq:W} are positive in real part as well. In \eqref{dougall:eq:Lexplicit}, the linear denominator factors are among $1+A-B,1+A-C,1+A-D,2+A-D,n+y,n+z$ and all have positive real part. Thus both regularized expressions are holomorphic for every $n\ge0$ on $\mathcal P$, including $x=0$.
\begin{theorem}\label{dougall:thm:param}
On the complex polydisc $\mathcal P$ just specified,
\begin{equation}\label{dougall:eq:master}
 \boxed{\displaystyle\sum_{n=0}^\infty W_n L_n=\dougallG(s)-xW_0\Om(a;b,c,d,e).}
\end{equation}
The series on the left converges normally (absolutely and uniformly on compact subsets), and all parameter derivatives may be taken termwise.
\end{theorem}
\noindent\textit{Relation to earlier transformations.} The contiguous relation \eqref{dougall:eq:rec} is Chu and Zhang \cite[Lemma 2, p.~482]{ChuZhang} with $b$ and $c$ interchanged. Their Lemma 25 (p.~498) composes the shifts in the order $c,b,d$, whereas \eqref{dougall:eq:three} uses $b,c,d$. The two orders have the same net shift. For an explicit comparison, let $\nu_n$ denote the weight in their Lemma 25 (with the stated definition immediately following that lemma):
\begin{align*}
 \nu_n={}&\frac{(a-c+2n)(a-e)}{a-c-e-n}\\
 &-\frac{(c+n)(e+3n)(a-e)(1+a-b-d+n)}
 {(1+a-d+2n)(a-b-e-n)(a-c-e-n)}\\
 &+\frac{(b+n)(c+n)(e+3n)(1+e+3n)(a-e)}
 {(1+a-b+2n)(1+a-c+2n)(1+a-d+2n)}\\
 &\qquad\times\frac{(1+a-b-d+n)(1+a-c-d+n)}
 {(a-b-e-n)(a-c-e-n)(a-d-e-n)}.
\end{align*}
Substituting $b\leftrightarrow c$ gives precisely the three contributions $r_1,m_1r_2,m_1m_2r_3$ from \eqref{dougall:eq:rm} and \eqref{dougall:eq:three}. Moreover, the difference between $\nu_n$ and its $b,c$-interchanged form vanishes by bringing the three rational terms over a common denominator and expanding. Thus $\nu_n=R_n$ on the common generic domain. The product in their Proposition 26 (p.~499) and Theorem 27 (p.~500) is
\begin{align*}
 H_n={}&\frac{(e)_{3n}}{(1+a-b)_{2n}(1+a-c)_{2n}(1+a-d)_{2n}}\\
 &\times\frac{(b)_n(c)_n(d)_n(x+s)_n(y+s)_n(z+s)_n}
 {(x)_n(y)_n(z)_n}.
\end{align*}
Indeed $x+s=1+a-c-d$, $y+s=1+a-b-d$, $z+s=1+a-b-c$. Since $H_0=1$ and $H_{n+1}/H_n=M_n$ by the rising-factorial recurrence and \eqref{dougall:eq:M}, it follows that $H_n=K_n/K_0$. Their finite transformation is therefore exactly \eqref{dougall:eq:finite} after multiplication by $-K_0$ and rearrangement. The gamma quotient subtracted in their Theorem 27 is
\begin{align*}
 G_*={}&\frac{\Gamma(1+a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)}
 {\Gamma(b)\Gamma(c)\Gamma(d)\Gamma(e)}\\
 &\times\frac{\Gamma(x)\Gamma(y)\Gamma(z)\Gamma(s)}
 {\Gamma(x+s)\Gamma(y+s)\Gamma(z+s)}
 =\frac{\Gamma(s)}{K_0},
\end{align*}
by \eqref{dougall:eq:K} at $n=0$. Consequently their infinite transformation reads $\Om_0-G_*=\sum_{n\geq0}H_n\nu_n$. Multiplication by $-K_0$ gives \eqref{dougall:eq:master} term by term, since $W_nL_n=-K_nR_n$ and $K_0=xW_0$. This comparison holds at generic points where all denominators and gamma factors are defined and $\Rea s>0$. It is not a direct substitution into the singular expressions at $x=0$. The separate boundary argument above and the holomorphic extension below supply the required regularization at that point. No novelty is claimed for the underlying classical transformation. Chen and Chu \cite[Proposition 2.2, Theorem 2.3]{ChenChu} also identify it as the classical limit of their $q$-analogue.
\begin{proof}
For real parameters as in Lemma \ref{dougall:lem:boundary}, \eqref{dougall:eq:finite} and \eqref{dougall:eq:lim} prove \eqref{dougall:eq:master}. In the complex polydisc, the gamma recurrence and \eqref{dougall:eq:M} imply, for $n\geq1$,
\[
 \frac{W_{n+1}}{W_n}=\frac{n+x}{n+1+x}M_n\longrightarrow\frac{27}{64},
\]
uniformly on compact subsets. To see the constant, the leading term of the numerator in the first factor of \eqref{dougall:eq:M} is $27n^6$ and that of the denominator is $64n^6$; the second factor tends to one. Thus $|W_n|\leq C\rho^n$ on each compact subset, for any fixed $27/64<\rho<1$ and sufficiently enlarged $C$. Formula \eqref{dougall:eq:Lexplicit} gives $L_n=O(n+1)$ there: $A-E=a-e$ is fixed, all other linear factors grow at most linearly, and denominators growing with $n$ are bounded away from zero after division by $n+1$. The Weierstrass test yields normal convergence and holomorphy. The right side is holomorphic because $\Rea s>0$ and \eqref{dougall:eq:omega} converges locally uniformly. Equality on an open real box with $x>0$ extends throughout the polydisc by the one-variable identity theorem applied successively in the five coordinates. Cauchy's integral formula on smaller polydiscs then justifies each derivative of the sum. This proves the theorem, including the specialization $x=0$.
\end{proof}
\begin{remark}
The limit proof was required only for a real open set. This avoids any assumption about a complex branch of $\log\Gamma$ at the boundary. All logarithmic derivatives below involve positive real gamma arguments at the base point, or their local holomorphic extensions.
\end{remark}

\subsection{The base specialization and its binomial form}
At $p_0$ we have $a=3/2$, $s=1/2$, $y=z=1/2$, and the shifted parameters are
\[
 A=3n+3/2,\quad B=n+1/2,\quad C=D=n+1,\quad E=3n+1.
\]
Cancellation in \eqref{dougall:eq:W} gives
\begin{equation}\label{dougall:eq:Wbase}
 W_n^0=\frac{\dougallG(n+1)^3\dougallG(3n+1)}{\dougallG(2n+2)\dougallG(2n+3/2)^2\dougallG(3/2)}.
\end{equation}
In particular $W_0^0=8/\pi^{3/2}$. The three terms of \eqref{dougall:eq:Lexplicit} at this point are
\begin{equation}\label{dougall:eq:Tbase}
 U_1=\frac{2n+1}{2},\qquad U_2=\frac{(2n+1)(3n+1)}{2(4n+3)},\qquad U_3=\frac{(3n+1)(3n+2)(n+1)}{(4n+3)^2}.
\end{equation}
Writing $p_n=P(n+1)=74n^3+138n^2+83n+16$, their sum is
\begin{equation}\label{dougall:eq:Lbase}
 L_n^0=\frac{p_n}{2(4n+3)^2}.
\end{equation}
Indeed $2(4n+3)^2(U_1+U_2+U_3)=(2n+1)(4n+3)^2+(2n+1)(3n+1)(4n+3)+2(3n+1)(3n+2)(n+1)$, which expands to $p_n$.

For $k=n+1$ the factorial expression of $B_k$ is
\[
 B_k=\frac{256^k\,3k\,((k-1)!)^3(2k)!(3k-3)!}{((4k)!)^2}.
\]
This follows directly from the binomial definitions:
\[\binom{3k}{k}\binom{4k}{k}^2=\frac{((4k)!)^2}{(k!)^3(2k)!(3k)!}.\]
The duplication formula \cite[Eq.~5.5.5]{DLMF} gives $(4k)!=2^{4k}\Gamma(2k+1/2)\Gamma(2k+1)/\sqrt\pi$, so
\[
 B_k=\frac{3k\pi\,\dougallG(k)^3\dougallG(3k-2)}{\dougallG(2k+1)\dougallG(2k+1/2)^2}.
\]
Using $\Gamma(2k+1)=2k\Gamma(2k)$ and $\Gamma(2k+1/2)=(2k-1/2)\Gamma(2k-1/2)$ now gives
\begin{equation}\label{dougall:eq:binom}
 B_{n+1}=\frac{6\pi^{3/2}W_n^0}{2(4n+3)^2}.
\end{equation}
At $x=0$ the right side of \eqref{dougall:eq:master} equals $\sqrt\pi$. Therefore multiplying by $6\pi^{3/2}$ and using \eqref{dougall:eq:Lbase}--\eqref{dougall:eq:binom} proves \eqref{dougall:eq:base}. This recovers the evaluation underlying Sun's Remark 4.32.

\subsection{A necessary auxiliary evaluation}
\begin{lemma}\label{dougall:lem:zeta}
\begin{equation}\label{dougall:eq:zeta}
 \Om(3/2;1/2,1,1,1)=\frac74\zeta(3).
\end{equation}
\end{lemma}
\begin{proof}
The Rogers--Dougall summation \cite[Eq.~16.4.9]{DLMF}, in the notation of \eqref{dougall:eq:omega} when $e=a$, states
\[
 \Om(a;b,c,d,a)=a\frac{\dougallG(1+a-b)\dougallG(1+a-c)\dougallG(1+a-d)\dougallG(1+a-b-c-d)}{\dougallG(1+a)\dougallG(1+a-b-c)\dougallG(1+a-b-d)\dougallG(1+a-c-d)}.
\]
This follows by writing $(a+2j)=a(1+a/2)_j/(a/2)_j$ and noting that $(1+a-e)_j=j!$. It applies for $\Rea(1+a-b-c-d)>0$ with no denominator poles. In particular, set $a=e=-1/2$ and $b=c=d=t$, with $|t|<1/12$. The convergence condition is $\Rea(1/2-3t)>1/4$. The four lower hypergeometric parameters are $-1/4$ and three copies of $1/2-t$; none is a nonpositive integer. The gamma arguments $1/2$, $1/2-t$, $1/2-2t$, $1/2-3t$ have positive real part. Thus the summation applies, also at $t=0$ by the polynomial definition of the rising factorial (or by continuity). Then
\begin{equation}\label{dougall:eq:dougall}
 \Om(-1/2;t,t,t,-1/2)=-\frac12\frac{\dougallG(1/2-t)^3\dougallG(1/2-3t)}{\dougallG(1/2)\dougallG(1/2-2t)^3}.
\end{equation}
The log of the gamma quotient is $3f(-t)+f(-3t)-f(0)-3f(-2t)$, where $f(u)=\log\Gamma(1/2+u)$ is the analytic branch real at $u=0$. Its constant, linear and quadratic terms vanish, and its cubic coefficient is $(-3-27+24)\psi''(1/2)/6=-\psi''(1/2)$. The series for $\psi''$ gives $\psi''(1/2)=-16\sum_{m\geq0}(2m+1)^{-3}=-14\zeta(3)$. Thus the quotient equals $1+14\zeta(3)t^3+O(t^4)$.

On the other hand, removing $j=0$ from \eqref{dougall:eq:omega} and using $(v)_{j+1}=v(v+1)_j$ gives
\begin{equation}\label{dougall:eq:shiftzeta}
 \Om(-1/2;t,t,t,-1/2)+\frac12
 =-\frac{t^3}{2(1/2-t)^3}\Om(3/2;1+t,1+t,1+t,1/2).
\end{equation}
The shifted function is holomorphic near zero, since its convergence parameter is $1/2-3t$. Equating coefficients of $t^3$ in \eqref{dougall:eq:dougall} and \eqref{dougall:eq:shiftzeta} yields $-7\zeta(3)=-4\Om(3/2;1,1,1,1/2)$, proving \eqref{dougall:eq:zeta} by symmetry.
\end{proof}

\subsection{Two first-order specializations: identities (4.31) and (4.32)}
We work with the independent coordinates $(x,b,c,d,e)$ from Section~\ref{dougall:local:regularization}. In all derivatives below $t=0$ is the base point; let $W_n^{[i]}(t)$ and $L_n^{[i]}(t)$ denote the restrictions to the paths
\begin{align}
 \mathcal P_1(t)&=(t,1/2,1-2t,1,1),\label{dougall:eq:path1}\\
 \mathcal P_2(t)&=(t,1/2,1,1,1).\label{dougall:eq:path2}
\end{align}
The corresponding values of $(a,s,y,z)$ are
\begin{align*}
 \mathcal P_1:&\quad (3/2-t,1/2,1/2-t,1/2+t),\\
 \mathcal P_2:&\quad (3/2-t,1/2-2t,1/2+t,1/2+t).
\end{align*}
In each case the normal convergence from Theorem \ref{dougall:thm:param} allows differentiation of \eqref{dougall:eq:master} at zero.

\subsubsection{The gamma factors}
For transparency, direct cancellation in \eqref{dougall:eq:W} gives
\begin{align}
 W_n^{[1]}(t)&=\frac{\dougallG(n+1/2)\dougallG(n+1-2t)\dougallG(n+1)\dougallG(3n+1)\dougallG(n+1-t)}{\dougallG(2n+2-t)\dougallG(2n+3/2+t)\dougallG(2n+3/2-t)\dougallG(3/2-t)\dougallG(n+1/2-t)},\label{dougall:eq:W1}\\
 W_n^{[2]}(t)&=\frac{\dougallG(n+1/2)\dougallG(n+1)^2\dougallG(3n+1)\dougallG(n+1/2-t)\dougallG(n+1-t)^2}{\dougallG(2n+2-t)\dougallG(2n+3/2-t)^2\dougallG(3/2-t)\dougallG(n+1+t)\dougallG(n+1/2+t)^2}.\label{dougall:eq:W2}
\end{align}
Taking logarithmic derivatives, using $(\dougalldd/\dougalldd t)\log\Gamma(u+vt)=v\psi(u+vt)$, yields
\begin{align*}
 D_1(n):=\frac{(W_n^{[1]})'(0)}{W_n^0}
 &=\psi(n+1/2)-3\psi(n+1)+\psi(2n+2)+\psi(3/2),\\
 D_2(n):=\frac{(W_n^{[2]})'(0)}{W_n^0}
 &=-3\psi(n+1/2)-3\psi(n+1)+\psi(2n+2)\\
 &\qquad+2\psi(2n+3/2)+\psi(3/2).
\end{align*}
The digamma special values $\psi(1)=-\gamma$ and $\psi(1/2)=-\gamma-2\log2$ (\cite[Eqs.~5.4.12--5.4.13]{DLMF}), together with the digamma recurrence $\psi(z+1)=\psi(z)+1/z$ (\cite[Eq.~5.5.2]{DLMF}), give, for $m\geq0$,
\begin{equation}\label{dougall:eq:dig}
 \psi(m+1)=H_m-\gamma,\qquad
 \psi(m+1/2)=2H_{2m}-H_m-\gamma-2\log2.
\end{equation}
The second formula follows by summing $1/(j+1/2)$ and separating even and odd denominators. In particular $\psi(3/2)=2-\gamma-2\log2$. Substituting into $D_1$ first gives
\[
 D_1(n)=2H_{2n}+H_{2n+1}-4H_n+2-4\log2.
\]
Similarly,
\[
 D_2(n)=4H_{4n+2}-H_{2n+1}-6H_{2n}+2+2\gamma.
\]
Put $k=n+1$ and set
\[
 h_1(k)=3H_{2k-1}-4H_{k-1},\qquad h_2(k)=4H_{4k-1}-7H_{2k-1}.
\]
Using $H_m=H_{m-1}+1/m$ then gives exactly
\begin{align}
 D_1(n)&=h_1(k)-4\log2+d_1(n),& d_1(n)&=2-\frac2{2n+1},\label{dougall:eq:D1}\\
 D_2(n)&=h_2(k)+2\gamma+d_2(n),& d_2(n)&=2+\frac6{2n+1}-\frac4{4n+3}.\label{dougall:eq:D2}
\end{align}

\subsubsection{The rational factors and the correction polynomials}
The following calculation supplies the algebraic part of the proof rather than relying on an unspecified computer simplification. Write the three terms of \eqref{dougall:eq:Lexplicit} along path $i$ as $U_1^{[i]}(t),U_2^{[i]}(t),U_3^{[i]}(t)$. Their base values are $U_1,U_2,U_3$ from \eqref{dougall:eq:Tbase}. For both paths the first term is
\[
 U_1^{[i]}(t)=\frac{(1-2t)(2n+1-t)}2.
\]
The other terms obtained by substitution in \eqref{dougall:eq:Lexplicit} are
\begin{align*}
 U_2^{[1]}(t)&=\frac{(2n+1)(3n+1)(1-2t)(2n+1+2t)}{2(4n+3-2t)(2n+1-2t)},\\
 U_3^{[1]}(t)&=\frac{2(2n+1)(3n+1)(3n+2)(1-2t)(n+1-t)(n+1-2t)}{(4n+3-2t)(2n+2-t)(2n+1-2t)(4n+3+2t)},\\
 U_2^{[2]}(t)&=\frac{(2n+1)(3n+1)(1-2t)(2n+1-2t)}{2(4n+3-2t)(2n+1+2t)},\\
 U_3^{[2]}(t)&=\frac{2(n+1)(2n+1)(3n+1)(3n+2)(1-2t)(2n+1-2t)(n+1-t)}{(4n+3-2t)^2(2n+2-t)(2n+1+2t)^2}.
\end{align*}
For a product or quotient of linear factors the logarithmic derivative is the signed sum of the slopes divided by the factors' values. Thus, writing $\ell_{ij}=(U_j^{[i]})'(0)/U_j$, we get
\begin{align*}
 \ell_{11}=\ell_{21}&=-2-\frac1{2n+1},\\
 \ell_{12}&=-2+\frac2{4n+3}+\frac4{2n+1},\\
 \ell_{13}&=-2+\frac2{2n+1}-\frac5{2(n+1)},\\
 \ell_{22}&=-2+\frac2{4n+3}-\frac4{2n+1},\\
 \ell_{23}&=-2+\frac4{4n+3}-\frac6{2n+1}-\frac1{2(n+1)}.
\end{align*}
Because $(L_n^{[i]})'(0)=\sum_j U_j\ell_{ij}$ and $p_n=2(4n+3)^2\sum_j U_j$, the correction after incorporating the rational part of \eqref{dougall:eq:D1} or \eqref{dougall:eq:D2} is
\begin{equation}\label{dougall:eq:Qi}
 q_i(n)=2(4n+3)^2\sum_{j=1}^3 U_j(\ell_{ij}+d_i(n)).
\end{equation}
For $i=1$, the three brackets are $-3/(2n+1)$, $2/(4n+3)+2/(2n+1)$ and $-5/(2(n+1))$. Multiplication by the three weights from \eqref{dougall:eq:Tbase} gives
\begin{align*}
 q_1(n)&=-3(4n+3)^2+2(2n+1)(3n+1)+2(3n+1)(4n+3)\\
 &\qquad-5(3n+1)(3n+2)=-57n^2-81n-29.
\end{align*}
For $i=2$, the brackets are $5/(2n+1)-4/(4n+3)$, $2/(2n+1)-2/(4n+3)$ and $-1/(2(n+1))$, respectively. Consequently
\begin{align*}
 q_2(n)&=5(4n+3)^2-4(2n+1)(4n+3)+2(3n+1)(4n+3)\\
 &\qquad-2(2n+1)(3n+1)-(3n+1)(3n+2)=51n^2+87n+35.
\end{align*}
With $k=n+1$, these simplify to
\begin{equation}\label{dougall:eq:Q}
 Q_1(k)=-57k^2+33k-5,\qquad Q_2(k)=51k^2-15k-1.
\end{equation}
Now use \eqref{dougall:eq:binom} and the product rule to obtain
\begin{align}
 6\pi^{3/2}(W_n^{[1]}L_n^{[1]})'(0)&=B_k[P(k)(h_1(k)-4\log2)+Q_1(k)],\label{dougall:eq:left1}\\
 6\pi^{3/2}(W_n^{[2]}L_n^{[2]})'(0)&=B_k[P(k)(h_2(k)+2\gamma)+Q_2(k)].\label{dougall:eq:left2}
\end{align}
This establishes every harmonic factor and polynomial coefficient in the first two conjectural series.

\subsubsection{The derivatives of the right-hand side}
In both paths $x=t$, hence differentiation of $xW_0\Om_0$ only requires its regular factor's base value. Equations \eqref{dougall:eq:Wbase} and \eqref{dougall:eq:zeta} give
\begin{equation}\label{dougall:eq:zeta84}
 6\pi^{3/2}\left.\frac{\dougalldd}{\dougalldd t}(xW_0\Om_0)\right|_{t=0}
 =6\pi^{3/2}\frac8{\pi^{3/2}}\frac74\zeta(3)=84\zeta(3).
\end{equation}
Along $\mathcal P_1$, $s=1/2$ is constant. Thus the normalized derivative of $\Gamma(s)$ is zero. Differentiate \eqref{dougall:eq:master}, apply \eqref{dougall:eq:left1} and \eqref{dougall:eq:zeta84}, and rearrange using \eqref{dougall:eq:base}:
\begin{align*}
 \sum_{k=1}^\infty B_k[P(k)h_1(k)+Q_1(k)]
 &=4\log2\sum_{k=1}^\infty B_kP(k)-84\zeta(3)\\
 &=24\pi^2\log2-84\zeta(3).
\end{align*}
This proves \eqref{dougall:sun31}.

Along $\mathcal P_2$, $s=1/2-2t$. The normalized derivative of $\Gamma(s)$ at zero is
\[
 -12\pi^{3/2}\Gamma(1/2)\psi(1/2)=12\pi^2(\gamma+2\log2).
\]
Differentiating \eqref{dougall:eq:master} and using \eqref{dougall:eq:left2} and \eqref{dougall:eq:zeta84} gives
\begin{align*}
 \sum_{k=1}^\infty B_k[P(k)h_2(k)+Q_2(k)]
 &=12\pi^2(\gamma+2\log2)-84\zeta(3)-2\gamma\sum_{k=1}^\infty B_kP(k)\\
 &=24\pi^2\log2-84\zeta(3),
\end{align*}
where the Euler constants cancel by \eqref{dougall:eq:base}. This proves \eqref{dougall:sun32}.

\subsection{A secant-valued specialization: identity (4.33)}
For the third identity take
\begin{equation}\label{dougall:eq:path3}
 \mathcal P_3(t)=(0,1/2+t,1+2t,1,1).
\end{equation}
Then $a=3/2+t$, $s=1/2-t$, $y=1/2+t$, $z=1/2-t$. Since $x=0$ identically, Theorem \ref{dougall:thm:param} gives $\sum_n W_n^{[3]}(t)L_n^{[3]}(t)=\Gamma(1/2-t)$. Introduce the normalized quantities
\begin{equation}\label{dougall:eq:tilde}
 \widetilde W_n(t)=\frac{\Gamma(3/2+t)}{\Gamma(3/2)}W_n^{[3]}(t),\qquad
 \widetilde L_n(t)=\frac{L_n^{[3]}(t)}{1+2t}.
\end{equation}
The product of the two normalization factors is $\Gamma(1/2+t)/\Gamma(1/2)$, by the gamma recurrence.

Direct substitution in \eqref{dougall:eq:W} gives
\begin{equation}\label{dougall:eq:W3}
 \widetilde W_n(t)=\frac{\Gamma(n+1+2t)\Gamma(n+1-2t)\Gamma(n+1)\Gamma(3n+1)}{\Gamma(2n+2)\Gamma(2n+3/2-t)\Gamma(2n+3/2+t)\Gamma(3/2)}.
\end{equation}
Combining the normalization factors with the right-hand side of the regularized identity gives exactly
\begin{equation}\label{dougall:eq:sec}
 \sum_{n=0}^\infty\widetilde W_n(t)\widetilde L_n(t)
 =\frac{\Gamma(1/2-t)\Gamma(1/2+t)}{\Gamma(1/2)}
 =\frac{\sqrt\pi}{\cos(\pi t)}.
\end{equation}
The last equality is Euler's reflection formula \cite[Eq.~5.5.3]{DLMF}. The identity holds for all sufficiently small complex $t$.

The rational factors along \eqref{dougall:eq:path3}, after division by $1+2t$, are
\[
 \frac{2n+1}{2},\qquad \frac{(3n+1)(2n+1-2t)}{2(4n+3+2t)},\qquad
 \frac{(3n+1)(3n+2)(n+1+2t)}{(4n+3-2t)(4n+3+2t)}.
\]
Putting them over a common denominator and collecting powers of $t$ gives
\begin{equation}\label{dougall:eq:L3}
 \widetilde L_n(t)=\frac{p_n+4nt^2}{2((4n+3)^2-4t^2)}.
\end{equation}
For example the numerator before collection, with $q=4n+3$, is
\[
 (2n+1)(q^2-4t^2)+(3n+1)(2n+1-2t)(q-2t)+2(3n+1)(3n+2)(n+1+2t).
\]
Its linear coefficient is zero, its quadratic coefficient is $-4(2n+1)+4(3n+1)=4n$, and its constant coefficient is $p_n$.

Both \eqref{dougall:eq:W3} and \eqref{dougall:eq:L3} are even in $t$, and their values at zero are $W_n^0$ and $L_n^0$. Write $[t^2]$ for the coefficient of $t^2$ in a holomorphic Taylor expansion. The expansion of \eqref{dougall:eq:W3} yields
\begin{equation}\label{dougall:eq:w2}
 \frac{[t^2]\widetilde W_n(t)}{W_n^0}=4\psi'(n+1)-\psi'(2n+3/2).
\end{equation}
Indeed $\log\Gamma(u+vt)+\log\Gamma(u-vt)=2\log\Gamma(u)+v^2\psi'(u)t^2+O(t^4)$ for $u>0$, using the branch real at zero. The first pair in \eqref{dougall:eq:W3} has $v=2$, the denominator pair has $v=1$, and the linear coefficient vanishes, so the coefficient for the gamma quotient equals the logarithmic coefficient.

From \cite[Eq.~5.15.1]{DLMF}, separating the odd and even terms gives
\begin{align*}
 \psi'(m+1)&=\frac{\pi^2}{6}-H_m^{(2)},\\
 \psi'(m+1/2)&=\frac{\pi^2}{2}-4H_{2m}^{(2)}+H_m^{(2)}.
\end{align*}
Here the classical value $\zeta(2)=\pi^2/6$ is recorded in \cite[Eq.~25.6.1]{DLMF}. Setting $m=n$ in the first line and $m=2n+1$ in the second gives
\begin{align}
 4\psi'(n+1)-\psi'(2n+3/2)
 &=\frac{\pi^2}{6}+4H_{4n+2}^{(2)}-H_{2n+1}^{(2)}-4H_n^{(2)}\notag\\
 &=\frac{\pi^2}{6}+h_3(k)-\frac4{(4n+3)^2},\label{dougall:eq:trig}
\end{align}
where $k=n+1$ and $h_3(k)=4H_{4k-1}^{(2)}-H_{2k-1}^{(2)}-4H_{k-1}^{(2)}$.
On the other hand, expanding \eqref{dougall:eq:L3} as a geometric series at zero gives, directly,
\begin{equation}\label{dougall:eq:l2}
 2(4n+3)^2[t^2]\widetilde L_n(t)=4n+\frac{4p_n}{(4n+3)^2}.
\end{equation}
Thus the rational correction $-4p_n/(4n+3)^2$ from \eqref{dougall:eq:trig} cancels the last term of \eqref{dougall:eq:l2}, leaving exactly $4n=4k-4$. Since the first derivatives vanish, the coefficient of the product is the sum of the two second-order contributions. Equations \eqref{dougall:eq:binom}, \eqref{dougall:eq:w2}--\eqref{dougall:eq:l2} yield
\[
 6\pi^{3/2}[t^2](\widetilde W_n(t)\widetilde L_n(t))
 =B_k\left[P(k)\left(\frac{\pi^2}{6}+h_3(k)\right)+4k-4\right].
\]
The normal convergence in Theorem \ref{dougall:thm:param} permits extraction of coefficients in \eqref{dougall:eq:sec}; the scalar normalization factors are holomorphic near zero. Using $\sec(\pi t)=1+\pi^2t^2/2+O(t^4)$ and multiplying the resulting identity by $6\pi^{3/2}$ gives
\begin{align*}
 \sum_{k=1}^\infty B_k[P(k)h_3(k)+4k-4]
 &=3\pi^4-\frac{\pi^2}{6}\sum_{k=1}^\infty B_kP(k)\\
 &=3\pi^4-\pi^4=2\pi^4.
\end{align*}
This proves \eqref{dougall:sun33} and completes the proof of Theorem \ref{dougall:thm:main}.

\section{A Dirichlet beta generating identity for (4.34) and (4.35)}\label{sec:beta}

\subsection{Introduction and statement of the problem}
For integers $n\geq 0$ and $r\geq 1$, let
\[
H_n^{(r)}=\sum_{j=1}^n j^{-r},\qquad H_0^{(r)}=0.
\]
The Dirichlet beta function is $\beta(s)=\sum_{j=0}^{\infty}(-1)^j/(2j+1)^s$ for $\Re s>1$; its value at $s=2$ is Catalan's constant $G$. Set, for $k\geq1$,
\begin{align}
P(k)&=77k^3-86k^2+29k-3,\label{beta:P}\\
B_k&=\frac{(-32)^k}{k^3(3k-1)(3k-2)\binom{3k}{k}\binom{4k}{k}^2},\label{beta:B}\\
D_k&=4H_{4k-1}^{(2)}-H_{2k-1}^{(2)}-4H_{k-1}^{(2)}.\label{beta:D}
\end{align}
Sun's Conjecture 4.33(i), dated 28 February 2025 in version 10 of \cite{Sun}, states that
\begin{align}
\sum_{k=1}^{\infty}B_kP(k)&=-6G,\tag{S34}\label{beta:S34}\\
\sum_{k=1}^{\infty}\frac{B_k}{-32}\bigl(P(k)D_k-8k+4\bigr)&=\frac34\beta(4).\tag{S35}\label{beta:S35}
\end{align}
Here labels (S34) and (S35) refer to equations (4.34) and (4.35) of \cite{Sun}, not to the conjecture numbering. The congruences in Conjecture 4.33(ii) are outside the scope of this note.

The main external input is Chu's three-parameter transformation \cite[Theorem 6.5, p.~309]{Chu}, derived from his Theorems 2.2 and 6.2 and described there as extending a transformation of Guillera. We use the specialization $(a,c,e)=(1,1+t,1+t)$. In particular, the zero-parameter case is not a new evaluation: Chu's Example 7.3, equation (7.10), already gives \eqref{beta:S34} in Pochhammer notation. Section~\ref{beta:sec:prior} makes this precise. Our purpose is to record a generating identity in Sun's notation and to derive its harmonic-number consequences with full convergence justification.

\subsection{The generating identity}
Define the finite product
\begin{equation}
U_k(t)=\frac{\displaystyle\prod_{j=1}^{k-1}(1-t^2/j^2)}
{\displaystyle\prod_{j=0}^{2k-1}(1-t^2/(2j+1)^2)} .\label{beta:U}
\end{equation}
Empty products are one. In particular $U_1(t)=((1-t^2)(1-t^2/9))^{-1}$. The final odd integer in the denominator is $4k-1$.
\begin{theorem}\label{beta:main}
For every complex $t$ with $|t|<1$,
\begin{equation}
\boxed{\displaystyle
\sum_{k=1}^{\infty} B_k U_k(t)\bigl(P(k)-(2k-1)t^2\bigr)
=-6\sum_{j=0}^{\infty}\frac{(-1)^j}{(2j+1)^2-t^2}.}\label{beta:mainEq}
\end{equation}
Both sides are even holomorphic functions in this disk, with locally uniformly absolutely convergent defining series. In particular the right-hand side equals
\begin{equation}
-6\sum_{m=0}^{\infty}\beta(2m+2)t^{2m}.\label{beta:betaGen}
\end{equation}
\end{theorem}
The proof is divided into a hypergeometric reduction, an evaluation of the reduced series, and convergence arguments. The specialization and all algebraic normalizations are written out below.

\subsection{Reduction using Chu's transformation}
For $n\geq 0$ write $(a)_0=1$ and $(a)_n=a(a+1)\cdots(a+n-1)$ for $n\geq1$. We use the convention
\[
{}_pF_q\left(\begin{matrix}a_1,\ldots,a_p\\b_1,\ldots,b_q\end{matrix};z\right)
=\sum_{n=0}^{\infty}\frac{(a_1)_n\cdots(a_p)_n}{(b_1)_n\cdots(b_q)_n}\frac{z^n}{n!}.
\]
\subsubsection{The published transformation and its specialization}
Chu's Theorem 6.5 \cite[p.~309]{Chu}, with $W_n$ as in his equation (6.2), p.~308, gives
\begin{align}
&\sum_{n=0}^{\infty}\left(-\frac1{32}\right)^n
\frac{(a)_{3n}(c)_n(2-e)_n W_n(a,c,e)}
{(\frac{1+a+c}{2})_{2n}(\frac{3+a-e}{2})_{2n}(\frac{1+c-e}{2})_n}\notag\\
&\hspace{20mm}=\sum_{n=0}^{\infty}\frac{(a/2)_n((1+a)/2)_n}
{((1+a+c)/2)_n((3+a-e)/2)_n},\label{beta:ChuT}
\end{align}
where
\begin{equation}
W_n(a,c,e)=1+\frac{(a+3n)(1+a+3n)(3+a+c-e+5n)}{(1+a+c+4n)(1+c-e+2n)(3+a-e+4n)}.\label{beta:Wgeneral}
\end{equation}
The transformation is stated for $\Re(1+c-e)>0$, with nonvanishing denominators. In the present specialization $a=1$, $c=e=1+t$, the excess condition becomes $\Re(1)=1>0$. For $|t|<1$ all lower Pochhammer parameters have strictly positive real part, and all rational denominators in \eqref{beta:Wgeneral} are nonzero. Any intermediate singularity at $e=1$ in a derivation of the general transformation is irrelevant to its regular specialization: one may first take $t\neq0$ and pass to $t=0$ by local uniform convergence (proved in Section~\ref{beta:sec:conv}).

Substituting these parameters in the right-hand side of \eqref{beta:ChuT} gives
\begin{equation}
S(t)=\sum_{n=0}^{\infty}\frac{(\frac12)_n(1)_n}{(\frac{3+t}{2})_n(\frac{3-t}{2})_n}
={}_3F_2\left(\begin{matrix}\frac12,1,1\\\frac{3+t}{2},\frac{3-t}{2}\end{matrix};1\right).\label{beta:S}
\end{equation}
The rational factor becomes
\begin{align}
W_n(1,1+t,1+t)&=1+\frac{(3n+1)(3n+2)(5n+4)}{(2n+1)((4n+3)^2-t^2)}\notag\\
&=\frac{P(n+1)-(2n+1)t^2}{(2n+1)((4n+3)^2-t^2)}.\label{beta:Wspecial}
\end{align}
To verify the second equality, expand the numerator at $t=0$:
\begin{align*}
(2n+1)(4n+3)^2&=32n^3+64n^2+42n+9,\\
(3n+1)(3n+2)(5n+4)&=45n^3+81n^2+46n+8.
\end{align*}
Their sum is $77n^3+145n^2+88n+17=P(n+1)$.

\subsubsection{Factorial normalization and index shift}
Factor the specialized summand into its zero-parameter weight, a finite product, and the polynomial in \eqref{beta:Wspecial}. Define
\begin{equation}
C_n=\frac{(-1/32)^n(1)_{3n}(1)_n^2}
{(\frac32)_{2n}^2(\frac12)_n(2n+1)(4n+3)^2}.\label{beta:C}
\end{equation}
The standard elementary identities
\[
(1)_n=n!,\qquad (\tfrac12)_n=\frac{(2n)!}{4^nn!},\qquad
(\tfrac32)_{2n}=\frac{(4n+1)!}{16^n(2n)!}
\]
follow by separating the even and odd factors in a factorial. They yield
\begin{equation}
C_n=\frac{(-32)^n(3n)!(n!)^3(2n)!}{(4n+1)!^2(2n+1)(4n+3)^2}.\label{beta:Cfac}
\end{equation}
On the other hand, expanding the binomial coefficients in \eqref{beta:B} gives
\begin{equation}
B_k=\frac{(-32)^k(k!)^3(2k)!(3k)!}{k^3(3k-1)(3k-2)((4k)!)^2}
=\frac{3k(-32)^k((k-1)!)^3(2k)!(3k-3)!}{((4k)!)^2}.\label{beta:Bfac}
\end{equation}
Consequently, using $(4n+4)!=(4n+4)(4n+3)(4n+2)(4n+1)!$,
\begin{align*}
B_{n+1}&=\frac{3(n+1)(-32)^{n+1}(n!)^3(2n+2)!(3n)!}{((4n+4)!)^2}\\
&=C_n\,\frac{-96(n+1)(2n+2)(2n+1)^2}{(4n+4)^2(4n+2)^2}=-3C_n.
\end{align*}
Thus $C_n=-B_{n+1}/3$ exactly, including $n=0$.

For the remaining factors we use
\begin{align*}
\frac{(1+t)_n(1-t)_n}{(1)_n^2}&=\prod_{j=1}^{n}(1-t^2/j^2),\\
\frac{(\frac32)_{2n}^2}{(\frac{3+t}{2})_{2n}(\frac{3-t}{2})_{2n}}&=\prod_{j=0}^{2n-1}(1-t^2/(2j+3)^2)^{-1}.
\end{align*}
The rational denominator of \eqref{beta:Wspecial} contributes one extra factor $(1-t^2/(4n+3)^2)^{-1}$. Define
\begin{equation}
V_n(t)=\frac{\prod_{j=1}^{n}(1-t^2/j^2)}{\prod_{j=0}^{2n}(1-t^2/(2j+3)^2)}.\label{beta:V}
\end{equation}
The odd factors here run from 3 to $4n+3$. By \eqref{beta:ChuT}, \eqref{beta:Wspecial} and \eqref{beta:Cfac},
\begin{equation}
S(t)=-\frac13\sum_{k=1}^{\infty}B_k V_{k-1}(t)\bigl(P(k)-(2k-1)t^2\bigr).\label{beta:reduce}
\end{equation}
Finally, adding the missing odd factor 1 in the denominator gives the exact relation
\begin{equation}
U_k(t)=\frac{V_{k-1}(t)}{1-t^2}.\label{beta:UV}
\end{equation}
In particular the upper endpoint in the denominator of $U_k$ is $j=2k-1$, rather than $2k-2$.

\subsection{Evaluation of the auxiliary series}
\begin{lemma}\label{beta:eval}
For $|t|<1$,
\begin{equation}
S(t)=2(1-t^2)\sum_{j=0}^{\infty}\frac{(-1)^j}{(2j+1)^2-t^2}.\label{beta:evalEq}
\end{equation}
\end{lemma}
\subsubsection{Short proof using Whipple's quadratic transformation}
Whipple's classical transformation (NIST DLMF \cite[Eq.~16.6.1]{DLMF}) is
\begin{align*}
&{}_3F_2\left(\begin{matrix}a,b,c\\1+a-b,1+a-c\end{matrix};z\right)\\
&\quad=(1-z)^{-a}{}_3F_2\left(\begin{matrix}1+a-b-c,a/2,(a+1)/2\\1+a-b,1+a-c\end{matrix};\frac{-4z}{(1-z)^2}\right).
\end{align*}
Choose $a=1$, $b=(1-t)/2$, $c=(1+t)/2$, and let $z$ tend to $-1$ along the real interval $(-1,0)$. For $|t|<1$, both lower parameters $(3\pm t)/2$ have real part greater than one. Along the chosen path $0<-4z/(1-z)^2<1$, because $1+4z/(1-z)^2=(1+z)^2/(1-z)^2>0$. Thus both defining power series apply along the path and the factor $(1-z)^{-1}$ is unambiguous. The excesses (sum of lower parameters minus sum of upper parameters) of the two hypergeometric series are respectively 1 and $1/2$. Both endpoint series therefore converge absolutely, and the limit follows by dominated convergence (see also DLMF \cite[Sec.~16.2(iii)]{DLMF}). The prefactor is $1/2$, and the transformed argument is 1. Hence
\[
S(t)=2\,{}_3F_2\left(\begin{matrix}1,(1-t)/2,(1+t)/2\\(3+t)/2,(3-t)/2\end{matrix};-1\right).
\]
Using $(u)_j/(u+1)_j=u/(u+j)$, which follows directly from cancellation, the coefficient of $(-1)^j$ in this last hypergeometric series is
\[
\frac{((1-t)/2)_j((1+t)/2)_j}{((3-t)/2)_j((3+t)/2)_j}
=\frac{1-t^2}{(2j+1)^2-t^2}.
\]
This proves \eqref{beta:evalEq}. At $t=0$, the same Whipple reduction underlies Chu's evaluation of $\Theta(1,1)$ in the proof of Example 7.3 \cite[p.~313]{Chu}.

\subsubsection{Independent proof by a double integral}
For completeness, we also give a direct derivation of \eqref{beta:evalEq}, without Whipple's transformation. Initially assume $t$ is real with $-1<t<1$. Put $b=(3+t)/2$ and $d=(3-t)/2$, so both exceed 1. Euler's beta integral (DLMF \cite[Eq.~5.12.1]{DLMF}) gives
\[
\frac{(1)_n}{(b)_n}=(b-1)\int_0^1 x^n(1-x)^{b-2}\betadd x,
\]
and the analogous identity for $d$. Indeed the integral equals $\Gamma(n+1)\Gamma(b-1)/\Gamma(n+b)$, and multiplication by $b-1$ gives the result by the gamma recurrence. Rewriting the summand in \eqref{beta:S} as
\[
\frac{(\frac12)_n}{n!}\frac{(1)_n}{(b)_n}\frac{(1)_n}{(d)_n}
\]
and using the binomial expansion $(1-z)^{-1/2}=\sum_{n\geq0}(\frac12)_n z^n/n!$ (DLMF \cite[Sec.~4.6(ii)]{DLMF}), we obtain
\begin{align}
S(t)=\frac{1-t^2}{4}\int_0^1\int_0^1
\frac{(1-x)^{(t-1)/2}(1-y)^{(-t-1)/2}}{\sqrt{1-xy}}\betadd x\betadd y.\label{beta:int1}
\end{align}
All summands before the interchange are nonnegative for real $t$ in this interval; Tonelli's theorem justifies the exchange, initially as an identity of nonnegative extended integrals. The following computation establishes finiteness.

Set $x=1-u^2$ and $y=1-v^2$. The factors $2u$ and $2v$ from the Jacobian cancel the negative powers arising in the weights, and
\[
1-xy=u^2+v^2-u^2v^2.
\]
Consequently
\begin{equation}
\frac{S(t)}{1-t^2}=\int_0^1\int_0^1\frac{u^t v^{-t}}{\sqrt{u^2+v^2-u^2v^2}}\betadd u\betadd v.\label{beta:int2}
\end{equation}
On the triangle $0<v<u<1$, use $v=ur$ with Jacobian $u$. Its integrand times the Jacobian is
\[
\frac{r^{-t}}{\sqrt{1+r^2-u^2r^2}}.
\]
On the other triangle exchange $u$ and $v$, which replaces $t$ by $-t$. The diagonal has measure zero. Summing the contributions yields
\begin{equation}
\frac{S(t)}{1-t^2}=\int_0^1(r^t+r^{-t})\int_0^1\frac{\betadd u}{\sqrt{1+r^2-u^2r^2}}\betadd r.\label{beta:int3}
\end{equation}
For $0<r\leq1$, the inner integral is
\[
\frac1r\arcsin\frac{r}{\sqrt{1+r^2}}=\frac{\arctan r}{r}.
\]
The latter equality follows by taking the sine of the real angle $\arctan r\in[0,\pi/4]$. The expression extends continuously to $r=0$ with value 1. Hence
\begin{equation}
\frac{S(t)}{1-t^2}=\int_0^1(r^t+r^{-t})\frac{\arctan r}{r}\betadd r.\label{beta:int4}
\end{equation}
This is finite since the inner factor is bounded by 1 and both powers are integrable at zero for $|t|<1$.

Use the arctangent series (DLMF \cite[Eq.~4.24.3]{DLMF})
$\arctan r=\sum_{j\geq0}(-1)^j r^{2j+1}/(2j+1)$. For real $|t|<1$, the sum of the integrals of the absolute values of the resulting terms is
\[
\sum_{j=0}^{\infty}\frac{1}{2j+1}\left(\frac1{2j+1+t}+\frac1{2j+1-t}\right)<\infty,
\]
by comparison with $\sum_{j\geq1}j^{-2}$. Fubini's theorem therefore permits termwise integration in \eqref{beta:int4}, giving
\begin{align*}
\frac{S(t)}{1-t^2}&=\sum_{j=0}^{\infty}\frac{(-1)^j}{2j+1}
\left(\frac1{2j+1+t}+\frac1{2j+1-t}\right)\\
&=2\sum_{j=0}^{\infty}\frac{(-1)^j}{(2j+1)^2-t^2}.
\end{align*}
For complex $|t|<1$, both sides are holomorphic by the locally uniform estimates in Section~\ref{beta:sec:conv}. The identity theorem extends the equality from the real interval to the whole disk. This proves Lemma~\ref{beta:eval} again.

Combining \eqref{beta:reduce}, \eqref{beta:UV}, and \eqref{beta:evalEq}, and cancelling the nonzero factor $1-t^2$, proves \eqref{beta:mainEq}.

\subsection{Convergence and coefficient extraction}\label{beta:sec:conv}
Here we establish all the local uniform convergence assertions used above. From \eqref{beta:Bfac}, direct cancellation gives
\begin{equation}
\frac{B_{k+1}}{B_k}=-\frac{3k^3(3k-2)(3k-1)}{(2k+1)(4k+1)^2(4k+3)^2}\longrightarrow-\frac{27}{512}.\label{beta:ratio}
\end{equation}
In particular, for any fixed $\rho$ with $27/512<\rho<1$ there exists a constant $C$ such that $|B_k|\leq C\rho^k$ for every $k\geq1$.

Fix $0<r<1$. On $|t|\leq r$, each factor in the denominator of \eqref{beta:U} is nonzero and
\begin{equation}
|U_k(t)|\leq \frac{\prod_{j=1}^{\infty}(1+r^2/j^2)}{\prod_{j=0}^{\infty}(1-r^2/(2j+1)^2)}=:M_r<\infty.\label{beta:uniform}
\end{equation}
Indeed $\log(1+x)\leq x$ for $x\geq0$, while $-\log(1-x)\leq x/(1-r^2)$ for $0\leq x\leq r^2$; both sums of logarithms converge. Thus the product in the denominator is strictly positive. Also $|P(k)-(2k-1)t^2|\leq C_r k^3$. The Weierstrass majorant $CC_r M_r k^3\rho^k$ proves uniform absolute convergence on $|t|\leq r$. The same bound applies to the series involving $V_{k-1}$ since $V_{k-1}=(1-t^2)U_k$. By the theorem on locally uniform limits of holomorphic functions, these sums are holomorphic; termwise extraction of any fixed Taylor coefficient follows from Cauchy's integral formula on a circle of radius $r$.

The series $S(t)$ in \eqref{beta:S} also converges locally uniformly. Indeed its summand, expressed using gamma functions, is
\[
\frac{\Gamma((3+t)/2)\Gamma((3-t)/2)}{\Gamma(1/2)}\frac{\Gamma(n+1/2)\Gamma(n+1)}{\Gamma(n+(3+t)/2)\Gamma(n+(3-t)/2)}.
\]
The gamma-ratio estimate $\Gamma(n+\alpha)/\Gamma(n+\delta)=n^{\alpha-\delta}(1+O(n^{-1}))$, uniformly for bounded shifts on compact sets (from Stirling's expansion, DLMF \cite[Sec.~5.11]{DLMF}), shows that the summand is $O_r(n^{-3/2})$. Finally
\[
\left|\frac{1}{(2j+1)^2-t^2}\right|\leq\frac{1}{(1-r^2)(2j+1)^2}
\]
proves holomorphy of the series on the right of \eqref{beta:mainEq}. Its expansion by geometric series is absolutely uniformly summable on $|t|\leq r$, since
\[
\sum_{j,m\geq0}\frac{r^{2m}}{(2j+1)^{2m+2}}\leq \frac1{1-r^2}\sum_{j\geq0}\frac1{(2j+1)^2}<\infty.
\]
This proves \eqref{beta:betaGen} and completes the analytic justification of Theorem~\ref{beta:main}.

\subsection{Sun's two identities and their attribution}
\subsubsection{The Catalan-constant identity}
Setting $t=0$ in \eqref{beta:mainEq}, we have $U_k(0)=1$. By definition of $G=\beta(2)$, this gives \eqref{beta:S34} immediately.
\subsubsection{Equivalence to Chu's already published evaluation}\label{beta:sec:prior}
Chu \cite[Example 7.3, Eq.~(7.10), p.~313]{Chu} explicitly established
\begin{equation}
2G=\sum_{n=0}^{\infty}\left(-\frac1{32}\right)^n
\frac{(1)_n^2(1)_{3n}}{(\frac32)_n(\frac52)_{2n}^2}
\frac{17+88n+145n^2+77n^3}{9}.\label{beta:Chu710}
\end{equation}
This equation is not merely related to Sun's (4.34): it is the same evaluation in different notation. To see this, note that
\[
(\tfrac32)_n=(2n+1)(\tfrac12)_n,\qquad
(\tfrac52)_{2n}=\frac{4n+3}{3}(\tfrac32)_{2n}.
\]
Thus the coefficient of $P(n+1)$ on the right of \eqref{beta:Chu710} is exactly $C_n$ in \eqref{beta:C}. By $C_n=-B_{n+1}/3$ and $k=n+1$, equation \eqref{beta:Chu710} reads $2G=-\frac13\sum_{k\geq1}B_kP(k)$, proving \eqref{beta:S34} with no parameter differentiation. The evaluation predates Sun's stated conjecture. The present note does not claim it as an original proof or evaluation.

\subsubsection{The harmonic-number identity}
Write the Taylor expansion of \eqref{beta:U} at zero. Using $\log(1-z)=-\sum_{m\geq1}z^m/m$ for $|z|<1$ (DLMF \cite[Eq.~4.6.1]{DLMF}), with the logarithm defined by its power series at zero, we have
\begin{align*}
\log U_k(t)&=t^2\left(\sum_{j=0}^{2k-1}(2j+1)^{-2}-H_{k-1}^{(2)}\right)+O(t^4)\\
&=\frac{D_k}{4}t^2+O(t^4).
\end{align*}
The last equality follows by separating the even integers from $1,\ldots,4k-1$:
\[
\sum_{j=0}^{2k-1}(2j+1)^{-2}=H_{4k-1}^{(2)}-\tfrac14 H_{2k-1}^{(2)}.
\]
There is no branch ambiguity: each logarithm is the analytic logarithm of its factor on the disk, normalized to vanish at zero. Exponentiating gives
\begin{equation}
U_k(t)=1+\frac{D_k}{4}t^2+O(t^4).\label{beta:U2}
\end{equation}
Hence the coefficient of $t^2$ on the left of \eqref{beta:mainEq} is
\[
\sum_{k=1}^{\infty}B_k\left(\frac14P(k)D_k-(2k-1)\right).
\]
The coefficient on the right of \eqref{beta:betaGen} is $-6\beta(4)$. Multiplication by $4$ and division by $-32$ give
\begin{equation*}
\sum_{k=1}^{\infty}\frac{(-32)^{k-1}\bigl(P(k)D_k-8k+4\bigr)}{k^3(3k-1)(3k-2)\binom{3k}{k}\binom{4k}{k}^2}=\frac34\beta(4),
\end{equation*}
which is precisely \eqref{beta:S35}. The interchange of Taylor coefficient and infinite sum follows from the uniform bounds already established; no unproved parameter differentiation is used.

\subsection{Higher even beta values}
The generating identity provides a systematic extension. For $r\geq1$ set
\begin{equation}
D_{k,r}=4^rH_{4k-1}^{(2r)}-H_{2k-1}^{(2r)}-4^rH_{k-1}^{(2r)}.
\end{equation}
In particular $D_{k,1}=D_k$. The same separation into odd and even indices gives the exact expansion
\begin{equation}
\log U_k(t)=\sum_{r=1}^{\infty}\frac{D_{k,r}}{r4^r}t^{2r},\qquad |t|<1.
\end{equation}
Let $u_m(k)=[t^{2m}]U_k(t)$, with $u_0(k)=1$ and $u_{-1}(k)=0$. Differentiating the exponential generating relation with respect to $z=t^2$ and comparing powers of $z$ yields the recurrence
\begin{equation}
u_m(k)=\frac1m\sum_{r=1}^m\frac{D_{k,r}}{4^r}u_{m-r}(k),\qquad m\geq1.\label{beta:rec}
\end{equation}
\begin{corollary}\label{beta:higher}
For every integer $m\geq0$,
\begin{equation}
\boxed{\displaystyle\beta(2m+2)=-\frac16\sum_{k=1}^{\infty}B_k\bigl(P(k)u_m(k)-(2k-1)u_{m-1}(k)\bigr).}\label{beta:higherEq}
\end{equation}
\end{corollary}
\begin{proof}
Extract the coefficient of $t^{2m}$ in \eqref{beta:mainEq} and \eqref{beta:betaGen}. The argument in Section~\ref{beta:sec:conv} applies for every fixed $m$.
\end{proof}
For example, \eqref{beta:rec} gives $u_1(k)=D_{k,1}/4$ and
\[
u_2(k)=\frac{D_{k,1}^2+D_{k,2}}{32},\qquad
u_3(k)=\frac{D_{k,1}^3+3D_{k,1}D_{k,2}+2D_{k,3}}{384}.
\]
Consequently we obtain the explicit next identity
\begin{equation}
\boxed{\displaystyle
\sum_{k=1}^{\infty} B_k\bigl(P(k)(D_{k,1}^2+D_{k,2})-8(2k-1)D_{k,1}\bigr)=-192\beta(6).}\label{beta:beta6}
\end{equation}
One further coefficient gives
\begin{align}
&\sum_{k=1}^{\infty} B_k\Bigl[P(k)(D_{k,1}^3+3D_{k,1}D_{k,2}+2D_{k,3})\notag\\
&\hspace{34mm}-12(2k-1)(D_{k,1}^2+D_{k,2})\Bigr]=-2304\beta(8).\label{beta:beta8}
\end{align}
For fixed $r$, $D_{k,r}$ has a finite limit as $k\to\infty$, since all three harmonic sums converge. In fact
$D_{k,r}\to -\zeta(2r)$, where $\zeta(s)=\sum_{j\geq1}j^{-s}$. The coefficients in \eqref{beta:rec} are therefore bounded for each fixed $m$. In particular the series in \eqref{beta:higherEq} converge at least geometrically in the sense that their terms are $O_m(k^3\rho^k)$ for every $\rho>27/512$ with $\rho<1$. This assertion requires no nonvanishing assumption on the limiting harmonic coefficients.

\subsection{Numerical checks and scope}
As an independent check of normalization, we computed the first 100 terms using Python's exact integer binomial coefficients and \texttt{mpmath} with 150 decimal digits of working precision. Reference beta values were evaluated using the defining relation
\[
\beta(s)=4^{-s}\bigl(\zeta(s,1/4)-\zeta(s,3/4)\bigr),\qquad s>1,
\]
where $\zeta(s,a)=\sum_{j\geq0}(j+a)^{-s}$ is the Hurwitz zeta function. This relation follows by separating the odd integers according to their residue classes modulo 4. The following are absolute differences between the partial sums and reference values (not certified error bounds):
\begin{center}
\begin{tabular}{lc}
\hline
Identity & Absolute difference\\\hline
\eqref{beta:S34} & $6.67\times10^{-129}$\\
\eqref{beta:S35} & $3.36\times10^{-130}$\\
\eqref{beta:beta6} & $1.01\times10^{-128}$\\
\eqref{beta:mainEq}, $t=1/5$ & $6.57\times10^{-129}$\\
\eqref{beta:mainEq}, $t=2/5$ & $6.25\times10^{-129}$\\\hline
\end{tabular}
\end{center}
For the two nonzero parameters, the reference series was evaluated via partial fractions. If $F(a)=\sum_{j\geq0}(-1)^j/(j+a)$, then grouping pairs and using the digamma series (DLMF \cite[Eq.~5.7.6]{DLMF}) gives $F(a)=(\psi((a+1)/2)-\psi(a/2))/2$ for real $a>0$. Thus the right side of \eqref{beta:mainEq} equals $-6(F((1-t)/2)-F((1+t)/2))/(4t)$ for these $t$. The numerical checks are supplementary only; the proof rests on the exact identities and analytic arguments above.

\section{Conclusions}\label{sec:conclusions}
Together with the results cited in Section~\ref{sec:overview}, the proofs cover
every numbered infinite-series evaluation (4.1)--(4.35). The two series in
Remark 4.18 follow from (4.20) by rational differentiation and endpoint evaluation.
The Bloch--Wigner calculation determines (4.21), and the linear relation
\eqref{lerch:eq:relation} then determines (4.22).

Parameter identities yield several of the evaluations in groups. The two
first derivatives of the Gauss acceleration give (4.26) and (4.27).
The alternating acceleration gives (4.30), and the regularized Dougall-type
identity treats (4.31)--(4.33). The Dirichlet beta generating function
gives (4.35) and the higher even beta-value identities alongside the earlier
evaluation (4.34). The appendix collects extensions of the beta-moment method,
including exact control of truncation and the boundary convergence classification.

\paragraph{AI assistance.}
Various models of ChatGPT (OpenAI) were used from September to December 2026
to assist with mathematical exploration, the development and checking of arguments,
and manuscript drafting and assembly. This draft has not undergone independent
expert review or formal proof-assistant verification.
\appendix

\section{Extensions of the beta-moment method}\label{app:lerch}

\subsection{Further specializations}
These examples illustrate the binomial, complex and logarithmic parameters. No claim of priority is made for the individual evaluations in this section.

\subsubsection{Order two: real and nonreal parameters}
For $q=2$, $w=2t-1$ and $\lerchB(k,k)=2/[k\binom{2k}{k}]$. Write $L^{*}_k=H_{2k-1}-H_{k-1}$. At $p=1$, \eqref{lerch:eq:generalq} becomes
\begin{equation}\label{lerch:eq:q2}
 \sum_{k\ge1}\frac{2(2t-1)kL^{*}_k+1}{k^2\binom{2k}{k}[t(1-t)]^k}=2\Li((1-t)^{-1}).
\end{equation}
At $t=2$ this gives $\sum_{k\ge1}(6kL^{*}_k+1)/(k^2\binom{2k}{k}(-2)^k)=-\pi^2/6$. At $t=(1+i)/2$ we have $m=1/2$, $2t-1=i$ and $h=1+i$, so
\[
 \sum_{k\ge1}\frac{2^k(1+2ikL^{*}_k)}{k^2\binom{2k}{k}}=2\Li(1+i).
\]
Taking real parts yields $\sum_{k\ge1}2^k/(k^2\binom{2k}{k})=\pi^2/8$. Indeed reflection at $z=1+i$ gives $\Li(1+i)+\Li(-i)=\pi^2/6-\Log(1+i)\Log(-i)$. The real reflection formula \cite[Eq.~25.12.6]{DLMF} extends to $\mathbb C\setminus(( -\infty,0]\cup[1,\infty))$ by the identity theorem, since both sides are holomorphic on this connected domain. The real part of the log product is $\pi^2/8$ and $\operatorname{Re}\Li(-i)=\Li(-1)/4=-\pi^2/48$ by the series.

\subsubsection{Order three and a further quartic case}
At $q=3$, $t=2$, $p=1$, we have $m=-4$, $w(x)=5x+6$. Write $N_k=H_{3k-1}-H_{k-1}$. Since
\[
 \lerchB(2k,k)=\frac3{2k\binom{3k}{k}},\qquad \lerchB(2k-1,k)=\frac{3k-1}{2k-1}\lerchB(2k,k),
\]
with the lower moment's harmonic factor $N_k-1/(3k-1)$, Theorem~\ref{lerch:thm:q} gives
\[
 \sum_{k\ge1}\frac1{(-4)^k\binom{3k}{k}}
 \left[\frac3{2k}\left(5N_k+6\frac{(3k-1)N_k-1}{2k-1}\right)+\frac1{k^2}\right]=-\frac{\pi^2}{4}.
\]
At $q=4$, $t=3$, $p=1$, we have $m=-54$ and $(a,b,c)=(107,-96,168)$; Corollary~\ref{lerch:thm:quartic} gives
\[
 \sum_{k\ge1}\frac{(1539k^2-1227k+214)L_k-(2565k^2-1029k-6)/(4k)}{(-54)^k d_k}=3\Li(-1/2).
\]

\subsubsection{Higher logarithmic orders and zeta values}
For $q=2,t=2,p=2$, write $D_k^{*}=H_{2k-1}^{(2)}-H_{k-1}^{(2)}$. By \eqref{lerch:eq:firstmom},
\[
 3M_2(k,k)=\frac{3((L^{*}_k)^2+D^{*}_k)}{k\binom{2k}{k}},\qquad
 \frac{M_1(k+1,k)}k=\frac{L^{*}_k+1/(2k)}{k^2\binom{2k}{k}}.
\]
Consequently \eqref{lerch:eq:generalq} yields
\begin{equation}\label{lerch:eq:apery}
 \boxed{\displaystyle\sum_{k\ge1}\frac{3k((L^{*}_k)^2+D^{*}_k)+L^{*}_k+1/(2k)}{k^2(-2)^k\binom{2k}{k}}=-\frac32\zeta(3).}
\end{equation}
More generally for every $q\ge2$, $p\ge1$, choose $t=2$, so $m=-2^{q-1}$ and $h=-1$. The right side of \eqref{lerch:eq:generalq} then equals $-q(1-2^{-p})\zeta(p+1)$ by the absolutely convergent polylogarithm series and separation of even and odd terms. Formula \eqref{lerch:eq:betaGF} provides the harmonic polynomial for any such order, without further special-function integration. For \eqref{lerch:eq:apery}, $r=1/8$ and $\delta=1$, so \eqref{lerch:eq:bound} bounds the absolute error after $N$ terms by $2\,8^{-N}$.

\subsection{Extension to arbitrary binomial slopes}\label{lerch:sec:slopes}
The indexwise cancellation is not restricted to the kernel $x^{q-1}(1-x)$. For positive integers $a,b$, put $d=a+b$, $f_{a,b}(x)=x^a(1-x)^b$, and
\[
 M_{a,b}=\frac{a^ab^b}{(a+b)^{a+b}},\qquad x_0=\frac{a}{a+b}.
\]
\begin{theorem}[Two-slope identity]\label{lerch:thm:ab}
 Let $a,b\ge1$, $p\ge0$ be integers and let $t\notin[0,1]$ satisfy $m=f_{a,b}(t)$ and $|m|\ge M_{a,b}$. Write
 \[
 w(x)=d\frac{m-f_{a,b}(x)}{x-t}+f_{a,b}'(x)=\sum_{j=0}^{d-2}w_jx^j.
 \]
 For $k\ge1$ define
 \begin{equation}\label{lerch:eq:abcoeff}
 c_{p,k}=\sum_{j=0}^{d-2}w_j M_p(a(k-1)+j+1,b(k-1)+1)
 +\frac1k M_{p-1}(ak+1,bk),
 \end{equation}
 with the last term omitted at $p=0$. Then
 \begin{align}
 \sum_{k\ge1}\frac{c_{p,k}}{m^k}&=d\operatorname{Li}_{p+1}((1-t)^{-1}),\label{lerch:eq:abmain}\\
 d\operatorname{Li}_{p+1}((1-t)^{-1})-\sum_{k=1}^N\frac{c_{p,k}}{m^k}
 &=d\int_0^1\frac{g_p(x)}{x-t}\left(\frac{f_{a,b}(x)}m\right)^N\lerchdd x.\label{lerch:eq:abrem}
 \end{align}
 The absolute remainder is at most $d(M_{a,b}/|m|)^N/\operatorname{dist}(t,[0,1])$. The series with the grouped coefficient $c_{p,k}$ is absolutely convergent when $|m|>M_{a,b}$ or $m=M_{a,b}$; on the rest of the boundary it is conditional. At $|m|=M_{a,b}$ this assertion does not justify splitting $c_{p,k}$ into separate moment series without an additional convergence argument.
\end{theorem}
\begin{proof}
 The derivative of $f_{a,b}$ is $x^{a-1}(1-x)^{b-1}(a-(a+b)x)$, so its unique maximum on $[0,1]$ is $M_{a,b}$ at $x_0$. Polynomial division gives a polynomial quotient of degree $d-1$. If the leading coefficient of $f_{a,b}$ is $\ell$, that of $d(m-f_{a,b})/(x-t)$ is $-d\ell$, cancelling the leading term of $f_{a,b}'$. The first sum of \eqref{lerch:eq:abcoeff} is $\int_0^1 wf_{a,b}^{k-1}g_p\lerchdd x$, and the second is $k^{-1}\int_0^1 f_{a,b}^kg_p'\lerchdd x$ (zero for $p=0$). Their derivative contributions cancel by integration by parts; the endpoint product $f_{a,b}^kg_p$ vanishes because $a,b\ge1$. The resulting identity is
 \[
 \frac{c_{p,k}}{m^k}=d\int_0^1\frac{g_p(x)}{x-t}
 \left[\left(\frac{f_{a,b}(x)}m\right)^{k-1}-\left(\frac{f_{a,b}(x)}m\right)^k\right]\lerchdd x.
 \]
 Finite telescoping and \eqref{lerch:eq:polyint} now give \eqref{lerch:eq:abrem} and the bound. The dominated convergence theorem applies to the remainder even on the boundary, since $|f_{a,b}(x)/m|\le1$, with strict inequality except possibly at $x_0$. Absolute convergence in the open region follows from the geometric majorant, and on the boundary from the argument below.

 For $m=M_{a,b}$ set $F=f_{a,b}/M_{a,b}$. Since $0\le F\le1$, the sum of the moduli of the grouped terms is bounded by $d\int_0^1 g_p(x)|x-t|^{-1}\sum_{k\ge1}F^{k-1}(1-F)\lerchdd x\le d/\delta$, where $\delta=\operatorname{dist}(t,[0,1])$. Here the cancellation factor $1-F(x)$ vanishes quadratically at the interior maximum, whereas individual moment kernels need not have this zero. The absolute convergence therefore concerns the grouped terms; for instance a single moment with a nonzero amplitude at $x_0$ has order $k^{-1/2}$ after division by $M_{a,b}^k$ (by the interior-maximum Laplace estimate proved below). For $|m|=M_{a,b}$ but $m\ne M_{a,b}$, set $\omega=M_{a,b}/m$ and $H(x)=g_p(x)(1-\omega F(x))/(x-t)$. Then $c_{p,k}/m^k=d\omega^{k-1}\int_0^1 F^{k-1}H\lerchdd x$. Here $H$ is integrable, continuous near $x_0$, and $H(x_0)\ne0$. Let $I_k=\int_0^1F^{k-1}\lerchdd x$. Taylor's theorem at the maximum gives $F(x)\ge1-C(x-x_0)^2$ near $x_0$ for some $C>0$, hence $I_k\ge c k^{-1/2}$ for a fixed $c>0$ and all sufficiently large $k$, by integrating over $|x-x_0|\le c_1/\sqrt{k}$ for sufficiently small $c_1>0$. Outside any fixed neighborhood of $x_0$, $F$ is bounded by a constant strictly smaller than one. Dividing by $I_k$ and using continuity of $H$ near $x_0$ shows $\int F^{k-1}H/I_k\to H(x_0)$: the error inside the neighborhood is bounded by the supremum of $|H-H(x_0)|$, and the error outside is exponentially small times $1/I_k$. Thus $|c_{p,k}/m^k|\ge c_2 k^{-1/2}$ for large $k$ with $c_2>0$. Absolute convergence fails, while \eqref{lerch:eq:abrem} still proves ordinary convergence.
\end{proof}

\paragraph{Binomial structure.} Each moment in \eqref{lerch:eq:abcoeff} is its beta factor times the harmonic polynomial in Lemma~\ref{lerch:lem:beta}. For fixed $a,b,j$, multiplying the beta factor by $\binom{dk}{bk}$ gives a rational function of $k$ by factorial cancellation. In particular $\lerchB(ak+1,bk)=1/[bk\binom{dk}{bk}]$. Thus the theorem covers, for example, the inverse coefficients $\binom{4k}{2k}^{-1}$, $\binom{5k}{2k}^{-1}$, $\binom{6k}{2k}^{-1}$ and $\binom{6k}{3k}^{-1}$, in addition to the family in Theorem~\ref{lerch:thm:q}. The case $a=q-1,b=1$ also gives the precise boundary classification for that theorem, including $p=0$. At the boundary the exact remainder tends to zero, but the stated bound with ratio one alone does not imply a decaying geometric error. Products of independent reciprocal binomial coefficients and congruence conjectures require further arguments and are not consequences asserted here.

\subsection{Summation over the polynomial roots}\label{lerch:sec:roots}
A second cancellation occurs when the distinguished root is allowed to range over all the roots of $f_{a,b}(t)=m$.
\begin{corollary}[Root-sum identity]\label{lerch:cor:roots}
Let $a,b\ge1$, $d=a+b$, $p\ge1$ be integers and $|m|>M_{a,b}$. Let $t_1,\ldots,t_d$ be the roots of $f_{a,b}(t)=m$, counted with multiplicity. Then
\begin{equation}\label{lerch:eq:rootsum}
 \sum_{k\ge1}\frac{M_{p-1}(ak+1,bk)}{km^k}
 =\sum_{i=1}^{d}\operatorname{Li}_{p+1}\!\left(\frac1{1-t_i}\right).
\end{equation}
In particular,
\begin{equation}\label{lerch:eq:rootdilog}
 \sum_{k\ge1}\frac{1}{bk^2m^k\binom{dk}{bk}}
 =\sum_{i=1}^{d}\Li\!\left(\frac1{1-t_i}\right).
\end{equation}
\end{corollary}
\begin{proof}
The polynomial $m-f_{a,b}(x)$ has logarithmic derivative
$-f_{a,b}'(x)/(m-f_{a,b}(x))=\sum_i(x-t_i)^{-1}$. Hence the weights $w_i$ of Theorem~\ref{lerch:thm:ab} satisfy $\sum_i w_i(x)=0$. This holds as a polynomial identity by multiplication and extends to the removable points. Adding \eqref{lerch:eq:abmain} for all roots cancels every weighted moment, leaving $d$ copies of the correction; division by $d$ proves \eqref{lerch:eq:rootsum}. All roots avoid $[0,1]$ under the strict hypothesis, and all series are absolutely convergent. Equation \eqref{lerch:eq:rootdilog} follows from $M_0(ak+1,bk)=1/[bk\binom{dk}{bk}]$.
\end{proof}
The same addition for $p=0$ gives $\sum_i\operatorname{Li}_1((1-t_i)^{-1})=0$, with principal values fixed by the integral, not by an unqualified logarithm of a product.

\subsubsection{Two infinite families at a sixth root of unity}
Take $a=b=1$, $t=(1+i\sqrt3)/2$. Then $m=1$, $w=i\sqrt3$, and $h=(1-t)^{-1}=e^{i\pi/3}$. For $s>1$ define the Dirichlet series
\[
 L(s,\chi_{-3})=\sum_{n\ge1}\frac{\chi_{-3}(n)}{n^s},\qquad
 \chi_{-3}(n)=\begin{cases}0&3\mid n,\\1&n\equiv1\pmod3,\\-1&n\equiv2\pmod3.\end{cases}
\]
Taking the real and imaginary parts of \eqref{lerch:eq:abmain} gives, for every integer $p\ge1$,
\begin{align}
 \sum_{k\ge1}\frac{M_{p-1}(k+1,k)}{k}
 &=(1-2^{-p})(1-3^{-p})\zeta(p+1),\label{lerch:eq:rootzeta}\\
 \sum_{k\ge1}M_p(k,k)&=(1+2^{-p})L(p+1,\chi_{-3}).\label{lerch:eq:rootL}
\end{align}
Indeed, writing $s=p+1$, the absolutely convergent series for $\operatorname{Li}_s(e^{i\pi/3})$ has
\[
 \cos(n\pi/3)=\tfrac12(-1)^{n-1}(1-3\mathbf1_{3\mid n}),\qquad
 \sin(n\pi/3)=\tfrac{\sqrt3}{2}(-1)^{n-1}\chi_{-3}(n).
\]
Here $\mathbf1_{3\mid n}$ is the indicator of multiples of three. Separating multiples of three in the cosine sum and the even terms in the sine sum gives the two displayed evaluations, using $\chi_{-3}(2)=-1$.

For $L_k^*=H_{2k-1}-H_{k-1}$, $D_k^*=H_{2k-1}^{(2)}-H_{k-1}^{(2)}$ and $K=L(2,\chi_{-3})$, the first two orders yield
\begin{align}
 \sum_{k\ge1}\frac{1}{k^2\binom{2k}{k}}&=\frac{\pi^2}{18},&
 \sum_{k\ge1}\frac{L_k^*}{k\binom{2k}{k}}&=\frac34 K,\label{lerch:eq:rootex1}\\
 \sum_{k\ge1}\frac{H_{2k}-H_{k-1}}{k^2\binom{2k}{k}}&=\frac23\zeta(3),&
 \sum_{k\ge1}\frac{(L_k^*)^2+D_k^*}{k\binom{2k}{k}}&=\frac{5\pi^3}{81\sqrt3}.\label{lerch:eq:rootex2}
\end{align}
These follow from Lemma~\ref{lerch:lem:beta}. For the last evaluation, the Fourier expansion of the third Bernoulli polynomial \cite[Eq.~24.8.2]{DLMF} gives $\sum_{n\ge1}\sin(2\pi n x)/n^3=(2\pi)^3 B_3(x)/12$, where $B_3(x)=x^3-3x^2/2+x/2$. Substitution of $x=1/6$ gives $5\pi^3/162$; multiplying by $2/\sqrt3$ gives the right-hand side of the second identity in \eqref{lerch:eq:rootex2}. Higher orders follow from \eqref{lerch:eq:betaGF} without a new integral evaluation.

\subsection{A Lerch-transcendent extension}\label{lerch:sec:lerch}
The cancellation is valid for a logarithmic weight with a further complex exponent. For $p\ge0$, $z\in\mathbb C$ with $\operatorname{Re}z<1$, put
\[
 g_{p,z}(x)=(1-x)^{-z}g_p(x),\qquad
 M_{p,z}(u,v)=\int_0^1 x^{u-1}(1-x)^{v-1}g_{p,z}(x)\lerchdd x.
\]
The powers on the open interval use the real logarithm. Set $g_{-1,z}=M_{-1,z}=0$. For positive integers $u,v$, and $|\xi|<v-\operatorname{Re}z$, the same argument as Lemma~\ref{lerch:lem:beta} gives
\begin{equation}\label{lerch:eq:shiftedmom}
 \sum_{p\ge0}\frac{M_{p,z}(u,v)}{\lerchB(u,v-z)}\xi^p
 =\frac{\lerchB(u,v-z-\xi)}{\lerchB(u,v-z)}
 =\prod_{j=v}^{u+v-1}\left(1-\frac{\xi}{j-z}\right)^{-1}.
\end{equation}
The absolute sum is dominated by $x^{u-1}(1-x)^{v-\operatorname{Re}z-|\xi|-1}$, and the gamma recurrence gives the product. In particular, if $\Delta_r(z)=\sum_{j=v}^{u+v-1}(j-z)^{-r}$, then the first three moments divided by $\lerchB(u,v-z)$ are $1$, $\Delta_1(z)$ and $(\Delta_1(z)^2+\Delta_2(z))/2$. In general the normalized moments are the coefficients of $\exp(\sum_{r\ge1}\Delta_r(z)\xi^r/r)$ near zero.

\begin{theorem}[Lerch identity with exact remainder]\label{lerch:thm:lerch}
Let $a,b\ge1$, $p\ge0$ be integers and $\operatorname{Re}z<1$. Use $d,f=f_{a,b},m,t,w$ as in Theorem~\ref{lerch:thm:ab}, with $t\notin[0,1]$, $|m|\ge M_{a,b}$ and $h=(1-t)^{-1}$. Define
\begin{align}\label{lerch:eq:lerchcoeff}
 c_{p,k}(z)={}&\sum_{j=0}^{d-2}w_jM_{p,z}(a(k-1)+j+1,b(k-1)+1)\notag\\
 &+\frac{zM_{p,z}(ak+1,bk)+M_{p-1,z}(ak+1,bk)}{k}.
\end{align}
Then, on the principal branch of Lerch's transcendent,
\begin{equation}\label{lerch:eq:lerchmain}
 \boxed{\displaystyle\sum_{k\ge1}\frac{c_{p,k}(z)}{m^k}=dh\,\Phi(h,p+1,1-z).}
\end{equation}
For every integer $N\ge0$, the remainder is
\begin{equation}\label{lerch:eq:lerchrem}
 R_N(z)=dh\,\Phi(h,p+1,1-z)-\sum_{k=1}^{N}\frac{c_{p,k}(z)}{m^k}
 =d\int_0^1\frac{g_{p,z}(x)}{x-t}\left(\frac{f(x)}m\right)^N\lerchdd x.
\end{equation}
With $\sigma=\operatorname{Re}z$, $\delta=\operatorname{dist}(t,[0,1])$ and $r=M_{a,b}/|m|$,
\begin{equation}\label{lerch:eq:lerchbound}
 |R_N(z)|\le\frac{d\,M_{p,\sigma}(aN+1,bN+1)}{\delta|m|^N}
 \le\frac{d r^N}{\delta(1-\sigma)^{p+1}}.
\end{equation}
The grouped series is absolutely convergent for $|m|>M_{a,b}$ or $m=M_{a,b}$, and conditionally convergent for $|m|=M_{a,b}$ with $m\ne M_{a,b}$. As in Theorem~\ref{lerch:thm:ab}, convergence on the boundary refers to the full coefficient $c_{p,k}(z)$, and does not by itself permit separate summation of its moment contributions.
\end{theorem}
\begin{proof}
On $(0,1)$, $g_{p,z}'=(zg_{p,z}+g_{p-1,z})/(1-x)$. Thus the two terms in \eqref{lerch:eq:lerchcoeff} are the integrals of $wf^{k-1}g_{p,z}$ and $k^{-1}f^k g_{p,z}'$, respectively. The product $f^k g_{p,z}$ tends to zero at zero and at one: near one its modulus is $O((1-x)^{bk-\sigma}(1+|\log(1-x)|^p))$, with $bk-\sigma>0$. The derivative integrals converge absolutely by the corresponding exponent $bk-\sigma-1>-1$; at zero the weight and its derivative are bounded and $a\ge1$. Integration by parts therefore gives
\[
 \frac{c_{p,k}(z)}{m^k}=d\int_0^1\frac{g_{p,z}(x)}{x-t}
 \left[\left(\frac{f(x)}m\right)^{k-1}-\left(\frac{f(x)}m\right)^k\right]\lerchdd x.
\]
Finite telescoping gives the remainder integral. As $|g_{p,z}|=g_{p,\sigma}$ and $\int_0^1g_{p,\sigma}\lerchdd x=(1-\sigma)^{-p-1}$ by the gamma integral, dominated convergence applies even on the boundary. The sharper bound follows by taking absolute values before replacing $f(x)^N$ by its maximum. The integral of the limiting weight, with $y=-\log(1-x)$, is
\[
 d\int_0^1\frac{g_{p,z}(x)}{x-t}\lerchdd x
 =\frac{dh}{p!}\int_0^\infty\frac{y^p e^{-(1-z)y}}{1-he^{-y}}\lerchdd y
 =dh\,\Phi(h,p+1,1-z).
\]
The last equality is the integral representation \cite[Eq.~25.14.5]{DLMF}; its hypotheses hold because $\operatorname{Re}(1-z)>0$, $p+1>0$, and $h\notin[1,\infty)$ as $t\notin[0,1]$. This fixes the branch. For $r<1$, the geometric bound on the individual grouped terms follows as before, multiplied by $(1-\sigma)^{-p-1}$. For $m=M_{a,b}$, summing $F^{k-1}(1-F)$ with $F=f/M_{a,b}$ gives an integrable majorant $d|g_{p,z}|/\delta$. For the other boundary points, the concentration argument in Theorem~\ref{lerch:thm:ab} applies to $H(x)=g_{p,z}(x)(1-(M_{a,b}/m)F(x))/(x-t)$, which is integrable and nonzero at $x_0$. It proves the same $k^{-1/2}$ lower bound and hence conditional convergence.
\end{proof}

\paragraph{Relation to the previous theorems.} At $z=0$, the moments are $M_p$ and $h\Phi(h,p+1,1)=\operatorname{Li}_{p+1}(h)$ by the integral representations, recovering Theorems~\ref{lerch:thm:ab} and \ref{lerch:thm:q}. For general $z$, the coefficients are shifted beta factors times polynomials in the shifted harmonic sums in \eqref{lerch:eq:shiftedmom}; they need not be a rational function of $k$ times a single ordinary reciprocal binomial coefficient. At $z=1/2$ the gamma recurrence reduces the beta factor to a finite product $\lerchB(u,v-1/2)=(u-1)!/\prod_{j=v}^{v+u-1}(j-1/2)$, and the shifted sums satisfy
\[
 \Delta_r(1/2)=2^r(H_{2(u+v-1)}^{(r)}-H_{2(v-1)}^{(r)})
 -(H_{u+v-1}^{(r)}-H_{v-1}^{(r)}).
\]
This separates the odd denominators and provides explicit factorial and harmonic expressions.

\subsubsection{Dirichlet beta values and Catalan's constant}
At $t=2$, $m=(-1)^b2^a$, $h=-1$ and $z=1/2$, equation \eqref{lerch:eq:lerchmain} becomes
\begin{equation}\label{lerch:eq:dirbeta}
 \sum_{k\ge1}\frac{c_{p,k}(1/2)}{[(-1)^b2^a]^k}=-d\,2^{p+1}\beta(p+1),\qquad
 \beta(s)=\sum_{n\ge0}\frac{(-1)^n}{(2n+1)^s},\quad s\ge1.
\end{equation}
For $p\ge1$ this follows by expanding the Lerch integral or the absolutely convergent series \cite[Eq.~25.14.1]{DLMF}; at $p=0$ the finite alternating geometric sums in the integral are bounded by $2$, and dominated convergence gives the same formula. In particular the right-hand side divided by $d$ for $p=0,1,2,3,4$ is, respectively,
\[
 -\frac\pi2,\qquad -4G,\qquad -\frac{\pi^3}{4},\qquad -16\beta(4),\qquad -\frac{5\pi^5}{48},
\]
where $G=\beta(2)$ is Catalan's constant. The value $\beta(1)=\pi/4$ follows from the arctangent integral. For $\beta(3)$ and $\beta(5)$, the sine series in \cite[Eq.~24.8.2]{DLMF} at $x=1/4$ gives $\beta(3)=\pi^3/32$ and $\beta(5)=5\pi^5/1536$, using $B_3(1/4)=3/64$ and $B_5(1/4)=-25/1024$. No priority claim is made for these special constants.

For example, at $a=b=1$, $p=1$, $t=2$, the polynomial is $w=3$. The series with value $-8G$ is explicitly
\begin{equation}\label{lerch:eq:catalan}
 \sum_{k\ge1}\frac{1}{(-2)^k}\left[3\lerchB(k,k-1/2)D_k
 +\frac{\lerchB(k+1,k-1/2)}{k}\left(1+\frac{D_k+(2k-1/2)^{-1}}{2}\right)\right]=-8G,
\end{equation}
where $D_k=\sum_{j=k}^{2k-1}(j-1/2)^{-1}$. This is \eqref{lerch:eq:lerchcoeff} expanded by \eqref{lerch:eq:shiftedmom}, including the derivative correction. All factors are rational numbers given by the finite products above.

\subsubsection{Summing the shifted identities over all roots}
For $|m|>M_{a,b}$ and the roots of Corollary~\ref{lerch:cor:roots}, set $h_i=(1-t_i)^{-1}$. The same cancellation $\sum_iw_i=0$ gives the further identity
\begin{equation}\label{lerch:eq:lerchroots}
 \sum_{k\ge1}\frac{zM_{p,z}(ak+1,bk)+M_{p-1,z}(ak+1,bk)}{km^k}
 =\sum_{i=1}^d h_i\Phi(h_i,p+1,1-z).
\end{equation}
This holds for $p\ge0$ and $\operatorname{Re}z<1$, including the convention at $p=0$. Absolute convergence follows from the open-domain hypothesis, and the proof is a finite sum of Theorem~\ref{lerch:thm:lerch}. At $z=0$ it reduces to \eqref{lerch:eq:rootsum} (or its zero-order version).

\subsection{Sharp asymptotics of the truncation error}\label{lerch:sec:asymptotic}
The exact integral remainder permits a quantitative improvement of the geometric estimate, including at the boundary. In particular, \eqref{lerch:eq:lerchbound} with $z=0$ gives
\begin{equation}\label{lerch:eq:betabound}
 |R_N(0)|\le\frac{d\,M_p(aN+1,bN+1)}{\delta |m|^N}.
\end{equation}
\begin{theorem}[Leading asymptotic term]\label{lerch:thm:asymptotic}
Under the hypotheses of Theorem~\ref{lerch:thm:lerch}, for fixed parameters as $N\to\infty$,
\begin{equation}\label{lerch:eq:asymptotic}
 R_N(z)\sim \frac{d\,g_{p,z}(x_0)}{x_0-t}
 \sqrt{\frac{2\pi ab}{d^3N}}\left(\frac{M_{a,b}}{m}\right)^N,
 \qquad x_0=\frac ad.
\end{equation}
Here $\sim$ means the ratio tends to $1$, including for complex $m,t,z$. In particular the absolute remainder is of order $N^{-1/2}r^N$, also when $r=1$.
\end{theorem}
\begin{proof}
Let $F=f/M_{a,b}$, $A(x)=g_{p,z}(x)/(x-t)$. The function $A$ is integrable, smooth near $x_0$ and $A(x_0)\ne0$. At the unique interior maximum,
\[
 (\log f)'(x_0)=0,\qquad (\log f)''(x_0)=-\frac{a}{x_0^2}-\frac{b}{(1-x_0)^2}=-\frac{d^3}{ab}=-\lambda.
\]
Outside a fixed sufficiently small neighborhood of $x_0$, the contribution to $\int_0^1 F^N A\lerchdd x$ is exponentially small, bounded by $c^N\int_0^1|A|\lerchdd x$ with $c<1$. Inside this neighborhood, Taylor's theorem gives $\log F(x)=-\lambda(x-x_0)^2/2+O(|x-x_0|^3)$ and, after shrinking the neighborhood, $\log F(x)\le-\lambda(x-x_0)^2/4$. Substitute $u=\sqrt N(x-x_0)$ and extend the rescaled integrand by zero outside its interval. The integrable majorant $C e^{-\lambda u^2/4}$ and pointwise limit $A(x_0)e^{-\lambda u^2/2}$ give
\[
 \sqrt N\int_0^1 F(x)^N A(x)\lerchdd x\longrightarrow A(x_0)\sqrt{2\pi/\lambda}.
\]
This is the interior-maximum case of Laplace's method (cf. \cite[\S2.3(iii)]{DLMF}); the argument applies also to the complex amplitude by dominated convergence. Multiplying by $d(M_{a,b}/m)^N$ in \eqref{lerch:eq:lerchrem} proves \eqref{lerch:eq:asymptotic}.
\end{proof}

\clearpage
\phantomsection

\end{document}